\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1.06in]{geometry}
\usepackage{xcolor,booktabs,enumitem}
\definecolor{ink}{HTML}{173A54}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{aliascnt}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cC}{\mathcal C}

\newcommand{\cW}{\mathcal W}
\newcommand{\link}{\longleftrightarrow}
\newcommand{\nlink}{\not\longleftrightarrow}

\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}

\newcommand{\Cov}{\operatorname{Cov}}
\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[2]
\title{\bfseries Random currents and logarithmic critical behaviour\\ of the four-dimensional Ising model}
\author{Arham Zahid}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the zero-field, unit nearest-neighbour ferromagnetic Ising model on
$\mathbb Z^4$, the accompanying Lean development derives the following
susceptibility asymptotic at the spontaneous-magnetisation threshold:
\[
 \chi(\beta_c-t)=A t^{-1}(\log(1/t))^{1/3}
 \left(1+O((\log(1/t))^{-1/80})\right),\qquad 0<A<\infty .
\]
The proposed analytical proof uses random currents, the bubble diagram as
a scale variable, quantitative intersection estimates, signed contact
comparisons and matched thermal and fourth-order responses. It also
gives the corresponding inverse-susceptibility derivative and
second-moment correlation-length asymptotics. The recorded Lean
verification includes a kernel replay of the main theorem's dependencies,
using only standard foundational axioms. This AI-assisted manuscript is
provided for independent review of the mathematical specification and
the analytical proof. Stronger intermediate claims not covered by the
final formal theorem are expressly distinguished below.
\end{abstract}

\section*{Scope, formal verification and AI provenance}
This is a focused review version of the zero-field nearest-neighbour
argument through the main susceptibility theorem. The mathematical
sources are derived from the research checkpoint
\texttt{941ef997bb44da28a2b82e72d164567cdac6fbe0}.
The formal theorem \texttt{IsingLattice.susceptibility\_asymptotic} and the
quantitative theorem \texttt{IsingLattice.main} have parameter-free
statements in the accompanying Lean 4.19.0 development, pinned to
mathlib v4.19.0. The project records a successful build and empty-kernel
replay of the dependencies of the main import, with only the standard
axioms of propositional extensionality, classical choice and quotient
soundness. These are recorded internal checks, not independent referee
approval. Independent clean-source reconstruction and verification
that the formal specification is exactly the intended physical model
remain important.

The theorem source and verification records are located at
\href{https://github.com/arhamzahid235711/ising4d/blob/941ef997bb44da28a2b82e72d164567cdac6fbe0/Ising4D/formal/Main.lean}{the pinned main formalisation}
and
\href{https://github.com/arhamzahid235711/ising4d/tree/941ef997bb44da28a2b82e72d164567cdac6fbe0/context/verification}{the verification directory}.
Access to these links requires repository permission until the contributor
makes an appropriate review snapshot public.

The asserted formal scope is the sufficient subcritical route to
\cref{thm:main}: the susceptibility, inverse derivative, second-moment
length, bubble slope and associated flow limits. The earlier, stronger
critical-scale transmission and endpoint statements are retained as
research arguments, with their verification limitations identified at
the relevant statements. In particular, the pointwise critical
two-point equivalent is not a conclusion of the present main formal
theorem. The separate conjectural extensions concerning exponential
mass, specific heat, generalisations of the interaction, fields, block
limits and higher-order corrections have been omitted from this version.
No proof of those extensions is claimed.

The research was initiated and directed by the submitting contributor,
using OpenAI GPT-6.3 Astra in Persistent mode through Codex. The AI
system performed substantial mathematical exploration, proof
construction, computational checks, formalisation and manuscript
drafting. The extent of machine verification is not the extent of
human understanding. No claim of complete human review, priority, or
independent certification is made here. The contributor should review
the text and formal definitions before public deposit.

\tableofcontents
\section{Problem and standards of proof}\label{sec:problem}
All edges are unoriented and counted once. In a box $\Lambda\subset\mathbb Z^4$
use the free boundary weight
\[
 Z_{\Lambda,\beta}^{-1}\exp\Big\{\beta
 \sum_{\{x,y\}\subset\Lambda:\ \|x-y\|_1=1}\sigma_x\sigma_y\Big\},
 \qquad \sigma_x\in\{-1,1\}.
\]
Write $G_\beta(x)=\lim_{\Lambda\uparrow\mathbb Z^4}
\langle\sigma_0\sigma_x\rangle_{\Lambda,\beta}$,
$\chi(\beta)=\sum_x G_\beta(x)$, and let $\beta_c$ denote the threshold
of spontaneous magnetisation. All temperature limits are taken after the
thermodynamic limit. Set $t=\beta_c-\beta$, $T=\log(1/t)$ and
$F(t)=1/\chi(\beta_c-t)$. The target is to prove that
\begin{equation}\label{eq:target}
 \lim_{t\downarrow0} t T^{-1/3}\chi(\beta_c-t)=A\in(0,\infty).
\end{equation}

We use the plus boundary condition to specify the threshold. We take
all spins outside each finite volume to be fixed to $+1$. Each
bond from the volume to its exterior then contributes one copy
of $\beta\sigma_x$ at its internal vertex $x$. The threshold
is the infimum of $\beta\ge0$ for which the limiting mean at
zero is positive. The two-point function in \eqref{eq:target}
always uses free boundaries. We give the amplitudes and relative
errors in \cref{thm:main}.

\subsection{Where the logarithm enters}

The susceptibility measures how much magnetisation is induced
by a small constant field. The issue in four dimensions is how
often two long fluctuations encounter one another. As a guide,
suppose a fluctuation spreads as in the massless Gaussian
model, with two-point function of order $r^{2-d}$ at distance
$r$ in dimension $d$. The sum of its square over a dyadic shell
then has order $r^d r^{4-2d}=r^{4-d}$. At $d=4$ each factor
of two in distance matters equally. A change in the overall
scale can thus accumulate a logarithm. This is motivation only.
We have to prove the actual growth of the square sum and
identify its coefficient for the spin model.

The current representation expands each bond exponential.
An edge count records how many copies of that bond occur.
The spin sum forces even degree away from the specified
sources. In a two-point function the two odd vertices must
be connected. With two independent expansions one can move
a parity constraint from one to the other by recolouring
copies along a path. This converts a difference of spin
expectations into a test of connection. Deleting one
exposed component leaves an equally concrete question.
How much of the second correlation survives in the remaining
graph? The susceptibility used to weight the terminals is
kept fixed throughout that deletion.

\subsection{How to read the main proof}

Three quantities organise the argument. The first is the
ordinary spin bubble $B=\sum_xG(x)^2$. The other two are the
disconnection probability $q$ for adjacent roots, with each
terminal summed with weight $1/\chi$, and the fourth response
$g=-\sum_{x,y,z}U_4(0,x,y,z)/(2\chi^4)$, where $U_4$ is
the fourth cumulant. Both $q$ and $g$ are positive. The
normalisation gives $F'(t)=8q$, one term for each oriented
neighbour. We estimate $q$ before integrating. A susceptibility
equivalent alone would not justify its differentiated version.

\paragraph{Heuristic for the exponent.}
If the cost of one new encounter in a bubble increment
$\Delta B$ is $g\Delta B$, a relative loss of one such cost
for $q$ and three for $g$ suggests
\[
 \frac{\dd\log q}{\dd B}\simeq -g,\qquad
 \frac{\dd g}{\dd B}\simeq -3g^2 .
\]
Thus $Bg$ should approach $1/3$ and $qB^{1/3}$ should approach
a positive constant. Even convergence of $Bg$ would leave a
problem. A slowly varying extra factor in $q$ could change the
susceptibility amplitude. We need summable errors on a sequence
of scales and estimates between the scales.

\paragraph{The subcritical route.}
The following dependencies specify the version used for the main
result. In the body we also retain several stronger estimates
for the original scale parametrisation. These distinctions matter
when using those estimates elsewhere.
\begin{enumerate}
\item Use the spin bounds, the labelled switch and the joint
annulus comparison to move the two ends of a measured current.
The test can depend jointly on both regions. Event probabilities
on a depleted graph are kept as masses until division is justified.
\item Expose the component through a marked visit. A mark chosen
from a sum over intersections counts a configuration as many
times as there are intersections, so undo this bias by its
reciprocal. The lower tail of the count needs a separate estimate.
The visit square sum can be compared with $B$ using constants here.
\item Delete sites in a fixed order and measure the change by
varying the incident bonds. Control the local charge with the
earlier disconnection still present. Both orders of the marked
comparison will be needed.
\item For the conversion to temperature use the bounded tests
in \cref{sec:boundedcuts} and the cubic Fourier integral of
\cref{sec:powerbubble}. At a specified encounter both terminals
undergo the same translation. Their difference is unchanged,
which saves a second small factor. This route determines
$B/\log(1/t)$ without needing the pointwise critical asymptotic.
\item Compare two actual subcritical temperatures as in
\cref{sec:physicalflow,sec:displaced}. The two directed losses
to earlier sites and the mutual encounter supply the three
terms of the fourth response. The error on the thermal mass
is relative. The error on the fourth response is additive.
Take the sample values $B=i^4$, sum the logarithmic increments
and integrate the inverse derivative.
\end{enumerate}
The appendices are independent of this last deduction. In the
formal development the end statements are
\texttt{IsingLattice.main} and
\texttt{IsingLattice.susceptibility\_asymptotic}. A separate
ledger records the exact finite-volume and limiting versions
used by these declarations.

\section{Inputs and conventions}\label{sec:inputs}

We take $|v|=\|v\|_\infty$, $\Lambda_r=\{v\in\Z^4:|v|\le r\}$,
$e=(1,0,0,0)$, and $\langle v\rangle=1+|v|$.
All lattice radii, including levels in path and shell tests,
are rounded down. Harmless changes of one step in lower
or upper limits will be absorbed in the estimates. For $\beta_c/2\le\beta<\beta_c$
write
\[
 G(x)=G_\beta(x),\quad G(x,y)=G(y-x),\quad
 S_r=\sum_{\Lambda_r}G,\quad B_r=\sum_{\Lambda_r}G^2,\quad
 B=B_\infty .
\]
A superscript $\circ$ will mean the free critical limit.
We use $U\lesssim V$ for $U\le CV$ and $U\asymp V$ for comparison
in both directions. Constants $c,C$ can change at each occurrence.
They are independent of temperature and volume unless a dependence
is specified. Our Fourier transform uses $e^{-ik\cdot x}$.

\subsection{External results for the spin model}
We use Griffiths' correlation inequalities, uniqueness and exponential
decay below the threshold, and sharpness \cite{sharp}.
In particular $\chi<\infty$ throughout this interval.
The free infinite-volume limits of even spin products are also
their suprema over finite free boxes, by Griffiths. These suprema
increase to the free critical values as $\beta\uparrow\beta_c$,
since the two suprema commute and the finite-volume expectations
are continuous. We need the following consequences of reflection
positivity for this nearest-neighbour model:
\begin{align}
  G(|x|e)\ge G(x)\ge G(\|x\|_1e),\qquad
     G(x)\lesssim\langle x\rangle^{-2},\qquad
 0\le \widehat G(k)\lesssim |k|^{-2}\quad(0\ne k\in[-\pi,\pi]^4).
 \label{eq:mms}
\end{align}
For the real-space inequalities we give proofs below, including
the pointwise infrared bound at criticality. Here we use the Messager--Miracle-Sol\'e inequalities for axial
and diagonal reflections, in particular monotonicity along an
axis, and the infrared bound. See \cite[Section 5]{adc},
\cite[(1.6)]{dp}. For the Fourier bound it suffices to pass from
periodic boxes by weak convergence of the positive Fourier
measures, using convergence of each spin correlation. The bound
away from zero then holds pointwise by absolute summability.
In particular $S_r\lesssim r^2$ for $r\ge1$ and
$B_r\lesssim\log(2+r)$.

\paragraph{Why reflections order the two-point function.}
Here is a finite spin argument for the first two comparisons in
\eqref{eq:mms}. It will also explain a transverse difference below.
Let $R$ be reflection in an axial plane at integer or half-integer
height, or a plane $z_i-z_j=c$ with $c$ integral. Start with any
finite free volume invariant under $R$. Write $s_x=\sigma_x$,
$\bar s_x=(s_x+s_{Rx})/2$, $d_x=(s_x-s_{Rx})/2$.
For $x,y$ in the same closed half-space we claim
$\av{d_x d_y}\ge0$.

For fixed initial spins, average the unnormalised integrand over
independent exchanges of the two spins on each orbit. Summing this
average over the initial configurations recovers the original sum,
since each fixed set of exchanges is a permutation. Choose a
representative $x^+$ on the chosen side of each orbit. In the
exchange average the spins take the form
\[
         \bar s_x+b_x\epsilon_{x^+},\qquad
         b_x=d_x s_{x^+},\qquad \epsilon_{x^+}\in\{-1,1\}.
\]
Indeed multiplication of the exchange sign by $s_{x^+}$ is just
a relabelling. Here $b_x$ is nonnegative on the chosen side,
$b_{Rx}=-b_x$, and $b_x=0$ on the plane. Averaging each bond
energy with its reflected copy cancels the linear terms in the
signs. A bond joining opposite open halves has mirror-related
ends, so its sign product is one. Every other bond has coefficient
$\beta b_x b_y\ge0$ in the exponent of the sign law. Thus this
law is ferromagnetic. The tested difference product is now
$b_x b_y\epsilon_{x^+}\epsilon_{y^+}$, with nonnegative average
by Griffiths. Reflection invariance proves
\[
 G(x,Ry)\le G(x,y)
        \quad\text{when $x,y$ are in the same closed half-space}.
\]
To take the free limit use each finite volume together with
its reflection. Axial reflections give monotonicity in each
absolute coordinate. This gives the upper comparison by keeping
only a largest coordinate. For the lower one take all coordinates
nonnegative and reflect $x$ in $z_1-z_j=x_1$, for $j\ne1$.
The new point has first coordinate $x_1+x_j$ and $j$th coordinate
zero. Its correlation with zero cannot be larger. Repeat for the
other coordinates.

\subsection{A direct reflection proof of the sliding susceptibility inequality}
\label{sec:slidingRP}

We give an alternative proof of the nearest-neighbour Ising case of
\cite[Theorem 5.6]{adc}. The only large-distance input is summability
at the temperature under consideration. The resulting constant is
independent of that sum. The method also gives a transverse second
difference estimate useful when a common displacement must be cancelled
to second order.

Write $S_m=\sum_{|x|\le m}G(x)$ and $A_m=S_m/m^2$ for positive
integer $m$. Distances without subscripts are in the maximum norm.
We use that $G$ is nonnegative, invariant under sign changes and
coordinate permutations, nonincreasing in each absolute coordinate
and satisfies the two axial comparisons in \eqref{eq:mms}.
For $v=e_j$ or $e_j\pm e_i$ with $j\ne i$, let $s=v\cdot v$.
For every integer $n$ we have spin reflection positivity in the form
\begin{equation}\label{eq:rpSlide}
 R_n z=z+\frac2s(n-v\cdot z)v,\qquad
 \sum_{u,w} c_u c_w G(R_n w-u)\ge0
\end{equation}
for every real finitely supported family on $\{u:v\cdot u\le n\}$.
Repeated labels may be combined. The plus diagonal follows by a
coordinate sign change from the minus diagonal. In the free Ising model
the integer planes used here cut no edge between opposite open halves.
Conditioning on the spins on the plane in a symmetric finite volume
makes the two sides independent reflected copies. The quadratic form
is the average of a conditional square. Exhausting the lattice by
such volumes gives \eqref{eq:rpSlide}.

\begin{lemma}[Second differences at large longitudinal distance]
\label{lem:rpDiff}
Put $\Delta_bG(x)=G(x+b)+G(x-b)-2G(x)$.
For integers $r,p\ge1$ and $t=v\cdot x\ge4psr$,
\begin{equation}\label{eq:rpDiff}
       |\Delta_{2rv}G(x)|\le 2p^{-2}G(2pr e_1).
\end{equation}
\end{lemma}

\begin{proof}
Set $h=sr$ and $g(k)=G((2k/s)v)$.
For $h\le n\le t-h$ consider two signed pairs, each with weights
$+1,-1$ at displacements $+rv,-rv$, respectively, from $0$ and
from $R_n x$. All four labels are in the allowed half-space.
Their mixed form is $\Delta_{2rv}G(x)$, and their two self-forms
are $D(n)$ and $D(t-n)$, where
\[
 D(k)=g(k+h)+g(k-h)-2g(k).
\]
Indeed a displacement by $rv$ is reflected to $-rv$.
The two mixed terms agree by translation and reflection of the
displacement vector. Equivalently this equality follows by
exchanging the four labels using the coordinate symmetries of $G$.
Apply \eqref{eq:rpSlide} to both the sum and the difference of the
signed pairs. Thus $2|\Delta_{2rv}G(x)|\le D(n)+D(t-n)$.

Sum this inequality for $n=ph+(a+b+1)h$ with $0\le a,b<p$.
Two successive telescopings give
\[
 \sum_{a,b=0}^{p-1}D(n)=g(ph)+g(3ph)-2g(2ph).
\]
For $D(t-n)$ the result is the same expression with $g(k)$
replaced by $g(t-k)$. In both expressions each positive term
is at most $G(2pr e_1)$ by the upper axial comparison and
$t\ge4ph$. The subtracted terms are nonnegative, so division by
$2p^2$ proves the estimate.
\end{proof}

\begin{corollary}[Transverse displacement]\label{cor:rpTransverse}
If $x_1=0$, $|x|\ge16pr$ and $r,p$ are positive integers, then
\[
 0\le G(x+2r e_1)-G(x+4r e_1)\le 2p^{-2} G(4pr e_1).
\]
\end{corollary}
\begin{proof}
Choose $j\ne1$ with $x_j=|x|$ after a sign change and set
$b=4r e_j$, $w=4r e_1$. The exact identity
\[
 2\Delta_wG(x)=\Delta_{b+w}G(x)+\Delta_{b-w}G(x)
                 -\Delta_bG(x+w)-\Delta_bG(x-w)
\]
has all four differences in the range of \cref{lem:rpDiff}
with $2r$ in place of $r$. Each absolute value is bounded by
$2p^{-2}G(4pr e_1)$. Since $G(x-w)=G(x+w)$, the claim follows
from monotonicity along the first coordinate.
\end{proof}

\begin{proposition}[Sliding susceptibility]\label{prop:rpSlide}
For $1\le r\le R$ we have $A_R\le C A_r$ with an absolute constant.
\end{proposition}

\begin{proof}
Assume first that $\chi<\infty$. Fix $r$ and let
$U=\sup_{k\ge1} A_{kr}<\infty$. We seek an upper bound independent
of the a priori estimate $U\le\chi$. Two immediate averaging bounds are
\begin{equation}\label{eq:rpAverage}
 G(4m e_1)\le A_m/m^2,\qquad G(m e_1)\le 81 A_m/m^2.
\end{equation}
Use the lower axial comparison in $\Lambda_m$ and
$\Lambda_{\lfloor m/4\rfloor}$ respectively. The latter box has
at least $(m/3)^4$ sites.

For any finite set $F$ in the transverse plane $x_1=0$, define
\[
 H_n=\sum_{u,w\in F}G(2rn e_1+w-u),\qquad n=0,1,\ldots .
\]
This sequence is decreasing and convex. Monotonicity is pointwise.
For convexity apply \eqref{eq:rpSlide} with $v=e_1$ and plane
$x_1=rn$ to the two copies of $F$ shifted by $\pm r e_1$ with
opposite weights. This yields $H_{n+1}+H_{n-1}-2H_n\ge0$
for $n\ge1$. In particular, for integers $M,k\ge1$,
\begin{equation}\label{eq:rpSecant}
 H_k-H_{2Mk}\le 2Mk(H_1-H_2).
\end{equation}

We estimate the right hand difference by splitting the transverse
displacements $y=w-u$ at distance $16Lr$, for a large positive
integer $L$. For any fixed $u$, there are at most $(33Lr)^3$ choices
within this distance. Each summand of $H_1-H_2$ there is at most
$81 A_r/r^2$. On $16pr<|y|\le32pr$ with $p=2^jL$, $j\ge0$,
there are at most $(65pr)^3$ choices and
\cref{cor:rpTransverse} gives the upper bound
$2p^{-2}G(4pr e_1)\le 2U/(p^4r^2)$ for each summand.
Summing the geometric series,
\[
 H_1-H_2\le |F|\,r\big(81\cdot33^3 L^3 A_r+4\cdot65^3 U/L\big).
\]
Use $m=kr$ and $F=\Lambda_m\cap\{x_1=0\}$. At separation $2m$
the taxicab distance is at most $16m$, and at separation $4Mm$
the maximum distance is at least $4Mm$. Hence
\[
 H_k-H_{2Mk}\ge |F|^2\big(G(16m e_1)-G(4Mm e_1)\big).
\]
Since $|F|\ge m^3$, \eqref{eq:rpSecant} and \eqref{eq:rpAverage}
now give
\begin{equation}\label{eq:rpBound}
 m^2G(16m e_1)\le
  2M\cdot81\cdot33^3L^3 A_r+
  \left(8\cdot65^3 M/L+M^{-2}\right)U.
\end{equation}

It remains to absorb the last term. For $k<32$, bound $S_{kr}$
by $S_r$ plus the size of $\Lambda_{kr}$ times $G(r e_1)$.
This gives $A_{kr}\le C_0 A_r$ with $C_0=1+81^2\cdot32^4$.
For $k\ge32$, put $m=\lfloor k/32\rfloor r$, so
$32m\le kr\le64m$. Use $S_{16m}$ for the inner sum and
$G(16m e_1)$ as an upper bound for each remaining spin value.
Then
\[
 A_{kr}\le U/4 + 81\cdot64^2 m^2G(16m e_1).
\]
Fix $M$ sufficiently large, then $L$ sufficiently large, so that
$81\cdot64^2(8\cdot65^3 M/L+M^{-2})\le1/4$.
Equations \eqref{eq:rpBound} and the last two estimates imply
$U\le C A_r+U/2$. This proves the estimate at multiples of $r$.
For arbitrary $R\ge r$, increase $R$ to the next multiple of $r$,
losing at most a factor four. In the free model the result for
each fixed pair of radii extends to criticality by monotone
convergence from the summable regime.
\end{proof}

\begin{corollary}[Pointwise infrared bound including criticality]
\label{cor:rpInfrared}
For every $0\le\beta\le\beta_c$ and all $x\in\Z^4$,
\[
       G_\beta(x)(1+|x|)^2\le 1+4\cdot81^2 C ,
\]
where $C$ is the constant in \cref{prop:rpSlide}.
\end{corollary}
\begin{proof}
Take $r=1$ in that proposition and use $S_1\le 81$.
For $m=|x|\ge1$, the upper axial comparison and \eqref{eq:rpAverage}
give $m^2 G_\beta(x)\le81 A_m\le81^2 C$.
At the origin $G_\beta(0)=1$.
\end{proof}

For the use in \eqref{eq:slide}, set $F_m=A_m^2$.
Cauchy--Schwarz in one shell gives
$8F_{2m}\le F_m+625(B_{2m}-B_m)$.
If $A_m\le C_1 A_l$ for $m\ge l\ge1$ and $C_1\ge1$, induction gives
\[
 (j+1)F_m+C_1^2 F_{2^j}\le200 C_1^2 B_{2^j}
 \qquad(2^j\le m).
\]
The base case uses $F_1\le81 B_1$. In the induction step the new
$F_m$ costs at most $C_1^2 F_{2^{j+1}}$, so two copies of the latter
suffice. Taking $2^j\le r<2^{j+1}$ gives $F_m\log r\le200C_1^2B_r$
for $m\ge r$. The second estimate in \eqref{eq:rpAverage} bounds
$B_{2m}-B_m$ by $625\cdot81^2 F_m$. Summing over doublings from $r$
to $R\ge2r$ proves \eqref{eq:slide}.

\begin{corollary}[Axial first difference]
\label{cor:rpFirst}
When $x_i=m\ge1$,
\[
 0\le m\big(G(x)-G(x+e_i)\big)\le15G(\lfloor m/2\rfloor e_1).
\]
In particular \eqref{eq:grad} holds.
\end{corollary}
\begin{proof}
The case $m=1$ follows from the upper axial comparison. Otherwise
set $p=\lfloor(m+2)/4\rfloor$. Then $p\ge1$, $5p\ge m$ and
$\lfloor m/2\rfloor\le 2p\le m$. Write $f_j=G(x+2j e_i)$ and
$b=G(2p e_1)$. By \cref{lem:rpDiff} at $x+2(j+1)e_i$ with
$r=1$, we have
\[
 p^2(f_{j+2}+f_j-2f_{j+1})\le 2b
\]
for every $j\ge0$. Thus $p^2(f_0-f_1)\le p^2(f_j-f_{j+1})+2jb$.
Sum over $0\le j<p$, bounding $j$ by $p$ and $f_0-f_p$ by $b$,
to obtain $p(f_0-f_1)\le3b$. The monotonicity of $G$ in coordinate $i$
gives the result.

For a unit step in a transverse direction, take the starting
coordinates nonnegative and the step outward, reversing endpoints
or changing signs as necessary. Let $x_j=m=|x|$ and $x_i=n\le m$.
For $j\ne i$ the MMS reflection inequality in $z_j-z_i=m-n$ gives
$G(x+e_j)\le G(x+e_i)$. The same first difference bound therefore
applies. With \cref{cor:rpInfrared}, a unit step costs at most
$C(1+m)^{-3}$. Join $z$ to $z+h$ by a shortest path in the box
of radius $|h|$ about $z$. If $4|h|\le|z|$, every vertex has
radius at least $3|z|/4$, and the path has at most $4|h|$ edges.
Summation proves the claim.
\end{proof}

\subsection{Sharp length and reflected currents}
Use the sharp length of \cite[Definition 1.1]{dp}, denoted
$L_*$ here. It is the infimum of $k\ge1$ for which there is
a finite $S\ni0$ of diameter at most $2k$ with
\[
           \beta\sum_{x\in S,\,y\notin S,\,x\sim y}G_S(0,x)<1/2,
\]
where $G_S$ denotes free correlations in $S$.
It is finite below criticality and infinite at criticality.
We use \cite[(1.11)]{dp},
\begin{equation}\label{eq:sharpdecay}
  G(x)\lesssim (|x|\wedge L_*)^{-2}\exp(-c |x|/L_*)\quad(x\ne0),
\end{equation}
and the reflected-current estimate \cite[Theorem 1.2]{dp}.
For the reflection $R_n$ through $x_1=n$ it gives
\begin{equation}\label{eq:DPinput}
    1\lesssim
       \sum_{x,y\in\Lambda_n,\,x\sim y}
       (G(x)-G(R_n x))G(y,R_n y)
     \qquad(n_0\le n\le L_*).
\end{equation}
We absorbed the bounded factor $\beta$.
We give the argument for this model in \cref{sec:drycuts}.
The useful point is that one can minimise a separate finite
boundary sum for each face of the box. Only spin correlations
need to be passed to the free limit. A proposed extension to a larger class of interactions is not part of the present submission.
We use no mixing, pivotal or four-point improvement estimates
as inputs.

\subsection{Fourier comparison and variation in space}\label{sec:mix}
For clarity, we recall the argument of \cite[Section 5]{adc}
in the form used here. Write $U(r)=r^{-2}\widehat G(e/r)$.
The transfer matrix implies that
$\widehat G$ is nonnegative, decreases in each absolute frequency,
and $p^2\widehat G(pe)$ is increasing for $p\in[0,\pi]$. Indeed at
fixed transverse frequencies the dependence on $p$ is a positive
mixture of
\[
 \frac{1-\lambda^2}{(1-\lambda)^2+2\lambda(1-\cos p)},
 \qquad 0\le\lambda<1 .
\]
We spell out the comparison used with these observations
\cite[Propositions 5.3--5.4]{adc}. For $|p|\le c$,
\begin{equation}\label{eq:fouriercone}
 \widehat G(\|p\|_1e)-C\le\widehat G(p)\le\widehat G(|p|e).
\end{equation}
To see the lower bound, take two nonnegative frequencies $p_1,p_2$
and keep their sum fixed. On $x_1+x_2$ even use coordinates
$(x_1+x_2)/2,(x_1-x_2)/2$ with conjugate frequencies $p_1+p_2,p_1-p_2$.
The transform on this sublattice equals
$\frac12(\widehat G(p)+\widehat G(p+\pi(e_1+e_2)))$.
It decreases as $|p_1-p_2|$ increases to $p_1+p_2$, for small frequencies.
Indeed consecutive layers of constant $x_1-x_2$ have the two
alternating transverse grids, at integers and half-integers. On a
periodic transverse cylinder the two successive transfer matrices
are transposes (the couplings across the layers join positions offset
by $\pm1/2$, and within-layer weights are split equally). The
two-step transfer matrix on the integer layers is therefore positive
semidefinite, giving the same mixture after normalising by its top
eigenvalue. The shifted term is bounded by the infrared bound, since
at least one of its frequencies is away from zero. Collapse pairs
of frequencies to their sum three times. This gives \eqref{eq:fouriercone}.

For precision, the cylinder argument can always be made with
\emph{fixed finite} transverse tests $v$ on the integer layers. If $T$
is the normalised positive transfer matrix between such layers, $w$
its positive unit top eigenvector and $D_v$ multiplication by
$\sum_x v_x\sigma_x$, the cross-layer correlation of this test with
itself at distance $j$ equals
$\langle D_v w,T^{|j|}D_v w\rangle$. In the axial case positivity
follows by tensoring the two-by-two matrix with entries
$\exp(\beta\sigma\sigma')$ and including positive diagonal factors.
Cylinder limits give the unique subcritical state. The measures
on $[0,1]$ representing these moments have uniformly bounded mass
for each fixed test, so the moment representation passes to the limit.
Normalised plane waves cut off on increasingly large transverse cubes
then give the transverse Fourier series, by absolute summability.
The resulting sequence in $j$ is absolutely summable as well.
Summing the moments over $j$ at frequency zero gives integrability of
$(1+\lambda)/(1-\lambda)$, justifying the displayed mixture at all
frequencies. This also gives the finite-test representation used below.

In particular $U(r)$ is nonincreasing in $r$ and
\begin{equation}\label{eq:slidU}
 c\,U(r)\le S_r/r^2\le C\,U(r)\qquad (r\ge1).
\end{equation}
In fact the Gaussian weighted sum with weights
$\exp(-\|x\|_2^2/r^2)$ is comparable to $S_r$ by \eqref{eq:mms}
and the axis monotonicity (the tail is bounded using $G(\lfloor r\rfloor e)$,
which occurs as a lower bound on $\Lambda_{r/4}$).
By Poisson summation the weighted sum is comparable to
$r^4\int e^{-r^2\|p\|_2^2/4}\widehat G(p)\,\dd p$ over the frequency
cube. The upper estimate follows from
$\widehat G(p)\le \max(1,(r|p|)^{-2})\widehat G(e/r)$.
For the lower estimate integrate over $|p|\le c/r$ and use
\eqref{eq:fouriercone}. The bounded additive error is absorbed by $S_r\ge1$.

Thus the Fourier comparison also proves \cref{prop:rpSlide}
in the summable regime. For clarity we record the two estimates
used on spatial annuli, already obtained from integer reflections
in \cref{sec:slidingRP}. First
$\sum_{m<|x|\le2m}G(x)^2\lesssim(S_m/m^2)^2\lesssim B_r/\log r$
for $m\ge r\ge2$, hence
\begin{equation}\label{eq:slide}
 B_R\le\left(1+\frac{C\log(R/r)}{\log r}\right)B_r
       \qquad(R\ge2r\ge4).
\end{equation}
Second, by \cref{cor:rpFirst},
\begin{equation}\label{eq:grad}
 |G(z+h)-G(z)|\lesssim |h||z|^{-3}
 \quad(1\le |h|\le |z|/4).
\end{equation}
We also retain the sharper unit bound
$15m^{-1}G(\lfloor m/2\rfloor e)$ in the axial direction
when the starting axial coordinate is $m\ge1$.

\subsection{Lower bounds inside the sharp length}
\begin{proposition}[Axial lower inequality]\label{prop:dplattice}
Use $I$ from the infrared bound
$G_{\beta_c}(x)\langle x\rangle^2\le I$. Set
$n_0=\max(1,\lceil 2I\rceil)$. Let $0\le\beta\le\beta_c$,
$n\ge n_0$ an integer, and assume no finite set containing zero
of diameter at most $2(4n-1)$ has exit sum, including $\beta$,
strictly below $1/2$. Then
\begin{equation}\label{eq:dpden}
 \frac1{2799360}\le\beta G(ne)\left(S_{4n}
          +n^2\sum_{k=0}^{4n}(k+2)G(ke)\right).
\end{equation}
In particular the hypothesis holds when $4n\le L_*$.
\end{proposition}
This is the four-dimensional estimate of
\cite[(1.13)]{dp} on the interval we need, with a specified
constant and a finite-set hypothesis. We prove it in
\cref{sec:drycuts} using only the spin bounds above and a
single-current reflection. For $n\ge n_0$ with $4n\le L_*$ it gives
\begin{equation}\label{eq:dp}
     1\lesssim n^2G(ne)\left(1+\sum_{k=1}^{4n} kG(ke)\right).
\end{equation}
For $k\ge1$ the shell has $64k^3+16k\le80k^3$ sites.
Thus $S_{4n}\le1+1280 n^2\sum_{k=1}^{4n}kG(ke)$ by
\eqref{eq:mms}. Retaining $2G(0)=2$ and using $k+2\le3k$
for $k\ge1$ bounds the bracket by $1283 n^2(1+\sum_{k=1}^{4n}kG(ke))$.
Hence the constant on the right of \eqref{eq:dp} can be taken as $2799360\cdot1283\beta_c$.

Thus, for $16|x|\le L_*$, including at criticality,
\begin{equation}\label{eq:coarselow}
       G(x)\gtrsim \langle x\rangle^{-2}/\log(2+|x|).
\end{equation}
Use \eqref{eq:mms} in \eqref{eq:dp} and take $n=\|x\|_1$,
treating bounded distances by Griffiths.
Together with \eqref{eq:sharpdecay} we obtain, below criticality,
\[
        L_*^2/\log(2+L_*)\lesssim\chi\lesssim L_*^2 .
\]

\begin{lemma}[Bubble growth on an interval of scales]\label{lem:hardy}
Let $R_i=8\cdot 2^i$, $a_i=R_i^2G(R_i e)$ and
$A_i=\sum_{l=0}^i a_l$. There is a constant $c>0$, uniform for
$\beta_c/2\le\beta\le\beta_c$, such that for integers
$0\le m\le n$ with $4R_n\le L_*$,
\begin{equation}\label{eq:annularhardy}
  4\cdot 8^4\big(B_{R_n/4}-B_{R_m/4}\big)
     \ \ge\ c\log\!\left(1+\frac{c(n-m)}{A_m^2}\right).
\end{equation}
In particular $B_R\gtrsim\log\log R$ for $3\le R\le L_*/4$.
\end{lemma}
\begin{proof}
We give a local version of the discrete Hardy argument. The
self-referential spin inequality says that an axial value cannot
be too small unless the sum of earlier values is large. Precisely,
\begin{equation}\label{eq:axialproduct}
                  a_i A_i\ge c\qquad(0\le i\le n).
\end{equation}
Indeed on $R_l\le k<2R_l$ the sum of $kG(ke)$ is at most
$2a_l$ by axial monotonicity. In \eqref{eq:dp} at $R_i$ the
blocks up to $4R_i$ therefore cost at most
$C(1+A_i+a_{i+1}+a_{i+2})\le C'A_i$,
since $a_{l+1}\le4a_l$ and $a_0$ is bounded below.
The latter bound, and \eqref{eq:axialproduct} at the finitely
many initial scales, follow by comparison with an isolated
path of strength $\beta_c/2$.

The proof now uses only nonnegative numbers satisfying
\eqref{eq:axialproduct}. For $m<i\le n$,
$A_i^2-A_{i-1}^2\ge a_i A_i\ge c$, and
\[
 c\log(A_i/A_{i-1})
 \le \frac{c a_i}{A_{i-1}}
 = \frac{c a_i}{A_i}+\frac{c a_i^2}{A_{i-1}A_i}
 \le 2a_i^2 ,
\]
since $A_{i-1}A_i\ge A_{i-1}^2\ge c$.
Summing both inequalities gives
$4\sum_{i=m+1}^n a_i^2\ge c\log(1+c(n-m)/A_m^2)$.

For each such $i$ the integer block
$(2^i,2^{i+1}]^4$ is in $\Lambda_{R_i/4}\setminus\Lambda_{R_{i-1}/4}$.
There are $2^{4i}$ sites, and $\|x\|_1\le R_i$ throughout,
so \eqref{eq:mms} gives a contribution at least $a_i^2/8^4$.
This proves \eqref{eq:annularhardy}. Set $m=0$ and choose
$R_n\le R<2R_n$ for large $R$, using $A_0\le 8^2$.
Bounded $R$ are covered by $G(0)=1$.
\end{proof}

\section{Current identities and preliminary estimates}\label{sec:currents}
\subsection{Switching and normalisation}
The expansion turns a correlation into a constraint on parities.
Switching moves that constraint between two independent expansions.
The key point for this paper is which observations survive the move.
An observation of their sum always survives. A test identifying
the individual currents at two separated sets will require the more
restrictive switch in \cref{lem:testedtoggle}.

On finite graphs use weights $w(n)=\prod_f J_f^{n(f)}/n(f)!$ on
nonnegative integer edge counts with bond strengths $J_f\in[0,\beta]$.
In the undepleted model $J_f=\beta$. Write $\partial n$ for the vertices
with odd incident total. The current partition function with sources $A$
is $Z^A=\sum_{\partial n=A}w(n)$.
Expanding each exponential and summing the spins gives
$2^{|V|}Z^A$ for the spin numerator, since a spin sum vanishes
unless its exponent is even. Thus $Z^A/Z^\varnothing=\av{\sigma_A}$. Strings of vertices denote symmetric differences, so $xx$
is the empty source set. Write $\PP^{A,B}$ for independent currents with
those sources, normalised separately, and $\cW^{A,B}$ for their mass
divided by $(Z^\varnothing)^2$. Thus $\cW^{A,B}[1]=
\av{\sigma_A}\av{\sigma_B}$. We also use one or more than two superscripts
with the same convention. Connection means a path of edges of positive
count. All clusters include their starting vertex.

The switching lemma follows by fixing the sum, labelling its parallel
copies, and colouring them according to the two currents. Changing colours
on a selected subgraph of boundary $D$ changes both source sets by $D$.
For two currents of identical couplings, each labelling of a total $N$
has weight $\prod_f J_f^{N_f}/N_f!$. The $\binom{N_f}{n_f}$ choices at
$f$ restore the two factorials. Hence the colours conditional on the
total and source sets are uniform over admissible labellings. One may therefore restrict to totals admitting such
a subgraph and choose it deterministically from the uncoloured labelled
total. In particular a pair can be toggled if its vertices are connected.
This argument works on a common edge set of two graphs after fixing all
other counts. The couplings on this common edge set must agree.
We use $\cW_D$ and $G_D$ in subgraphs or with partially reduced
couplings. For pairs with a designated site removed, the mass is
zero even if the two sites coincide. A product of a zero
normalising factor and a probability has the meaning of the zero
measure. A pair consisting of a current with two prescribed
sources and an independent sourceless current on the same
graph will be called a supplemented pair.

For clarity, if a summation is restricted by a single-current
event in a switching argument, we either preserve its data by
the choice of the toggled edges, or drop the restriction in
an upper bound. An ordinary source switch alone preserves
tests of the sum.

We use \cite[Proposition A.3]{adc}. If $C_a$ is the cluster of $a$ in
the sum of currents with sources $ax,\varnothing$, then
\begin{align}
 G(a,x)\PP^{ax,\varnothing}(u\in C_a)&=G(a,u)G(u,x),\label{eq:one}\\
 G(a,x)\PP^{ax,\varnothing}(u,v\in C_a)
 &\le G(a,u)G(u,v)G(v,x)+G(a,v)G(v,u)G(u,x).\label{eq:two}
\end{align}
Here and below $G(a,x)=G(x-a)$ on the lattice. The finite graph versions
hold with the corresponding correlations. Equation \eqref{eq:one}
uses switching at $u,x$. For \eqref{eq:two} switch on the first visit
event $u\in C_a$. Under sources $au,ux$ the probability of connecting
$v$ to $u$ is at most the sum of the probabilities for $au,\varnothing$
and $\varnothing,ux$. Indeed the probability of disconnection is the
expectation under two sourceless currents of
$\ind_{\{u\notin C_v\}}r_{au}r_{ux}$ with
$r_{ij}=G_{C_v^c}(i,j)/G(i,j)$, by conditioning on $C_v$.
Use $r_{au}r_{ux}\ge r_{au}+r_{ux}-1$ and the same conditioning for
each individual factor. On a disconnection event each source pair
avoids $C_v$, since both pairs have $u$ as an endpoint. The result
follows from \eqref{eq:one}.

\subsection{A joint test under a change of colours}
The test below can compare counts far apart in a single current.
After changing the sources we want to read its two inputs in
different currents. Preserving each marginal separately would
leave open the value of such a comparison.

Use a finite graph without loops, allowing separately indexed
bonds with the same ends. Write $J,K$ for the two lists of
nonnegative strengths, including zeros for missing bonds. For a
bounded function $H$ write
\[
 \mathcal S_{J,K}^{A,B}[H]=
   \sum_{\partial n=A,\ \partial m=B} w_J(n)w_K(m)H(n,m).
\]
This is the raw sum, before division by the two sourceless
partition functions. For fixed total $N=n+m$ give its units
distinct labels on each bond. If $I,O$ are disjoint sets of
bonds, write $N[I],N[O]$ for their sets of units and $n_I,n_O$
for the corresponding count restrictions. For a set of vertices
$\Delta$, let $\mathcal T_\Delta$ be the event that the total
admits a subset $t$ of its labelled units satisfying
\begin{equation}\label{eq:testedtoggle}
     \partial t=\Delta,\qquad t\cap N[I]=\varnothing,\qquad
                                N[O]\subset t .
\end{equation}

\begin{lemma}[Switching a joint test]\label{lem:testedtoggle}
Suppose $J=K$ off $I\cup O$. Obtain $J',K'$ by exchanging the
two strengths on every bond of $O$ only. If $P$ is an event of
the total contained in $\mathcal T_\Delta$, then for every
bounded $F$,
\begin{equation}\label{eq:rawtoggle}
 \mathcal S_{J,K}^{A,B}[\ind_P F(N,n_I,n_O)]
   =\mathcal S_{J',K'}^{A\triangle\Delta,B\triangle\Delta}
                  [\ind_P F(N,n_I,m_O)] .
\end{equation}
At each fixed total outside $\mathcal T_\Delta$ the two joint
count restrictions have disjoint supports in the respective
source classes.

There is also an error bound. Now take $J=K$ everywhere and
allow \emph{any} event $P$ of totals admitting a subset of
boundary $\Delta$ without the two count constraints. Then
for $|F|\le M$
\begin{align}
 \Big|\cW^{A,B}[\ind_P F(N,n_I,n_O)] &-
    \cW^{A\triangle\Delta,B\triangle\Delta}
                        [\ind_P F(N,n_I,m_O)]\Big|\notag\\
 &\le 2M\,\cW^{A\triangle\Delta,B\triangle\Delta}
                 [P\setminus\mathcal T_\Delta].\label{eq:togglebad}
\end{align}
\end{lemma}
\begin{proof}
Colour $n_f$ of the $N_f$ units on each bond red. Its remaining
units are blue. The weight per labelled colouring is
\[
             \prod_f\frac{J_f^{n_f}K_f^{m_f}}{N_f!},
\]
since there are $\binom{N_f}{n_f}$ choices on bond $f$.
The sums are absolutely convergent by the product exponential
series, so one can sum over totals last.

There is a direct decision rule for \eqref{eq:testedtoggle}.
In the graph of units off $I\cup O$, every component, including
an isolated vertex, must contain an even number of vertices of
$\Delta\triangle\partial N[O]$. This follows by summing degrees
in that component. Conversely, pair those vertices inside each
component, take the symmetric difference of paths joining the
pairs, and add $N[O]$. In particular, one witnessing colouring
may prove existence, after which we fix \emph{one} solution
for the whole total, for instance the least in a fixed ordering.

Flipping the colours of $t$ changes both boundaries by $\Delta$.
The red counts on $I$ are fixed and the red counts on $O$ become
blue counts there. The individual weights are preserved, because
on $O$ we also exchange the strengths, and on all free bonds
they agree. The same flip reverses the map. This proves
\eqref{eq:rawtoggle}. If just one pair of colourings in the two
classes had matching observations, we could permute the labels
of the second along each tested bond so that its red units
agree with the first red units on $I$ and the first blue units
on $O$. The symmetric difference of the two red sets would
then satisfy \eqref{eq:testedtoggle}. This proves disjointness.
For \eqref{eq:togglebad}, use \eqref{eq:rawtoggle} on
$P\cap\mathcal T_\Delta$. The ordinary switch identifies the
two untested masses on the remainder. Bound each tested sum
there by $M$ times this mass. The common sourceless denominator
is unchanged.
\end{proof}

For a switch on a common annulus of two differing graphs take
$I$ to be its complementary bonds and $O=\varnothing$. Both
individual counts off the annulus can be held fixed, since $N$
and $n_I$ determine $m_I$. For a visit to $z$ under
$py,\varnothing$ on a single graph, take $P$ to be connection
of $p,z,y$ in the sum and $\Delta=zy$. This $P$ is exactly the
visit event on the original side and holds automatically on the
$pz,zy$ side, including coincidences. The ordinary toggle exists
on $P$. Thus the error in a joint test can be bounded on the
latter side without dividing by either source correlation.

\begin{corollary}[Partition function defect]\label{cor:partitiondefect}
Write $Z_D$ for the sourceless partition function on $D$,
and $D-I$ for deletion of the indicated bonds. Take two
independent sourceless currents under $\PP_{D,D-I-O}$ on $D$
and $D-I-O$ respectively. Let $C$ denote the event that a
component of their sum meets both the set of endpoints of $I$
and that of $O$. Then
\begin{equation}\label{eq:partdefect}
 \frac{Z_{D-O}Z_{D-I}}{Z_D Z_{D-I-O}}
     =\PP_{D,D-I-O}(\mathcal T_\varnothing)
     \ge 1-\PP_{D,D-I-O}(C).
\end{equation}
\end{corollary}
\begin{proof}
Use \eqref{eq:rawtoggle} with $A=B=\Delta=\varnothing$,
$P=\mathcal T_\varnothing$ and $F=1$. On the exchanged graphs
$D-O,D-I$, every colouring of positive weight supplies a witness
for $P$, namely all the blue units. Hence the right hand side of
\eqref{eq:rawtoggle} is the full product $Z_{D-O}Z_{D-I}$.
On the original graphs, outside $C$ the union of all units in
components meeting the endpoints of $O$ has empty boundary
and satisfies both constraints. This proves \eqref{eq:partdefect}.
\end{proof}

For a partial reduction $J_f\mapsto J'_f$ split the bond into
two parallel bonds of strengths $J'_f,J_f-J'_f$ and delete the
second. Summing the two counts at fixed total gives the original
factorial weight by the binomial theorem. Thus the identity
applies on the split graph, with only the bonds to be deleted
in $I,O$. The crossing event projects to the original graph
because summing parallel counts preserves support.

\subsection{Reflected currents and the cost of a cut}\label{sec:drycuts}

We prove \cref{prop:dplattice} by adapting
\cite[Section 2]{dp}. The sharp-length criterion measures the
cost of disconnecting the origin from the exterior. We will try
to build a cheap set around the origin. At scales where no such
set exists the spin correlations that pay for it must be large.
The reason for reflecting a current is that the price of a cut
then involves a \emph{difference} of two spin correlations. This
difference vanishes at the face, where an undiscounted correlation
would be too expensive.

\paragraph{One plane.}
Fix an integer axial plane $H$, its reflection $R$ and a finite
$R$-invariant free volume $D$. The plane separates the two open
halves of the graph. We work with coupling $\beta$ on all bonds.
For one current $n$ double its counts by $N_f=n_f+n_{Rf}$.
Call a vertex wet if it reaches $H$ in $N$ and let $U$ be the wet
set. This is equivalent to folding both halves onto the chosen
closed half. Along $H$ doubled bonds play no role in reaching $H$.

For $y$ in that closed half, on any event of $N$ requiring $y$
wet, the mass $\cW_D^A$ equals the mass with sources
$A\triangle\{y,Ry\}$, with the pair read modulo two. Indeed,
if $y\notin H$, take a path in the chosen half up to its first
point on $H$. Fix all plane counts. On each orbit of two bonds
label the units of the folded total and colour them by the half
they came from. The factorial weights make the weight per
colouring constant. Choose the path and one unit per path bond
from the uncoloured labels. Changing the chosen colours toggles
$y$ and $Ry$ in the original boundary. The two changes at the
plane cancel. This is an involution and preserves the whole
doubled configuration. For $y\in H$ the switch is empty.

For $a,x,y$ on the chosen side, including the plane, this gives
\begin{equation}\label{eq:wet}
 \cW_D^\varnothing[y\in U]=G_D(y,Ry),\qquad
 \cW_D^{ax}[x\notin U]=G_D(a,x)-G_D(a,Rx).
\end{equation}
In the first identity sources $y,Ry$ force a path to $H$.
In the second use the switch on $\{x\in U\}$ and the forced
contact for sources $a,Rx$. When a pair cancels, the relevant
contact is automatic if its site is on the plane.

\begin{lemma}[A directed exit at one plane]\label{lem:foldexit}
Under these assumptions,
\begin{equation}\label{eq:foldexit}
 \cW_D^\varnothing\!\left[\ind_{\{y\in U\}}G_{D\setminus U}(a,x)\right]
 \le [G_D(a,x)-G_D(a,Rx)]G_D(y,Ry).
\end{equation}
\end{lemma}
\begin{proof}
Expose the folded components meeting $H$, including both
original counts on every incident bond orbit. All boundary
counts are zero. Fixing $U$ and these counts leaves arbitrary
sourceless counts on $D\setminus U$ with their original weights.
Inserting $a,x$ there gives exactly the left side as
\[
       \cW_D^{ax}[a,x\notin U,\ y\in U].
\]
The zero convention when either site is erased is necessary
even for $a=x$.

Now partition this last mass by $K$, the union of the component
of $x$ in $N$ with its reflected image. On the tested event $K$
contains both $a,x$, misses the plane and excludes $y,Ry$.
These conditions on $K$ persist when we switch $y,Ry$ using
the wet event. After switching, discard the requirement that $y$
be wet. The event specifying $K$ reads only incident counts,
with zero boundary. Thus for this fixed $K$ the new mass is at
most the original $\cW_D^{ax}$ mass specifying $K$ times
$G_{D\setminus K}(y,Ry)\le G_D(y,Ry)$. Every retained $K$
still forces $x$ dry. Sum and apply \eqref{eq:wet}.
\end{proof}

\paragraph{A minimisation before the free limit.}
Put $B=\Lambda_N$ for $N\ge2$. Take $H$ through one face
of $B$, choosing the half that contains $B$. Over sets
$0\in A\subset B$ avoiding this plane minimise
\[
       C_B(A)=
       \sum_{\substack{x\in A,\ y\in B\setminus A\\x\sim y}}G_A(0,x),
       \qquad M_H=\min_A C_B(A).
\]
This is a finite problem in $B$. In a symmetric $D\supset B$
test it with $A=B\setminus U$ when zero is dry. Every exit
counted in $C_B(A)$ has $y$ wet, and by Griffiths
$G_A(0,x)\le G_{D\setminus U}(0,x)$. Apply
\eqref{eq:wet} and \eqref{eq:foldexit} and exhaust the lattice
by symmetric $D$, at fixed $B$, to obtain
\[
 M_H(1-G(R0))\le
 P_H:=\sum_{\substack{x,y\in B\\ x\sim y}}
                 [G(x)-G(Rx)]G(Ry-y).
\]
The correlation limit is the free one since the union of any
finite volume with its image is admissible. In particular no
folded cluster has to be followed to infinity. For $N\ge n_0$
we have $G(R0)\le I/(1+2N)^2\le1/2$.

Choose one minimiser for each of the eight faces and intersect
them to obtain $S$. Then $0\in S\subset\Lambda_{N-1}$. Every
exit $x\in S$, $y\notin S$ has $y\in B$ and is counted by
at least one minimiser $A$ for which $y\notin A$. We have
$G_S(0,x)\le G_A(0,x)$. If no set of diameter at most
$2(N-1)$ containing zero has exit sum below $1/2$, it follows that
\begin{equation}\label{eq:faces}
      \tfrac12 \le \beta\sum_H M_H\le 2\beta\sum_H P_H .
\end{equation}
The sets were chosen separately, so there is no joint
probability of eight dry events to estimate. All $P_H$ are equal
by the symmetries of the lattice. This proves \eqref{eq:DPinput}
in its stated range for sufficiently large $N$.

\begin{proof}[Proof of \cref{prop:dplattice}]
Take $N=4n$. Write $s(x)$ for the signed coordinate towards the
chosen face, so that $H$ is given by $s(x)=4n$. If $s(x)\le2n$,
then $|Ry-y|\ge 4n-2\ge n$. These ordered pairs cost at most
$8S_{4n}G(ne)$ by \eqref{eq:mms}. At the face itself the
difference is zero. For $2n<s(x)<4n$ put $k+1=4n-s(x)$.
The axial unit bound following \eqref{eq:grad} applies along
the entire segment of length $2(k+1)$ from $x$ to $Rx$, giving
\[
       n[G(x)-G(Rx)]\le 15(k+1)G(ne).
\]
Since $4n-s(y)\ge k$, we also have $G(Ry-y)\le G(ke)$,
including $k=0$. Each value of $k$ accounts for at most
$8(8n+1)^3\le8\cdot729 n^3$ ordered pairs. Consequently
\[
 P_H\le 87480\,G(ne)
       \left(S_{4n}+n^2\sum_{k=0}^{4n}(k+2)G(ke)\right).
\]
Insert this in \eqref{eq:faces} and use $32\cdot87480=2799360$.
\end{proof}

\subsection{Limits, weighted endpoints and the temperature derivative}
The infinite-volume currents here are free-box limits. To keep track of
the normalisation fix a finite set $H$ of observed bonds in a box $D$
and write $D\setminus H$ for deletion of just these bonds. For counts
$k$ on $H$, independence of the weight factors gives
\begin{equation}\label{eq:fixedcounts}
 \cW_D^A[n|_H=k]=
 \frac{w_H(k)\av{\sigma_{A\triangle\partial k}}_{D\setminus H}}
 {\displaystyle\sum_\ell w_H(\ell)
                     \av{\sigma_{\partial\ell}}_{D\setminus H}} .
\end{equation}
Indeed the denominator is $Z_D^\varnothing/Z_{D\setminus H}^\varnothing$
and is at least one by the term $\ell=0$. Each exterior correlation
increases with the box and is bounded by one. Since $\sum_k w_H(k)
=\exp(\sum_{f\in H}J_f)$, the entire count law on this fixed window
converges in total variation. The limits are consistent by projection,
hence define a measure on all edge counts. Its mass is the limiting
correlation. For an admissible fixed normaliser, a finite configuration
of positive weight and Griffiths give a strictly positive limiting
mass, so the probability limit exists as well. These statements apply
to any fixed nonnegative assignment of couplings. They give no
uniform estimate for a growing window.

For a double current with sources $A,B$, the finite-box unnormalised
mass of $z\link v$ is bounded by
$\av{\sigma_{A\triangle zv}}\av{\sigma_{B\triangle zv}}$ by switching.
For fixed $z,A,B$ and remote $v$, each expectation is bounded by the
sum of $G(v,u)$ over the remaining sources $u$, by the usual pairing
bound with one specified site. This last bound follows by adding one
sourceless current, pairing $v$ with some other source in its component,
and switching. Thus exponentially small connection tails at fixed
$\beta<\beta_c$ justify limits of cluster events, including pivots, by
a boundary union bound. Every endpoint sum used below can first be
truncated. For ordinary pairs domination follows from $G_\Lambda\le G$,
and for one moving endpoint with additional fixed sources one
uses the same pairing bound. When both endpoints of a pair
are summed without anchoring either, we use a required visit
at a fixed site, switching to put one endpoint in each of
two factors, or an explicit summable bound.
One may equivalently use unnormalised measures throughout, dividing
endpoint sums in finite boxes by the infinite $\chi$ and then taking
limits.

Write $\PP^{a*}$ for the law obtained by choosing $x$ with probability
$G(a,x)/\chi$ and drawing a current of sources $ax$. Asterisks in
different factors mean independent choices. Set
\[
 \Q=\PP^{0*,e*},\quad A_R=\{0\nlink e\text{ in the sum restricted to }
 \Lambda_R\},\quad q_R=\Q(A_R),\quad q_\infty=\lim_{R\to\infty}q_R.
\]

For a pair of finite terminals $a,b$ let $W_D^{ab}(K)$ be
the $\cW_D^{ab,\varnothing}$ mass of $C_a=K$ in the sum.
Write $D-K$ for the induced complement in $D$.
With $U_4$ the fourth cumulant, define the interaction and the
disconnection mass by
\begin{align}
 I_D(a,x;b,y)&=\cW_D^{ax,by}[a\link b]=-\tfrac12 U_{4,D}(a,x,b,y),
                                                 \label{eq:Idef}\\
 J_D(ax,by)&=\cW_D^{ax,by}[a\nlink b]
               =G_D(a,x)G_D(b,y)-I_D(a,x;b,y)\notag\\
            &=\sum_K W_D^{ax}(K) G_{D-K}(b,y).
                                                 \label{eq:Jdef}
\end{align}
For \eqref{eq:Idef} consider the total with sources $axby$
and none. Sum the three indicators that $a$ is connected
to $x,b,y$ respectively. Their sum is one if the labels split
in two pairs and three if all are connected, by parity, counting
repetitions. Switch on each indicator, and on the event of
a single component for these labels. This gives the cumulant
formula and full symmetry of $I_D$. For \eqref{eq:Jdef} expose
$C_a$ on disconnection. On the complement the other current
has the sources $by$, giving exactly the displayed factor,
including the case $b=y$. Thus with
$A_K^D=G_D-G_{D-K}$ we have
\begin{equation}\label{eq:exchangeI}
      I_D(a,x;b,y)=\sum_K W_D^{ax}(K) A_K^D(b,y).
\end{equation}
The superscript $D$ and the subscript on the measures are
often omitted on the full lattice.

\subsection{The two-point derivative}
The product rule for spin covariances and \eqref{eq:Idef} give
\begin{equation}\label{eq:bondrule}
 \partial_{J_{ab}}G_D(x,y)=
 \Cov_D(\sigma_x\sigma_y,\sigma_a\sigma_b)=
             J_D(ax,by)+J_D(ay,bx).
\end{equation}
The notation distinguishes the coupling $J_{ab}$ from the
disconnection mass, which always takes two pairs as arguments.

The current identity \cite[(5.10)--(5.11)]{ag}, see also
\cite[(4.4)]{iic}, takes the form
\begin{equation}\label{eq:Fprime}
 F'(t)=8q_\infty.
\end{equation}
Indeed differentiate the two-point function and sum over its other endpoint
and over unoriented edges. The two disconnection terms then
amount to summing over all oriented bonds. Translating one edge endpoint to
the origin gives $8\chi^2q_\infty$ for $\partial_\beta\chi$.
\paragraph{Justification of differentiation.}
On a compact interval of nonnegative couplings with upper endpoint
$\gamma<\beta_c$, a finite-box spin product supported on $P$ has
slope between zero and $4|P|\chi(\gamma)$. Indeed, its covariance
with a bond $ab$ is the mass with sources $A\triangle ab,\varnothing$
in which $a\nlink b$, by switching $a,b$. By parity the component of
$a$ then meets $P$. Switch $a,z$ for each possible $z\in P$ and
drop the connection. The resulting bound is
$\sum_{z\in P}G_\gamma(z-a)$, since the other correlation is at
most one. Count four positive orientations out of $a$. This proves
continuity of each limiting finite-string correlation throughout
the interval, in particular of both four-spin polynomials in
\eqref{eq:bondrule}.

For $x=0$, $b=a+e_i$, the two nonnegative summands are bounded by
\[
 G_\gamma(-a)G_\gamma(y-b),\qquad
 G_\gamma(y-a)G_\gamma(-b).
\]
Their sum over $a,i,y$ is $8\chi(\gamma)^2$. Integrate the finite
derivative first, pass to the limit by domination and use continuity
of the limiting sum to recover the derivative. Missing endpoints
are omitted before forming source pairs. Polynomial weights in $y$
are allowed by subcritical exponential decay. For the interpretation
of the answer via $q_\infty$, one may first use an observation box
containing $0,e$. At fixed terminals, any discrepancy between
connection in that box and in the ambient graph requires a path
to its boundary. The preceding exponential tail estimate is uniform
in the larger graph. Finally the full terminal weight is dominated
by $G(x)G(y-e)/\chi^2$. Coordinate permutations, reflections and
translations make the contribution the same for all eight directions.

For divergence at the threshold one can use the finite-set criterion
of \cite[Section 2]{dct}. A finite free row sum at $\beta_c$ would
make the exit sum $\sum_{u\in S,v\notin S:\,u\sim v}
(\tanh\beta_c)G_{S,\beta_c}(0,u)$ strictly less than one for some
large box $S$, by the smallness of the boundary tail. The strict
inequality persists above $\beta_c$ by finite-volume continuity.
Iterating the finite-set inequality gives a summable row there
and vanishing plus magnetisation, a contradiction. Each fixed
free two-point function is left continuous, being an increasing
supremum of continuous functions of $\beta$. Thus $\chi$ diverges
from below by monotone convergence. Consequently $F(0+)=0$,
$F(t)\le 8t$ and $\chi\ge(8t)^{-1}$.

\subsection{A direct derivative for the interaction}
\label{sec:iderv}

A deletion decreases the interaction mass. This fact is needed when
a random component is removed before testing an encounter. The
two-current proof below keeps the labels of one differentiated bond.
It gives the sign for the fourth cumulant without using the coefficient
theory of the higher cumulants.

\begin{proposition}\label{prop:iderv}
On a finite zero-field ferromagnetic graph $D$, let $uv$ be the bond
whose strength varies. The other couplings are held fixed.
Write $X=(x,b,y)$, and in a sum over $j\in X$ use $k,l$ for the
other two entries. All entries, including $p,u,v$, are labelled
and may coincide. With the two assignments $(s,t)=(u,v),(v,u)$,
\begin{align}
 \partial_{J_{uv}} I_D(p,x;b,y)
   = \sum_{(s,t)}\sum_K W_D^{ps}(K)
    \bigg[ I_{D-K}(t,x;b,y)
     +\sum_{j\in X} G_{D-K}(t,j) A_K^D(k,l)\bigg].
 \label{eq:iderv}
\end{align}
Every summand is nonnegative. In particular, decreasing any set of
couplings or deleting any set of vertices can only decrease $I$,
also in free limits with fixed terminal weights that are nonnegative.
\end{proposition}

\begin{proof}
Write $g(L)=\av{\sigma_L}_D$ for a list $L$ with repetitions and
use a dot for differentiation in $J_{uv}$. Thus
$\dot g(L)=g(Luv)-g(L)g(uv)$. From \eqref{eq:Idef},
\begin{align*}
 2\dot I_D(p,x;b,y) &=2\sum_{j\in X}\dot g(pj)g(kl)-E,\\
 E &=g(pXuv)-g(pX)g(uv)
         +\sum_{j\in X}\big[g(pjuv)g(kl)-g(pj)g(kluv)\big].
\end{align*}
In this subtraction the products of three correlations cancel.
The first sum, before multiplication by two, is by
\eqref{eq:bondrule} and \eqref{eq:Jdef}
\[
       \sum_{(s,t)}\sum_K W_D^{ps}(K)
             \sum_{j\in X}G_{D-K}(t,j)g(kl).
\]

To evaluate $E$, take the mass $\cW_D^{pXuv,\varnothing}$.
Write $[i\sim j]$ for connection in the sum and $[B]$ for any
indicator. Switching one pair at a time gives $E$ as the integral of
\[
    1-[u\sim v]+\sum_{j\in X}\big([k\sim l]-[p\sim j]\big).
\]
Let $B_{st}$ require that among the six labelled occurrences the
component of $p$ contains precisely $p,s$. We claim the indicator
expression equals
\begin{equation}\label{eq:sixmarks}
 \sum_{(s,t)} [B_{st}]\left(1+\sum_{j\in X}[t\sim j]\right).
\end{equation}
Indeed, if $p\sim x$, the two indicators involving $b$ and the two
involving $y$ cancel, leaving $[b\sim y]-[u\sim v]$. This vanishes
by parity of the number of labels per component. The same argument
works for either other entry of $X$. In the remaining case $p$
meets exactly one of $u,v$, say $s$. For the four remaining labels
$[k\sim l]=[t\sim j]$, again by parity. This proves
\eqref{eq:sixmarks}, also for repeated sites.

On $B_{st}$ expose the component $K$ of $p$. Its internal counts
have sources $ps,\varnothing$ and all crossing counts vanish.
The complementary counts have sources $tX,\varnothing$.
Their mass, with the normaliser on $D-K$, is multiplied by
$W_D^{ps}(K)$, since the latter already includes two sourceless
partition functions on the complement divided by the corresponding
ones on $D$. The indicators of $t\sim j$ can each be switched on
that complement. Thus
\[
 E=\sum_{(s,t)}\sum_K W_D^{ps}(K)
 \left[g_{D-K}(tX)+\sum_{j\in X}G_{D-K}(t,j)G_{D-K}(k,l)\right],
\]
where every product containing a deleted labelled vertex has value
zero, even with repetitions. Using \eqref{eq:Idef} once more gives
\eqref{eq:iderv}.

Positivity follows from \eqref{eq:Idef} and Griffiths. Integrate
along the line segment between two ordered coupling profiles.
For a vertex deletion first erase the incident couplings. If a
designated site disappears the claimed inequality instead follows
from $I_D\ge0$. For fixed sites \eqref{eq:Idef} passes to the free
limit by spin convergence. The weighted statement follows by
nonnegative summation with unchanged weights.
\end{proof}

\subsection{A bound with a deleted set}\label{sec:depletion}
The Aizenman--Graham inequality \cite[Proposition 4.1]{ag}
bounds the fourth Ursell function by a temperature response
times two propagators, plus contact terms. We will use the
form before their application of Griffiths to the second
propagator, see \cite[Lemma 6.2 and (6.15)--(6.17)]{ag}
and compare \cite[Remark 4.4]{iic}. We include a proof
using a switch off a fixed component, inspired by the
three-replica argument of Crawford and Ioffe
\cite[Section 4, case 3(b)]{ci}. No monotonicity assertion for
single currents is needed.

Let $K$ be the
$x$-component of a double current of sources $xu,\varnothing$.
The correlation $G_{K^c}$ is zero if an endpoint is missing.
In the following statement we allow arbitrary finite graphs with
couplings $J_{uv}\ge0$ in the exponent, counted once per bond.
We sum over both orientations.

\begin{proposition}\label{prop:ag}
For all $x,a,y,b$ one has
\begin{align}
 I(x,a;y,b)
 &\le G(x,a) G(y,x) G(x,b) \notag\\
 &\quad+\sum_{(u,v)}\tanh(J_{uv})\, G(v,a)G(x,u)
    \E^{xu,\varnothing}\big[G_{K^c}(y,v)G_{K^c}(v,b)\big].
 \label{eq:ag}
\end{align}
\end{proposition}
\begin{proof}
First fix a set $C$ deterministically and put $H=D-C$.
For $x\notin C$ take two currents $n,m$ on $D,H$ of sources
$xa,\varnothing$, each with its own vacuum denominator.
Switching $x,a$ on the common bonds of their sum gives
\[
 A_C^D(x,a)=\cW_{D,H}^{xa,\varnothing}
              [x\nlink a\text{ off }C].
\]
Indeed the complementary mass switches to the whole mass with
sources $\varnothing,xa$, since the second current then provides
a path. If $a\in C$ this mass is zero.

On failure, the component of $x$ off $C$ contains $x$ but misses
$a$. By parity of $n$ some bond leaving it has odd $n$-count.
Its far endpoint belongs to $C$, since otherwise the bond would
enlarge the component. Bound the failure indicator by the sum
over all oriented bonds $(u,v)$ of
\[
    \ind_{\{n_{uv}\ {\rm odd}\}}
    \ind_{\{v\in C,\ x\link u\ {\rm off}\ C\}} .
\]
This bound drops the failure test and any rule selecting a first
bond. For each summand the second indicator ignores the marked
bond, so we can sum all odd counts there and replace them by all
even counts. This changes the first boundary by $uv$ and contributes
$\sinh J_{uv}/\cosh J_{uv}=\tanh J_{uv}$. Drop the even restriction,
switch $x,u$ between the two currents off $C$ using their uncoloured
sum there, and discard the path constraint. The sources are now
$va,xu$. Including also $x\in C$ gives
\begin{equation}\label{eq:depletedexit}
 A_C^D(x,a)\le\ind_{\{x\in C\}}G_D(x,a)+
 \sum_{(u,v):v\in C}\tanh J_{uv}\,G_D(v,a)G_H(x,u).
\end{equation}

Average against $W_D^{yb}(C)$ and use \eqref{eq:exchangeI}.
The first term gives the contact by \eqref{eq:one}. In each
bond term use the marked exchange
\begin{equation}\label{eq:markedexit}
 \sum_{C\ni v} W_D^{yb}(C)G_{D-C}(x,u)=
 \sum_K W_D^{xu}(K)G_{D-K}(y,v)G_{D-K}(v,b).
\end{equation}
These are the two orders of exposing the components in
$\cW_D^{xu,yb}[x\nlink y,\,y\link v]$. On the right use
\eqref{eq:one} on $D-K$. This proves \eqref{eq:ag} with repeated
labels allowed, without dividing by a possibly zero source mass.
\end{proof}

One useful weaker form replaces $G_{K^c}(v,b)$ by $G(v,b)$.
The remaining expectation times $G(x,u)$ equals
$J(xu,yv)$ by \eqref{eq:Jdef}. Put $a=b=0$, and sum over $x,y$.
In a finite box $D$ the left side is $\chi_D(0)^2$ since both
components contain zero. The contact term is
$\sum_{x\in D} G_D(0,x)^2\chi_D(x)$, bounded above by $B_\infty\chi$.
For each fixed oriented bond $(u,v)$ the disconnection mass is
dominated by $G(x-u)G(y-v)$ and converges by \eqref{eq:Idef}.
The summed term, with both propagators, is bounded by
$\chi^2G(v)^2$. Pass to the limit first in the terminal sum and
then in the sum over $v$ for each direction. The terminal sum
for one oriented bond tends to $\chi^2q_\infty$. Dividing by
$\chi^2$ gives
\begin{equation}\label{eq:ag-bound}
 1\le B_\infty/\chi+ 8(\tanh\beta) B_\infty q_\infty
              \le B_\infty/\chi+8\beta B_\infty q_\infty.
\end{equation}
This recovers the classical order of the susceptibility upper bound
without a separate mass upper estimate. Indeed
$B_\infty-B_R\le C\chi/R^2$ by \eqref{eq:mms}. Taking $R=\lceil
\sqrt{\chi}\rceil$ gives $B_\infty\lesssim 1+\log\chi$.
Since $\chi\to\infty$, \eqref{eq:Fprime} implies
\[
 (1+\log(1/F))F'\gtrsim 1.
\]
Integrating, $F(2+\log(1/F))\gtrsim t$. The function on the
left is increasing for small positive $F$ and takes a value
$\sim c t$ at $F=ct/T$, whence
\begin{equation}\label{eq:upper}
 \chi\lesssim T/t,\qquad B_\infty\lesssim T,\qquad
 q_\infty\gtrsim B_\infty^{-1}.
\end{equation}

We use the following radii and estimates at small $t$:
\begin{align}
   R_*&=\lfloor t^{-1/10}\rfloor,\qquad
     \rho=t^{-1/2}T^{-100},\qquad \rho_2=t^{-1/2}T^{-4},\notag\\
    c t^{-1/2}&\le L_*\le C t^{-1/2}T,\qquad
       B\asymp B_{R_*},\qquad \log T\lesssim B\lesssim T .
                                               \label{eq:bcompare}
\end{align}
For the length compare $\chi$ with $L_*^2$ as in
\cref{sec:inputs}. For the bubble use \eqref{eq:slide}
with upper radius $\lceil\sqrt\chi\rceil\le R_*^6$ for small $t$,
the tail bound above, and \cref{lem:hardy}.
By \eqref{eq:bondrule}, $0\le\partial_\beta G(x)\le8B$
for every $x$, by Cauchy--Schwarz. Integration gives
\begin{equation}\label{eq:temperatureG}
  0\le G^\circ-G\lesssim t(1+T),\qquad
          G\sim G^\circ\ \text{ uniformly on }\Lambda_{C\rho_2}
                  \ \text{ for every fixed } C .
\end{equation}
Use \eqref{eq:coarselow} for the second estimate.
Under $\PP^{a*}$ the probability that the endpoint is within
radius $r\ge1$ of $a$ is $S_r/\chi\lesssim r^2/\chi$.

\section{Deleting a component and marking visits}\label{sec:clocks}
\subsection{A finite Markov chain}
Start with a finite induced graph $D$, and extend its matrices by
zero. Take a double sourceless current there and give each vertex
an independent rate-one exponential clock. Delete the whole current
component of each vertex whose clock has rung. The undeleted vertex
set $D_s$ evolves as a Markov chain. Indeed one can expose components
only when hit by a clock. At every step, conditionally on the
components exposed, the unexposed part is a fresh sourceless pair
on the remaining induced graph. This follows because the counts
across the boundary of each exposed component are zero.
The clocks on the remaining sites restart by memorylessness.
In particular, for a function $f$ of the vertex set its generator is
\[
 {\cal L} f(D)=\sum_{z\in D}\E_D^{\varnothing,\varnothing}
       [ f(D\setminus C_z)-f(D)],
\]
where $C_z$ is the component of $z$ in the sum.
Let $P_s$ denote this semigroup, and put
$L_s^D(x,y)=P_s G_\cdot(x,y)(D)=\E_D G_{D_s}(x,y)$.
For the rest of this section $\beta$ is the starting inverse
temperature and the time $s$ is separate from $\beta$.

\begin{lemma}\label{lem:clock}
With the supplemented mass from \cref{sec:currents},
\begin{align}
 L_s^D(x,y)&=\sum_K W_D^{xy}(K)e^{-s|K|},\label{eq:clockL}\\
 \partial_s L_s^D(x,y)&=-\E_D (G_{D_s}^2)(x,y),\label{eq:clockG}
\end{align}
where the square in \eqref{eq:clockG} is matrix multiplication.
\end{lemma}
\begin{proof}
For a deterministic set of rings $S$, expose all components meeting
it. In the $xy,\varnothing$ mass where $C_x$ avoids $S$, their
weight is the same as in the sourceless pair up to the ratio
$G_{D'}(x,y)$ on the complement $D'$ of those components. This proves
\eqref{eq:clockL} on averaging over $S$. Differentiate at zero and
use \eqref{eq:one} for each $z\in K$. The semigroup property gives
\eqref{eq:clockG} at all times.
\end{proof}

The same proof works for clocks of rates $f_z\ge0$.
Use $e^{-s\sum_{z\in K}f_z}$ in \eqref{eq:clockL} and
$G_{D_s}\operatorname{diag}(f)G_{D_s}$ in \eqref{eq:clockG}.
We record the deletion bound implied by the proof. Whenever $x,y\in D$ and $U\subset D$ we have
\begin{equation}\label{eq:hole}
 0\le A_U^D(x,y)
   \le \sum_{K:K\cap U\ne\varnothing} W_D^{xy}(K)
   \le \sum_{z\in U}G_D(x,z)G_D(z,y).
\end{equation}
Indeed $G_{D\setminus U}$ is at least the expectation of the
correlation after removing all clusters meeting $U$. The latter is
the $W_D^{xy}$ mass on clusters missing $U$, as in the proof of
\cref{lem:clock}. Use \eqref{eq:one} and a union bound. This proof
is valid also with arbitrary nonnegative couplings.

\subsection{A direct bound for three visits}
\label{sec:threevisit}

The Laplace argument below needs only three marked sites. Here is a
proof at that order using the four-spin identity. It also gives a unit
coefficient for each ordering of the marks.

\begin{lemma}\label{lem:threevisit}
On a finite graph $D$ with arbitrary nonnegative couplings, let
$x,y$ be the terminals and $(z_1,z_2,z_3)$ three labelled marks.
All five sites may repeat. Suppress $D$ on full-graph quantities.
Then
\begin{equation}\label{eq:threevisit}
 \sum_{K\supseteq\{z_1,z_2,z_3\}} W^{xy}(K)
 \le \sum_{\pi\in\mathfrak S_3}
 G(x,z_{\pi(1)})G(z_{\pi(1)},z_{\pi(2)})
 G(z_{\pi(2)},z_{\pi(3)})G(z_{\pi(3)},y).
\end{equation}
\end{lemma}

\begin{proof}
Write $(i,j,k)$ for any ordering of the three labels, using the
same letters for their sites. Put
\[
 H_x=\av{\sigma_x\sigma_i\sigma_j\sigma_k},\qquad
 a_i=G(x,i)G(j,k),\qquad p_i=G(y,i)G(j,k).
\]
Here and below a sum over $i$ runs over the three labels, with
$j,k$ the two other labels. By \eqref{eq:Idef} and \eqref{eq:Jdef}
the defects
\[
 d=\sum_i a_i-H_x=2 I(x,i;j,k),\qquad
 e=\sum_i p_i-H_y=2 I(y,i;j,k)
\]
are independent of the distinguished label $i$, and
$0\le d\le2a_i$, $0\le e\le2p_i$ for each $i$.

\paragraph{Separate the three diagonal terms.}
Let $T$ be the left side of \eqref{eq:threevisit} and set
$R_K=G_{D-K}(j,k)$ for the chosen $i$. We claim
\begin{equation}\label{eq:threeidentity}
 H_xH_y=T+\sum_i D_i,\qquad
 D_i=\sum_{K\ni i} W^{xy}(K)\,R_K^2 .
\end{equation}
Use currents with sources $xijk,yijk$, whose total has boundary
$xy$. The component $K$ of $x$ contains $y$. The first colour
has even boundary in $K$, so $K$ contains an odd number of the
three labels, counting repetitions. If it contains all three,
switch $y,i$ and then $j,k$ to get sources $xy,\varnothing$.
Each path can be fixed from the uncoloured labelled total,
so both switches preserve $K$ and are reversible. This gives $T$.

If only $i$ is in $K$, switch just $y,i$, obtaining sources
$xyjk,jk$. The counts across the boundary of $K$ are zero.
The inside has the same weight as in the supplemented $xy$ mass,
and each outside current has sources $jk$ instead of no sources.
This gives the factor $R_K^2$. The convention that a deleted
endpoint gives zero, including for $j=k$, allows the sum in
$D_i$ to run over all $K\ni i$.

\paragraph{Expose the other component first.}
We need a lower bound for $D_i$. We first estimate the same
sum with just one factor of $R_K$. Disconnection and one visit give
\begin{equation}\label{eq:threeexchange}
 \sum_{K\ni i} W^{xy}(K)R_K
   = \sum_L W^{jk}(L)\,G_{D-L}(x,i)G_{D-L}(i,y).
\end{equation}
Indeed, in the mass with sources $xy,jk$ require $x\nlink j$
and $i\in C_x$. Exposing $C_x=K$ gives the left side. Exposing
$C_j=L$ gives the right side by \eqref{eq:one} on $D-L$,
since the weight vanishes if any of $x,i,y$ is in $L$.

Both losses $G(x,i)-G_{D-L}(x,i)$ and $G(y,i)-G_{D-L}(y,i)$
are nonnegative. Expand the product on the right of
\eqref{eq:threeexchange} and drop their product. The two single
losses integrate to $d/2$ and $e/2$ by \eqref{eq:exchangeI}.
Thus, putting $P=a_i p_i$, $b=d p_i+e a_i$ and
$U=G(j,k)\sum_{K\ni i}W^{xy}(K)R_K$, we have
\[
             2U\ge 2P-b,\qquad U^2\le P D_i .
\]
The second inequality is Cauchy--Schwarz with
$\sum_{K\ni i}W^{xy}(K)=G(x,i)G(i,y)$.

\paragraph{Cancel the defects.}
If $b<2P$, we have $P>0$ and
\[
 D_i-P+b\ge \frac{b^2}{4P}\ge de.
\]
If $b\ge 2P$, we have $D_i-P+b\ge b/2\ge de/2$ since
$d\le 2a_i$ and $e\le 2p_i$. This case includes $P=0$.
Inserting the resulting three lower bounds into
\eqref{eq:threeidentity} yields
\[
 T\le \Big(\sum_i a_i-d\Big)\Big(\sum_i p_i-e\Big)
       -\sum_i\big(a_i p_i-d p_i-e a_i+de/2\big)
   =\sum_{i\ne j}a_i p_j-de/2 .
\]
Each off-diagonal product is one chain from $x$ to $y$, entering
at label $i$ and leaving at label $j$.
\end{proof}

For prescribed nonnegative terminal weights $h$ with $G_Dh\le1$,
sum \eqref{eq:threevisit} over $x,y$ with weight $h_xh_y$.
For the marks $o,p,q$ the mass of a simultaneous visit is at most
\[
 2\big(G(o,p)G(p,q)+G(o,p)G(o,q)+G(o,q)G(p,q)\big).
\]
The two orientations give the factor two. Squaring for two
independent components and using Cauchy--Schwarz gives a factor
$12$ in front of the sum of the three squared products.
With $h_x=1/\chi$ the row bound holds by domination by the
full-lattice correlation. Passing to subcritical free limits as
in \cref{sec:currents} gives \eqref{eq:palmsecondpath}.

\subsection{A coefficient comparison on subgraphs}
\label{sec:fieldlabels}

We need to bound the cost of several visits to a current component,
even when earlier explorations have erased some bonds. We give a
labelled switching proof of the coefficient comparison of
Camia--Jiang--Newman \cite{cjnerr}. The proof uses a finite change
of a single coupling. It also works on a disconnected graph.

On a finite graph $D$ write
\[
 F_D(f)=\av{e^{i f^\top\sigma}}_D,\qquad
 \Phi_D=-\log F_D,\qquad L_x=\partial_{f_x}\Phi_D,\qquad
 R_K=F_{D\setminus K}/F_D .
\]
Use the branch at zero and set every field on a deleted site to zero.
All equalities may be read coefficient by coefficient at $f=0$.
Write $P[A]$ for the derivative of a function $P$ in a finite list
of occurrences $A$. Each occurrence has a label and a site.
The sites may coincide. Thus $P[\varnothing]=P(0)$ and
\[
 (PQ)[A]=\sum_{A_1\sqcup A_2=A}P[A_1]Q[A_2].
\]
Since $F_D(0)=1$, division by $F_D$ uses only finitely many terms
at each order. Our main identity is
\begin{equation}\label{eq:cjn}
 \Phi_{D,xy}=\partial_{f_y} L_x
    =\sum_K W_D^{xy}(K)R_K^2,\qquad
 R_K^2=\exp\{2(\Phi_D-\Phi_{D\setminus K})\}.
\end{equation}

\paragraph{Switch a field label.}
Start with the real generating function
$g_D(h)=\av{\exp(h^\top\sigma)}_D$ and use subscripts after a comma
for derivatives. We claim
\begin{equation}\label{eq:labelledfield}
 g_{D,xy}g_D-g_{D,x}g_{D,y}
     =\sum_K W_D^{xy}(K) g_{D\setminus K}^2 .
\end{equation}
Fix a list $A$. Allocate its labels between the two currents, keeping
the uncoloured labelled total fixed. A label toggles the source
parity at its site in the current to which it is allocated.
In the first product, $x,y$ are both additional sources in colour one.
In the second, $x$ is in colour one and $y$ in colour two.
Let $K$ be the component of $y$ in the total.

If $K$ meets a label from $A$, take the first such occurrence
in a fixed order. Change its allocation and toggle between the
colours along a fixed path in the total from its site to $y$.
Use the empty path if its site is $y$. Both the label and the path
are selected before looking at any colour. The operation exchanges
the two products and is an involution preserving the factorial
weights. These terms cancel.

If $K$ misses all labels, the second product is impossible by
parity in colour two, and in the first $K$ must contain $x$.
No bond across $K$ is occupied. Summing the internal counts gives
the coefficient $W_D^{xy}(K)$ with two empty-source partition
functions on the complement, and the remaining factors are
derivatives of $g_{D\setminus K}$ in the respective lists.
A single occurrence on a deleted site would set the derivative
to zero, even if its parity were cancelled by another occurrence
there. This gives exactly the right side of \eqref{eq:labelledfield}.
Putting $h=if$ changes the left side to
$-F_{D,xy}F_D+F_{D,x}F_{D,y}$. Division by $F_D^2$ proves
\eqref{eq:cjn}, also for $x=y$ and the singleton component.

\paragraph{Control the signs without differentiating an inequality.}
Write $L^K_x=\partial_{f_x}\Phi_{D\setminus K}$, with value zero for
$x\in K$. For any two labelled sites define
\[
 H_{uv}=G_D(u,v)-\Phi_{D,uv}+L_uL_v
       =G_D(u,v)+F_{D,uv}/F_D .
\]
This is $\partial_{J_{uv}}\Phi_D$ for a variable bond. The formula
also gives $H_{uu}=0$. We have
$\partial_{f_x}R_K=R_K(L_x-L^K_x)$. Apply this rule in
\eqref{eq:cjn} to compute the third derivative of $\Phi$ in
two ways, first with the pair $uw$ and then with $vw$.
In their average the terms with $L_v,L_u$ cancel the derivative
of $L_uL_v$ in $H$. Consequently
\begin{align}
 \partial_{f_w}H_{uv}
 &=\sum_K W_D^{uw}(K)R_K^2 L^K_v
   +\sum_K W_D^{vw}(K)R_K^2 L^K_u .
 \label{eq:cjnH}
\end{align}
Here $H_{uv}(0)=0$.

Increase the bond $uv$ by $s\ge0$ and denote the new functions by
primes. Multiplication of the spin weight by
$\cosh s+\sigma_u\sigma_v\sinh s$ gives
\begin{align}
 F'_D&=F_D(1-aH_{uv}),\qquad
 a=\frac{\sinh s}{\cosh s+G_D(u,v)\sinh s}\ge0,\notag\\
 (1-aH_{uv})(L'_x-L_x)&=a\partial_{f_x}H_{uv}.
 \label{eq:bondsecant}
\end{align}
The second equality follows by taking the logarithmic derivative
of the first. Its denominator has constant term one.

Induct simultaneously over \emph{all} nonnegative couplings on the
fixed vertex and bond sets. Suppose the coefficients of $L_x,R_K$
are nonnegative through order $n$. The assertion at zero holds
because $L_x(0)=0$ and $R_K(0)=1$. In $L^K_x$ one can erase all
incident couplings and then exclude every label on $K$, so the
same assertion holds there. By \eqref{eq:cjnH} the coefficients of
$H$ are nonnegative through order $n+1$.
Use $(1-aH)^{-1}=\sum_{j\ge0}(aH)^j$ in \eqref{eq:bondsecant}.
This gives $L'_x-L_x$ coefficientwise nonnegative through order
$n$. Turning on one bond at a time now gives $L_x-L^K_x\ge0$
through that order. If the derivative uses a deleted site, the
second term is zero and the original sign hypothesis suffices.
Thus $\partial_{f_x}R_K=R_K(L_x-L^K_x)$ and \eqref{eq:cjn}
advance both assertions to order $n+1$.

In particular all coefficients of $\Phi_D$ and $H$ are nonnegative.
Odd orders of $\Phi_D$ vanish by global spin reversal. Equivalently
$(-1)^{k-1}\kappa_{2k,D}$ is entrywise nonnegative and increasing
in each coupling. Adding vertices preserves the comparison by
first adjoining isolated spins. Every fixed cumulant passes to
the free limit since it is a polynomial in finitely many spin
correlations.

\subsection{Several visits from the coefficient inequalities}
For $x,y$ and a list $z_1,\ldots,z_k$, on any finite ferromagnetic
graph we have
\begin{equation}\label{eq:manyvisit}
 \sum_{K\supset\{z_1,\ldots,z_k\}} W^{xy}(K)
 \le C_k\sum_{\pi\in\mathfrak S_k}
  G(x,z_{\pi(1)})\left(\prod_{i=1}^{k-1}
                G(z_{\pi(i)},z_{\pi(i+1)})\right)G(z_{\pi(k)},y).
\end{equation}
The point is that the product can be required to form a single
chain. No sharp combinatorial factor is needed.

To see this, use \eqref{eq:cjn}. Write $\Phi[A]$ for the derivative
at zero in the list $A$ with occurrences distinguished by labels.
All its entries are nonnegative. The left hand side of
\eqref{eq:manyvisit} multiplied by $2^k$ is at most
$\Phi[x,y,z_1,z_1,\ldots,z_k,z_k]$.
Indeed take the partition of the $2k$ derivatives of the exponential
into the indicated pairs. On a visited set each such second
derivative of $2(\Phi_D-\Phi_{D\setminus K})$ is $2$.
All other contributions are nonnegative by the coefficient
comparison. For any two chosen legs $u,v$ of a derivative of even
order $m\ge4$, denote the remaining list by $C$. Then
\begin{equation}\label{eq:splitphi}
   \Phi[u,v,C]\le
           \sum_{A\sqcup A'=C}\Phi[u,A]\Phi[v,A'] .
\end{equation}
This is positivity of the coefficients of $H_{uv}$ proved after
\eqref{eq:cjnH}. One can add a bond with initial coupling zero if
needed. For coincident sites it follows with equality from
$\Phi_{,uu}=1+\Phi_{,u}^2$.

Here is a rule for iterating \eqref{eq:splitphi}. At any stage
regard each factor as a vertex with its labelled legs. Put a link
between the two occurrences of each $z_i$, and one more link
between the $x,y$ legs. Initially this multigraph consists of one
vertex with loops. It is connected and Eulerian. At a vertex of
degree at least four choose two legs consecutive through the
\emph{exterior} of that vertex on an Euler tour, from a departure
to the next arrival (a loop is allowed). Split at those two legs
using \eqref{eq:splitphi}. Every nonzero term has even degrees at
the two new vertices. They remain connected by the exterior part
of the tour, so the whole graph stays connected. Repetition ends
with all degrees two, since the total degree is fixed and each
step increases the number of vertices. The result is one cycle.
Removing the distinguished $xy$ link gives precisely a product on
the right of \eqref{eq:manyvisit}.

We will use a bound on the \emph{total} number of chains,
counting their multiplicities before collecting terms. A
factor of degree $2l$ costs at most $N_l$ terminal terms,
where
\[
 N_1=1,\qquad N_l=\sum_{i=1}^{l-1}
             \binom{2l-2}{2i-1}N_i N_{l-i}.
\]
More generally the number of terminal terms from any
product of factors is bounded by the product of the
corresponding $N_l$. Induct on the total number of
legs minus twice the number of factors. Each split
decreases this integer by two, and $2i-1$ of the
remaining legs join the first of the two chosen legs.
The bound follows from the recurrence, even when
the choices used to retain connectivity depend on all
the factors. In fact $N_l\le(2l-1)!$ by induction, since
each of the $l-1$ terms is bounded by $(2l-2)!$. Thus
\begin{equation}\label{eq:chaincount}
       N_{k+1}\le(2k+1)!\le(Ck)^{2k}
                           \qquad (k\ge1).
\end{equation}
The choices of legs depend only on the links and the allocation
of labels. We may therefore make the same choices for all spatial
assignments of the marks. For any nonnegative weight $w$, summing
the ordered chains with the same weight on each occurrence of a
mark gives
\begin{equation}\label{eq:weightedchain}
 2^k\sum_K W^{xy}(K)\left(\sum_{z\in K}w(z)\right)^k
    \le (2k+1)!\,\big[G(\operatorname{diag}(w)G)^k\big](x,y).
\end{equation}
Indeed each final order gives the indicated matrix product by
renaming the summation variables. There is no further factor $k!$.
This proves \eqref{eq:manyvisit} and the summed form used in
the annular estimates.

\subsection{Exchanging the order of exposure}
For a cluster $C_c$ at $c$ in a double sourceless current
and arbitrary $p$ we have on any finite graph
\begin{align}
 \E^{\varnothing,\varnothing}[
     \ind_{\{p\in C_c\}} A_{C_c}(b,y)]
   &=G(c,p)^2 G(b,y)
     -\sum_K W^{by}(K)G_{K^c}(c,p)^2\notag\\
   &\le 2G(c,p) I(b,y;c,p).\label{eq:loopresponse}
\end{align}
Indeed, for the subtracted term use sources $by,\varnothing$ with
$c$ separated from $b$ and $p$ in the component of $c$. Condition
first on the component of $c$, or instead first on the component of
$b$. In its complement the probability of the visit to $p$ is a
squared correlation. Factoring the difference of squares gives
the inequality by
$\sum_K W^{by}(K)A_K(c,p)=I(b,y;c,p)$, which follows by the
same conditioning.

The clock and coefficient arguments also apply with any
subset of edges removed or their couplings decreased. In
particular, increasing the couplings back to their full
values can be used to dominate a four-point interaction
$I_D$ by $I$ without an additional constant.

\subsection{Single-current observations and trails}
\begin{lemma}[Removing sources on an explored set]\label{lem:peel}
Fix a vertex set $S$ and an event $H$ determined by the components of
a current meeting $S$, including all counts on their incident edges.
For a current of sources $a x$,
\[
 \cW^{ax}\big[H,\ \cC(a)\cap S=\varnothing\big]
 \le G(a,x)\PP^\varnothing[H].
\]
The inequality also holds for nonnegative tests and after fixing an
independent current. When $S$ is specified by the test, the comparison
can be summed over its possible deterministic values if the tests on
the right are disjoint.
\end{lemma}
\begin{proof}
For $a\ne x$ the source vertices are in the same cluster. Condition on the
union $T$ of all clusters meeting $S$, together with their counts. All
edges to the complement vanish. If $a,x\notin T$ the only change from the
sourceless sum is the factor $G_{T^c}(a,x)\le G(a,x)$ on the remaining
graph. For $a=x$ drop the extra restriction.
\end{proof}

We recall the elementary backbone estimates used below. Order incident
edges, start at a source $a$, and repeatedly take the first as yet
unexamined odd edge, testing earlier edges for evenness. Stop on reaching
the other source $x$. Parity ensures an edge is available until then.
For $x=a$ take the trivial path. This gives a trail $\Gamma$.
The conditional law on unexamined edges is sourceless on that graph, and
every examined edge touches the trail. For successive visits in this order,
\begin{equation}\label{eq:chain}
 G(a,x)\PP^{ax}(\Gamma\text{ visits }u\text{ then }v)
 \le G(a,u)G(u,v)G(v,x).
\end{equation}
For a single visit omit the middle factor and one vertex. These are the
chain bounds, see \cite[Proposition 4.6]{iic}. One direct proof stops on
first hitting $u$. With the parities of the examined edges fixed, their
weight times the remaining sourceless partition function, divided by the
original sourceless partition function, is the prefix weight. Its sum is
at most $G(a,u)$, since the same prefixes are allowed when targeting $u$.
The continuation has sources $u,x$ on the unexamined graph, with partition
ratio bounded by $G(u,x)$. Stop again at $v$ to get \eqref{eq:chain}.
These bounds also cover returns to the same marked vertex by using the
single-visit estimate.

\section{Crossings in a fixed power gap}\label{sec:crossings}

The next estimates allow the ratio of the logarithms of two radii
to be arbitrarily close to one. A boundary union bound by itself
would lose powers of the radii. Two devices will replace that bound.
We pay for a short crossing by lowering couplings only in the region
it crosses, and remove sources on an entire local component if it is
disjoint from the two single-current source clusters.

Write $\langle a\rangle=1+|a|$ and $L(m)=(\log(2+m))^8$.
All bounds on unnormalised masses are valid first in finite graphs.
We may pass to the lattice as in \cref{sec:currents}.
In bounds on the mass of a hit or an exit, we allow arbitrary
nearest-neighbour subgraphs and couplings $0\le J_f\le\beta$,
using the corresponding correlations and partition functions in
the definition of the mass. View absent bonds as having strength zero.

\begin{lemma}[Short paths under a change of couplings]\label{lem:softpath}
On a finite graph take $J_f\ge0$, costs $\ell_f\ge0$, and
$J'_f=e^{-\ell_f}J_f$. Use independent currents with respective
couplings $J,J'$, and divide their mass by
$Z_J^\varnothing Z_{J'}^\varnothing$.
Write $E_{D,R}$ for the event that some subset of the units
of their sum has boundary $D$ and total cost at most $R$,
counting $\ell_f$ per unit of bond $f$. Then
\begin{equation}\label{eq:softtoggle}
 \cW_{J,J'}^{A,B}[E_{D,R}]
 \le e^R\av{\sigma_{A\triangle D}}_J\,
             \av{\sigma_{B\triangle D}}_{J'} .
\end{equation}
For a window of lattice vertices $U$ and $s\ge0$ take $\ell_f=s$
for edges internal to $U$, zero elsewhere. Let $H_{a,z}(U,r)$
be the event that a \emph{single} current has a path from $a$
to $z$ using at most $r$ distinct vertices of $U$. Then
\begin{equation}\label{eq:softsingle}
   \cW_J^{ay}[H_{a,z}(U,r)]
   \le e^{sr}G_{J'}(a,z)G_J(z,y).
\end{equation}
For a supplemented pair on the \emph{original} graph one also has
\begin{equation}\label{eq:softmark}
   \sum_{\substack{K\ni z\\|K\cap U|\le r}} W_J^{ay}(K)
   \le e^{sr}G_{J'}(a,z)G_J(z,y).
\end{equation}
Here $r\ge0$ and repeated vertices are allowed. Designated
endpoints on a deleted site give zero mass on the left.
\end{lemma}

\begin{proof}
Fix the total $N$ and label its units on each edge. A colouring
has weight $\prod_f 1/N(f)!$ times the product of $J_f$ or
$J'_f$ over units according to colour. Summing over the
$\prod_f\binom{N(f)}{n(f)}$ choices for the first current $n$
recovers both factorials. On $E_{D,R}$ fix one witnessing subset,
for instance the first in a fixed order on the labelled total.
Toggle all its units. This is an involution on colourings since
the total and therefore the choice of subset are unchanged.
Each changed factor in the original weight is at most
$e^{\ell_f}$ times its replacement, including when $J_f=0$.
The boundary of each colour changes by $D$, and we may drop
$E_{D,R}$ on the right. This proves \eqref{eq:softtoggle}.

For \eqref{eq:softsingle} add a sourceless copy on $J'$.
Erase loops from a witnessing path in the first colour.
Each internal edge of the resulting path has a distinct departure
vertex in $U$. Taking one unit on each edge proves
$E_{az,sr}$. For $a=z$ the empty set suffices. This witness shows
existence only. We enlarge the event to $E_{az,sr}$ before
choosing a common toggle for all colourings.
Apply \eqref{eq:softtoggle} with $A=ay$, $B=\varnothing$.

For \eqref{eq:softmark} first switch as in \eqref{eq:one},
retaining the size test on the sum. The sources are now
$az,zy$ on two copies with coupling $J$. By parity the first
current contains a path from $a$ to $z$ inside $K$, so its
mass is bounded by \eqref{eq:softsingle} with terminal $z$.
Dropping the restriction on the other current costs its full
mass $G_J(z,y)$. This proves the claim.
\end{proof}

\paragraph{Summing terminals.}
In \eqref{eq:softsingle} and \eqref{eq:softmark}, for a nonnegative
weight $h_y$ replace the last factor by
$\sum_y G_J(z,y)h_y\le f_h(z):=\sum_y G(z,y)h_y$.
This also allows restrictions depending on the graph or on $y$
when dropped in an upper bound. A union over a finite set $P$
of possible marks thus costs at most
\begin{equation}\label{eq:softrow}
      e^{sr}\sum_{z\in P}G_{J'}(a,z) f_h(z).
\end{equation}
Use the full-lattice normaliser even for reduced graphs.
For $h_y=1/\chi$ this gives $f_h=1$. For
$h_y=\ind_{\{y=v\}}/G(b,v)$ it gives $G(z,v)/G(b,v)$.
If $G(b,v)\ge c |v-b|^{-2}(\log(2+|v-b|))^{-C}$
and $|z-b|\le |v-b|/4$ with $b\ne v$, this ratio is
$1+O(|z-b|(\log(2+|v-b|))^C/|v-b|)$ by \eqref{eq:grad}.
Finally, for $h_y=e^{\lambda\cdot(y-b)}/\sum_x G(x)e^{\lambda\cdot x}$
with finite denominator and real $\lambda$, one has
$f_h(z)=e^{\lambda\cdot(z-b)}$. In particular
$\sup_{P}f_h\le e^{2\|\lambda\|_2\sup_{z\in P}|z-b|}$ in
the maximum norm. These formulas use only nonnegative summation
and the ambient translation symmetry.

\begin{lemma}[Hitting and exiting]\label{lem:hitexit}
Let $K$ have mass $W^{ay}$ on the indicated graph. Uniformly in
large $m$ we have
\begin{align}
 \sum_{K:K\cap\Lambda_m\ne\varnothing} W^{ay}(K)
 &\lesssim m^2 L(m)\langle a\rangle^{-2}\langle y\rangle^{-2}
       &&(|a|,|y|\ge 4m),\label{eq:hitbox}\\
 \sum_{K:K\not\subset \Lambda_m} W^{ay}(K)
 &\lesssim m^{-2}L(m)
       &&(|a|,|y|\le m/4).\label{eq:exitbox}
\end{align}
In \eqref{eq:hitbox}, summing over unrestricted $y$ with weight
$1/\chi$ gives the same bound without $\langle y\rangle^{-2}$.
The same estimates hold for the component of $a$ in the first
current alone.
\end{lemma}
\begin{proof}
Use the costs of \cref{lem:softpath} with
$s=L(m)/m^2$ on edges internal to a window $U$. Write a prime
for the new system, with couplings $J'_f=e^{-\ell_f}J_f$.
If $z$ lies at distance at least $c_1 m$ from the complement of $U$
and $a$ is at distance at least $c_1m$ from $z$, then
\begin{equation}\label{eq:weakcollar}
 G'(a,z)\le C_A m^{-A}\langle a-z\rangle^{-2}
\end{equation}
for any fixed $A>0$, with constants depending also on $c_1>0$.
To see the separation in this estimate take the lattice box $S$
of radius $k=\lfloor c_1m/3\rfloor$ centred at $z$. A second
system with strengths $J''_f=e^{-s}J_f$ on \emph{all} bonds
agrees with the primed one on bonds internal to $S$.
The following vertex form of the Simon--Lieb bound suffices:
\begin{equation}\label{eq:collarvertex}
 G'(z,a)\le\sum_{|u-z|=k}G''(z,u)G'(u,a).
\end{equation}
Use currents with sources $za,\varnothing$ on the two systems.
A source path of the first reaches some such $u$ inside $S$.
Replace the event by the union of connections to $u$ in the
sum restricted to $S$. For each $u$ switch $z,u$ on just those
common bonds, holding the counts on all other bonds fixed, and
drop the connection constraint. This gives \eqref{eq:collarvertex}
with exactly the original vacuum denominators.

Griffiths bounds $G''$ by the full lattice at $\beta_c e^{-s}$.
Its sharp length is $O(s^{-1/2}\log(1/s))=O(m/\log^3 m)$ by
\eqref{eq:bcompare} with temperature deficit
$\beta_c(1-e^{-s})\asymp s$. Thus each term $G''(z,u)$ is
$O(\exp(-c\log^3 m))$ by \eqref{eq:sharpdecay}.
There are $O(m^3)$ marks and
$G'(u,a)\lesssim\langle a-z\rangle^{-2}$, proving
\eqref{eq:weakcollar}. One may also sum the last leg before
using the bound, at cost at most $\chi$.

For a hit take $U=\Lambda_{2m}$. For $|K\cap U|<1/s$ use
\eqref{eq:softmark} and sum $eG'(a,z)G_J(z,y)$ over
$z\in\Lambda_m$. By \eqref{eq:weakcollar} and the infrared bound
the cost is $O_A(m^{4-A}\langle a\rangle^{-2}\langle y\rangle^{-2})$.
For the remaining part use
$s\sum_{z\in U}G_J(a,z)G_J(z,y)$ by \eqref{eq:one}.
This proves \eqref{eq:hitbox}, including its summed version
using \eqref{eq:softrow} and $\sum_yG_J(z,y)\le\chi$.
For an exit take $U=\{m/3\le |z|\le3m/4\}$. When
$|K\cap U|<1/s$, use a mark $|z|=\lfloor m/2\rfloor$ in
\eqref{eq:softmark} at cost $O_A(m^{-A})$ after summation.
Otherwise the same one-visit sum costs
$O(s m^4 m^{-4})$. Adding a sourceless current gives the
single-current estimates.
\end{proof}

\paragraph{A short initial path.}
Take $m$ large, $|a-y|\ge 2m$ and $C_1>0$. The unnormalised
mass of single currents with a path from $a$ to distance $m$
using at most $C_1m^2/L(m)$ distinct sites is at most
\begin{equation}\label{eq:shortprefix}
      C_{A,C_1}m^{-A}\langle a-y\rangle^{-2}
\end{equation}
for any fixed $A>0$. Indeed take $U$ to be the whole graph,
$s=L(m)/m^2$ and $P=\{z:|z-a|=m\}$ in \eqref{eq:softrow}.
The cost factor is $e^{C_1}$ and
$G_J(z,y)\lesssim\langle a-y\rangle^{-2}$. Apply
\eqref{eq:weakcollar} on the ambient lattice with all couplings
reduced, absorbing even a crude count $C m^4$ of marks by
increasing $A$. With arbitrary terminal weights $h$ the bound is
$C_{A,C_1} m^{-A}\sup_P f_h$, without any endpoint restriction.
The same conclusion holds for a source trail of length at most
$C_1 m^2/L(m)$ up to its first visit to distance $m$, by increasing
$C_1$ to allow the starting site.

\begin{lemma}[A crossing away from sources]\label{lem:neutral}
On a common finite set of lattice sites take two independent
nearest-neighbour currents with
strengths $0\le J_f,\widetilde J_f\le\beta_c$ and source strings $ax,by$.
Allow all these vertices to coincide. If $a\ne x$, designate the
component of $a$ in the entire first \emph{single} current.
For $a=x$ designate no component. Do likewise in the second colour.
Fix integers $m,M$ sufficiently large with $M\ge32m$. Assume equality
of the strengths only on the bonds with both ends in
$\{m\le |z|\le M\}$. Restrict their sum to these bonds. Let $N_0$
count its components meeting both levels $2m,\lfloor M/2\rfloor$
and missing both designated components. Then, uniformly in the
ambient graph, strengths and terminals,
\begin{equation}\label{eq:neutralmass}
 \cW_{J,\widetilde J}^{ax,by}[N_0]
 \le C\,G_J(a,x)G_{\widetilde J}(b,y)
               L(m)L(M)\,m^2/M^2 .
\end{equation}
For admissible source pairs this gives the corresponding expectation
bound by division.
\end{lemma}
\begin{proof}
For a fixed candidate vertex set $S$, being a component of the
restricted sum is a test on the counts incident to $S$ in the
annulus. With the other colour fixed, the test reads counts
incident to $S$, which are part of the data of \cref{lem:peel}.
Apply that lemma first to one colour with the other held fixed,
then to the second colour with the new first one fixed. This extracts exactly the two factors $G_J(a,x)$ and
$G_{\widetilde J}(b,y)$ in an upper bound. Sum over $S$ by linearity
to count local components in the resulting sourceless pair.
We bound their expected number without assuming
that different local components remain distinct in the whole graph.

Use the two windows $U=\{m\le |x|\le4m\}$ and
$V=\{M/4\le |x|\le M\}$. For components $S$ having at least
$m^2/L(m)$ vertices in $U$ and $M^2/L(M)$ in $V$, count pairs in
$U\times V$ in the same local component. Switch in the annulus,
where the two graphs agree. The expectation is bounded by
the sum of the products of their correlations, at most
$\sum_{z\in U,w\in V}G^\circ(z-w)^2\lesssim m^4$.
Here and for the short paths below use the infrared bound at the
critical coupling. No terminal sum is taken in this lemma.
Divide by the product of the two thresholds.

It remains to count two disjoint cases. A component is
\emph{deficient} in a window if its volume there is below the
respective threshold. For each chosen pair $z,w$ in the same
component, switch $zw$ in the annulus, keeping the local component
test on the sum. The new sources are $zw,zw$. This is a single
toggle selected from the uncoloured total in the annulus, with
all other counts fixed. In particular either single current now
contains a path between $z$ and $w$. It need not stay inside the
annulus. Only its first part is used.

If $V$ is deficient, take marks at radii $2m$ and $\lfloor M/2\rfloor$,
respectively. Start the first path at $w$ and stop at distance
$\lfloor M/8\rfloor$. This segment is entirely in $S\cap V$,
since its distance from $w$ is smaller than the distance to the
annulus boundary. Thus it uses at most $M^2/L(M)$ distinct sites.
By \eqref{eq:shortprefix} with a fixed $C_1$ the first mass is at
most $C_A M^{-A-2}$, and the second at most $CM^{-2}$.
Even $C m^4 M^4$ pairs cost only $C_A m^4 M^{-A}$.

If $U$ is deficient but $V$ is not, take $|z|=2m$ and count
\emph{every} $w\in S\cap V$. Starting at $z$ and stopping at
distance $\lfloor m/2\rfloor$ gives the analogous short path in
$S\cap U$. The distance between marks is at least $M/8$, so
the product of masses is at most $C_A m^{-A}M^{-4}$. Sum over
at most $Cm^4M^4$ pairs and divide by $M^2/L(M)$, the guaranteed
number of choices of $w$. This costs $C_A m^{4-A}L(M)/M^2$.
The division matters when $M$ is very large compared to $m$.
Taking $A=10$ proves \eqref{eq:neutralmass}.
\end{proof}

\begin{corollary}[Local paths to a root]\label{cor:detnear}
Use a root $a\in\Lambda_n$, $2\le n<N$ and nonnegative weights
$h_y$ supported outside $\Lambda_{4N}$ such that
\[
             \sup_{z\in\Lambda_{2N}}\sum_y G(z,y)h_y\le C_0 .
\]
For one current with mass $\sum_y h_y\cW_D^{ay}$, the
mass that some vertex in $\Lambda_n$ is connected to $a$
but not within $\Lambda_N$ is at most
\begin{equation}\label{eq:localpath}
           C L(N)^2(n/N)^{1/2}.
\end{equation}
The same estimate holds for the component in a sum with
one more independent current, either sourceless or with the
same root and another terminal satisfying the same hypothesis.
The constant depends only on $C_0$ and the full model.
\end{corollary}

\begin{proof}
We can enlarge bounded $n$ to a fixed large constant
when using \cref{lem:neutral}, changing the bound
by at most a fixed factor. Take $n_1=(nN)^{1/2}$ and
$m=(n_1 N)^{1/2}$. We can assume
all successive ratios are large, increasing $C$ otherwise.
First consider the event that the trail from $a$ reaches
radius $N$ and subsequently visits $\Lambda_m$.
Except with mass $O_A(N^{-A})$ the initial segment up to
the first hit of radius $N$ has at least $N^2/L(N)$
distinct sites in $N/4\le |u|\le N/2$. Indeed if it has fewer,
take $U=\{N/4\le |u|\le N/2\}$, $s=L(N)/N^2$,
$r=1/s$ and $P=\{z: |z|=\lfloor 3N/8\rfloor\}$.
The trail reaches $P$ before radius $N$, so
\eqref{eq:softrow} bounds this exceptional mass by
$e C_0\sum_{z\in P}G'(a,z)$. Each mark is at distance at
least $N/10$ from the complement of the window and from
$a$, for $N$ large and $n\le N/8$. Apply \eqref{eq:weakcollar}
with an exponent absorbing the number of marks. This argument
does not require the part of the trail outside the window to
be short.

For each $u$ in the window stop on its first visit before
the boundary hit. The sum of prefix weights is at most
$G(a,u)$, and the continuation must hit $\Lambda_m$.
The proof of \eqref{eq:hitbox} on the unexamined graph
bounds its mass after summing against $h$ by
$C m^2 L(m)/N^2$, using the hypothesis on $h$ on the far
leg of the visit bound. Summing over $u$ costs at most $CN^2$
for the prefix weights, and we divide by $N^2/L(N)$,
the lower bound on the number of distinct choices.
This proves \eqref{eq:localpath} for the return event.

Absent such a return, every trail vertex in $\Lambda_m$
is connected to $a$ within $\Lambda_N$. A vertex of
$\Lambda_{n_1}$ in the single source component that is
not so connected must therefore have a path off the trail
crossing from $2n_1$ to $m/2$. Indeed follow a path up
to its first trail vertex. If the path stays within
$\Lambda_m$ it gives the required connection. Otherwise
its portion reaching $m$ before the trail suffices.
Edges with both endpoints off the trail are unexamined. Conditionally on
the trail, add a sourceless copy on the unexamined graph
and use \cref{lem:neutral} without sources at cost
$C L(N)^2(n_1/m)^2$. This proves the single-current
bound even for the larger inner box $\Lambda_{n_1}$.

In the sum, therefore, any error inside $\Lambda_n$
requires a path from $\Lambda_n$ out of $\Lambda_{n_1}$
which is not locally connected to the root. Its component
in the annulus between these radii cannot touch any single
source component. Apply \cref{lem:neutral} on the original
common graph at cost $C L(N)^2(n/n_1)^2$.
The constants from total masses are bounded by the hypothesis
on the terminal weights. This proves the corollary.
\end{proof}

\section{Mixing by repeated insertion of a visit}\label{sec:nearmix}

We use the visit insertion of \cite[Section 6]{adc}. Our
variant puts a small weight on each of many opportunities
to insert a visit. The weights are capped so that the
remaining factor is always between zero and one. Its
\emph{mean} can be estimated by switching just one visit
at a time. This gives a quantitative transmission estimate
even for unnormalised masses with strong changes of
coupling on both sides of an annulus.

\subsection{Tested edges and reduced couplings}
We first give a partition comparison used on regions away from
reductions of couplings. A sourceless partition function $Z$
uses the spin reference probability $2^{-|D|}$, or equivalently
the current convention. For a finite set $E$ of tested edges
let $Z_{-E}$ mean that these edges are removed. If couplings
outside $E$ are reduced, writing primes for the reduced system,
then for any $0\le F\le 1$ supported on $E$,
\begin{equation}\label{eq:sgdom}
  \cW'^{A}[F]\le
    \frac{Z'_{-E}/Z'}{Z_{-E}/Z}\cW^A[F].
\end{equation}
This follows by specifying the counts in $E$ and applying
Griffiths to the remaining source correlation.
The logarithm of the prefactor is nonnegative and at most
\begin{equation}\label{eq:sgcost}
 \sum_{uv\notin E}\int (G_s(u,v)-G_{s,-E}(u,v))\,|\dd J_{uv}(s)|,
\end{equation}
in fact equal to this expression for monotone interpolation.
Here and subsequently the sum is over bonds changed in the
interpolation. To pass to an infinite edge set one may
use uniform domination on every finite subset, then use a
monotone class, since all measures involved are finite.
We will also use the elementary implication that for finite
measures $\mu',\mu$ with $\mu'\le e^\epsilon\mu$,
\[
 \|\mu'-\mu\|\le |\mu'(1)-\mu(1)|+2(e^\epsilon-1)\mu(1)
                    \qquad (\epsilon\ge0).
\]
Indeed this follows by bounding the positive part.

\begin{lemma}[A partition function ratio across a gap]\label{lem:partgap}
Let $E$ be a set of inner bonds in $\Lambda_m$ and $F$
a set of exterior bonds outside $\Lambda_M$, where $M\ge 256m$.
Write
$\epsilon=C L(m)L(M)(m/M)^2$, and suppose $\epsilon\le 1/2$.
Then for any graph with the allowed couplings
\begin{equation}\label{eq:partgap}
    1\le\frac{Z Z_{-E-F}}{Z_{-E} Z_{-F}}
                        \le (1-\epsilon)^{-1}.
\end{equation}
In particular the cost in \eqref{eq:sgdom} is at most this
upper bound, for tests on either set and arbitrary reductions
on the other, irrespective of the numbers of bonds involved.
The conclusions hold with translated balls. A fixed number
of such separations may be used at cumulative logarithmic
cost $O(\sum\epsilon)$.

The joint law of the two restrictions of a single sourceless
current differs from the product of the marginals by
$O_{\rm TV}(\epsilon)$.
\end{lemma}
\begin{proof}
Use sourceless currents on $D$ and $D-E-F$, respectively,
in a finite box. If no component of the sum meets both the
endpoints of $E$ and those of $F$, exchange the colours
of all units in the components meeting the endpoints of $F$.
The result is a pair of sourceless currents on $D-F$ and
$D-E$, respectively. The operation preserves weights and
is injective since it preserves the sum. The exceptional
event requires a crossing in an annulus from scale $m$
to scale $M$, for instance the annulus with inner radius
$2m$ and outer radius $M/2$. The two graphs agree there.
Thus \cref{lem:neutral} bounds its probability by $\epsilon$.
This proves the upper bound. In fact \eqref{eq:partdefect} gives
the exact fraction retained when all feasible totals are used.
The lower bound and the
comparison of the cost for partial reductions with that
for full removals follow by Griffiths as in \eqref{eq:sgcost}.
For unions telescope the log ratios, using the result on the
intermediate graphs. For example splitting $E=E_1\cup E_2$
gives a ratio for $E_1,F$ on the original graph and one for
$E_2,F$ on $D-E_1$.

Finally use two copies on $D$ itself. The same exchange
is now a measure-preserving involution, which can be
performed even on the exceptional event. It retains the
inner counts of the first copy and puts the outer counts
of the second there unless the exceptional event occurs.
The claim follows by coupling. All bounds on laws pass to
infinite-volume restrictions as for \eqref{eq:sgdom}.
\end{proof}

\subsection{Statement and terminal conventions}

Let $\mathcal I_n$ be the edges inside $\Lambda_n$, and
$\mathcal O_N$ those with both ends outside $\Lambda_N$.
A restriction of a measure to one or both edge sets means
the law of the indicated counts. Total variation norm is
the supremum over measurable test functions of absolute
value at most one. Take
\[
   2\le n<N\le\rho_2,\qquad J=\log N,\quad
   \delta=\min\{\log(N/n),J/2\},\qquad K=\delta^{1/4}.
\]
All statements are uniform for $\delta\ge d J^\eta$, for
fixed $d>0$ and $0<\eta\le1$. In particular $\log J=o(K)$.

Use any of the following terminal weights $h^Y$, always
with full-lattice normalisations at zero:
\begin{enumerate}[label=(\roman*)]
\item $h^y(x)=\ind_{\{x=y\}}/G(y)$, for $|y|\ge N$ and
$G(y)\ge c_0\langle y\rangle^{-2}(\log(2+|y|))^{-C_0}$,
with fixed $c_0>0,C_0\ge1$. These admissible terminals
include all distances from $N$ to any fixed multiple of
$\rho_2$ with suitable constants, by
\eqref{eq:coarselow} and \eqref{eq:temperatureG}.
\item $h^*(x)=1/\chi$, giving the weighted terminal.
\item $h^\lambda(x)=e^{\lambda\cdot x}/C_\lambda$ when
$\lambda\in\R^4$, $\|\lambda\|_2 N\le C_0$ and
$C_\lambda=\sum_x G(x)e^{\lambda\cdot x}<\infty$.
These real tilts will be used for the exponential length.
\end{enumerate}
A terminal $h^Y$ in $G$ or $\cW$ denotes summation over
that site with this weight. In particular
$f_Y(z)=G(z,h^Y)$ is $G(z,y)/G(y),1,e^{\lambda\cdot z}$,
respectively. Write $\nu_{pY}$ for the \emph{probability}
law of a single current with these terminal weights from
$p$ on the full lattice, thus dividing by $f_Y(p)$.
In the third case this means centring the tilt at $p$.

Let $D_-$ denote a graph with arbitrary reductions of
couplings in $\Lambda_n$, and $D_+$ one with reductions
outside $\Lambda_N$. Write $D$ for the graph with both
sets of reductions. A reduction may be to zero. Each changed
bond must be incident to a site of the indicated region,
allowing a one-step margin. There is no bound on their
number. As before, a deleted site has
zero counts on incident edges and a mass with a terminal
there is zero.

\begin{theorem}[Transmission across an annulus]\label{thm:gap}
For $p\in\Lambda_n$, we have
\begin{equation}\label{eq:gap}
 \left.\cW_D^{p h^Y}\right|_{\mathcal I_n,\mathcal O_N}
    =
 \left.\cW_{D_-}^{p h^*}\right|_{\mathcal I_n}
        \otimes
 \left.\cW_{D_+}^{0 h^Y}\right|_{\mathcal O_N}
                  + O_{\rm TV}(e^{-c K}).
\end{equation}
One may replace $0$ in the exterior factor by any $b$
with $\log(N/(1+|b|))\ge c_2\delta$ for fixed $c_2>0$.
On both sides one may include the realised terminal site in
the exterior observation. Keep its actual site, without translating
it on changing the root. Constants may depend on all the fixed
parameters, uniformly also in $C_\lambda/\chi$. Neither factor
is separately normalised. The error is absolute in the indicated
full-lattice weights, even when a reduced mass vanishes.
\end{theorem}

\begin{corollary}\label{thm:nearmix}
For the full model and any such $Y$, $p\in\Lambda_n$,
\begin{align}
 \left\|\nu_{pY}|_{\mathcal I_n}-\nu_{p*}|_{\mathcal I_n}\right\|
       &\lesssim e^{-c K},\label{eq:betterend}\\
 \left\|\nu_{pY}|_{\mathcal I_n,\mathcal O_N}-
      \nu_{pY}|_{\mathcal I_n}\otimes\nu_{pY}|_{\mathcal O_N}\right\|
       &\lesssim e^{-c K},\label{eq:bettercov}\\
 \left\|\nu_{pY}|_{\mathcal O_N}-\nu_{0Y}|_{\mathcal O_N}\right\|
       &\lesssim e^{-c K}.\label{eq:rootmove}
\end{align}
The exterior observation in \eqref{eq:bettercov} and
\eqref{eq:rootmove} may retain the realised site.
In particular all three errors are $O_A(J^{-A})$ for
every fixed $A$. The results extend to a fixed number of
independent currents by telescoping.
\end{corollary}
\begin{proof}
Use \eqref{eq:gap} without reductions and take the marginals.
Indeed $f_Y(p)=1+O(e^{-cK})$ by \eqref{eq:grad} for the
deterministic terminals, or by the explicit formulas.
\end{proof}

\subsection{One insertion with inner and outer data}

In this proof write $\epsilon_K$ for a term of size at
most $C e^{-cK}$, with possibly different positive $C,c$ at
each occurrence. Polynomial factors in $J$ can be absorbed
by decreasing $c$. We will use only a fixed number of
successive absorptions, even in estimates with polynomially
many terms. Call a separation a gap here if the logarithms
of the two radii differ by at least $cK$ for some fixed
$c>0$.

Choose $k=\lfloor K^3\rfloor$ bands in the log interval
$[J-3\delta/4,J-\delta/4]$ in increasing order. More
precisely divide this interval into $k$ equal parts. For
part $i$ let $R_i$ have logarithm at its centre. Take
\[
  D_i=\{z:R_i/J<|z|\le R_i\},\qquad
    s_i=\sum_{z\in D_i}G(z),\qquad \mu_i(z)=G(z)/s_i\quad(z\in D_i).
\]
The band lies strictly within its part with gaps on both
sides since each part has length at least $K/2$.
We have $S_{4R_i}\lesssim s_i$ and
$s_i\gtrsim R_i^2/J$ by \eqref{eq:slidU},
\eqref{eq:coarselow} and \eqref{eq:temperatureG},
using $S_{R_i/J}\lesssim R_i^2/J^2$.
Fix radii $a_i,b_i$ with logarithms at one quarter and
three quarters of part $i$, so $D_i$ is separated by gaps
from both boundaries of this annulus. At any insertion
we may also use a deterministic terminal in a later band.
Then its normalisation is still at zero. In every case
\[
       f_Y(u)=1+\epsilon_K
          \quad(|u|\le 2b_i),\qquad
       G(p,z)/G(z)=1+\epsilon_K\quad(z\in D_i).
\]
For the first estimate with a deterministic terminal,
use \eqref{eq:grad} and
$\sup_{v\ge y}(\log v)^{C_0}/v\lesssim
(\log y)^{C_0}/y$ for large real $y$. The same argument
works for the second estimate. For the two non-point
terminal weights, the contribution of endpoints in
$\Lambda_{4 b_i}$ at any such starting site is at most
$C b_i^2/\chi=\epsilon_K$, since $C_\lambda\ge\chi$.

Use the same first current at every band and, for band
$i$, a separate independent sourceless supplement on the
same graph. Let $C_p$ be the component of $p$ in their
sum. The raw marker for this band is
$V_i=|C_p\cap D_i|/s_i$. Uniformly for $m\ge1$ integral,
\begin{equation}\label{eq:markermom}
       \cW_D^{p h^Y,\varnothing}[V_i^m]\le(Cm)^{2m}.
\end{equation}
In fact use \eqref{eq:manyvisit}, bounding by full
correlations. Each terminal ratio is bounded by a constant.
In each chain sum the other sites in reverse order, paying
at most $S_{4R_i}\le C s_i$ at each step. Use the total
chain count \eqref{eq:chaincount}. Hence capping $V_i$
at $K^2$ costs $\epsilon_K$ in mass, by applying the bound
at $m=\lfloor c' K\rfloor$ for sufficiently small fixed $c'>0$.
Indeed the tail of the first moment is at most
$K^2(Cm/K)^{2m}$. All orders here refer to the same coupling
profile and to one independent supplement. A bound on the
second moment alone would only give $O(K^{-2})$ by this argument.

Let $\widetilde V_i$ be the capped marker tested only in
$a_i\le |x|\le b_i$. For this test count connections to
radius $a_i$ within the annulus in place of connections to
$p$. We have
\begin{equation}\label{eq:markercap}
 0\le\widetilde V_i\le K^2,\qquad
       \cW_D^{p h^Y,\varnothing}[|V_i-\widetilde V_i|]=\epsilon_K .
\end{equation}
Indeed at a true visit to $z$ switch $p,z$,
obtaining a short $pz$ current and a $z h^Y$ current.
A missed visit requires exit of the short component beyond
$b_i$, of relative mass at most
$C b_i^{-2} L(b_i)/G(p,z)=\epsilon_K$ by \eqref{eq:exitbox}.
Sum with the weights of the marker. A spurious visit
requires a crossing from $a_i$ to $R_i/J$ off the full
component of $p$. After exposing that component both
remaining currents are sourceless on its complement.
Apply \cref{lem:neutral} at cost $\epsilon_K$ for any
discrepancy, then use the cap.

Let $F$ be any test of the first current up to radius $m$
ending before the band by a gap, with $m\ge n$ and
$|F|\le1$. In the applications $m=n$ or $b_{i-1}$.
Let $O$ be any test of the counts on $\mathcal O_N$ and
of the realised site $y$, with $|O|\le1$.
We have, after averaging over the supplement,
\begin{equation}\label{eq:insfull}
  \cW_D^{p h^Y,\varnothing}[F O\widetilde V_i]
    =\sum_{z\in D_i}\frac1{s_i}
               \cW_D^{pz}[F]\ \cW_D^{z h^Y}[O]+\epsilon_K .
\end{equation}
More precisely, write $n_I,n_O$ for the two count restrictions
of the first current, and $\omega$ for any earlier supplements
restricted to the inner side. For every measurable $|\Psi|\le1$
the identity in integral form is
\begin{align}
 &\sum_y h^Y(y)\cW_D^{py,\varnothing}
        [\widetilde V_i\,\Psi(n_I,\omega;n_O,y)] \notag\\
 &\quad=\frac1{s_i}\sum_{z\in D_i}\sum_y h^Y(y)
   \int\Psi(n_I,\omega;m_O,y)\,
            \cW_D^{pz}(\dd n)\cW_D^{zy}(\dd m)
                  +\epsilon_K . \label{eq:insjoint}
\end{align}
Both sides integrate $\omega$ against its independent law.
For a terminal in a later band we need only the inner observation.
In particular $\Psi$ need not be a product or a uniformly
short sum of products.

To prove it, by \eqref{eq:markercap} use the raw marker.
At a visit to $z$ switch $z,y$ for the realised endpoint
$y$. An untested switch gives the sources $pz,zy$.
To preserve the inner data and move the outer data from
the first to the second colour, use a subgraph of the
labelled total of boundary $zy$, empty on the inner
edges and containing all units with both ends outside
$\Lambda_{b_i}$. Whenever possible choose this subgraph
deterministically from the total and the sites. For
totals admitting no such choice the two untested masses
are equal by ordinary switching, so estimate the exception
on the new side. This is precisely \eqref{eq:togglebad} with
$I=\mathcal I_m$, $O=\mathcal O_{b_i}$ and $\Delta=zy$.
The desired exterior test restricts the counts further to
$\mathcal O_N$. The label $y$ and the earlier supplements
are fixed in this operation. For fixed $z$ the absolute error
before the $1/s_i$ summation is at most
\[
  2\sum_y h^Y(y)\cW_D^{pz,zy}
           [\mathcal T_{zy}^{\,c}] .
\]
If a designated terminal was removed, both summands with that
terminal are zero by convention. No inverse of a reduced
correlation occurs.

Indeed suppose $y$ is outside $\Lambda_{b_i}$, the single
$pz$ component stays inside, the single $zy$ component
misses $\Lambda_m$ and no other component of either single
colour meets both $\Lambda_m$ and the exterior of
$\Lambda_{b_i}$. Taking all single components meeting the
exterior in their respective colours verifies existence.
This is not used as a colour-dependent choice of toggle.
More explicitly, no selected component can contain a unit
of $\mathcal I_m$, since it would touch the inner box. Together
the selected components contain all exterior units, and the
only nonzero boundary they contribute is $zy$. The full
$pz$ mass of the short exit is at most $C b_i^{-2}L(b_i)$,
while $G(p,z)\gtrsim |z|^{-2}/J$ and $f_Y(z)\lesssim1$.
Endpoints $|y|\le b_i$ contribute at most
$C G(p,z)b_i^2/\chi$ and cannot occur for the point terminals. The long hit costs
$C m^2 L(m)\langle z\rangle^{-2}=\epsilon_K$ by
\eqref{eq:hitbox}, retaining the far factor
$G(u,h^Y)\lesssim1$ for $|u|\le 2m$ in both parts of
its proof, also after reduction. One may enlarge $m$ in
the gap if necessary to ensure it is large.
For a nonroot crossing in one colour expose its entire single
source component. The remaining counts are sourceless on its
complement. Add a sourceless copy there and apply
\cref{lem:neutral} on an intervening annulus. This is uniform
in the exposed set. All costs here are in full normalisations.
In particular the total switch error for the raw marker is at
most a constant times
\begin{equation}\label{eq:inserror}
 \frac1{s_i}\sum_{z\in D_i}G(p,z)
 \left[
 \frac{L(b_i)}{b_i^2G(p,z)}
 +\frac{b_i^2}{\chi}+\frac{m^2L(m)}{|z|^2}
 + L(m)L(b_i)\frac{m^2}{b_i^2}
 \right].
\end{equation}
For bounded $m$ use the enlarged fixed radius as above. All
four terms in brackets are $\epsilon_K$, by the band gaps,
the polynomial size of the logarithms and $\chi\ge(8t)^{-1}$. Since $\sum_{z\in D_i}G(p,z)/s_i$
is bounded, this proves \eqref{eq:insfull}.

\subsection{The residual and the factorisation}
Define
\[
          \lambda_0=K^{-2},\qquad
    P_i=\prod_{l<i}(1-\lambda_0\widetilde V_l)
          \quad(1\le i\le k+1).
\]
In particular $P_1=1$ and $0\le P_i\le1$.
Expectations and masses of expressions involving earlier
supplements always include their independent laws. On the
full lattice with no reductions we claim that
\begin{equation}\label{eq:prodosc}
    \E^{pY}P_i=(1-\lambda_0)^{i-1}+\epsilon_K
\end{equation}
for each remote terminal and also for any terminal in
band $i$ or a subsequent band. For each $l<i$ use
\eqref{eq:insfull} with $F=P_l$, $O=1$ to get
\[
  \E^{pY}(P_l\widetilde V_l)
     =\sum_{z\in D_l}\mu_l(z)\E^{pz}P_l+\epsilon_K .
\]
All terminal ratios and the ratio $G(p,z)/G(z)$ were
estimated above. In particular the right side is independent
of $Y$ to this accuracy. By the identity
\begin{equation}\label{eq:residual}
    1=P_i+\lambda_0\sum_{l<i}P_l\widetilde V_l ,
\end{equation}
the variation of $\E^{pY}P_i$ over the stated terminal set
is at most $C k e^{-c K}$. Now in the last insertion the
average of $\E^{pz}P_l$ can be replaced by $\E^{pY}P_l$
at that same order of accuracy. The recursion for the
mean of $P_{l+1}$ consequently multiplies the preceding
mean by $1-\lambda_0$, with additive error at most
$C(k+1)e^{-cK}$. Summing the errors up to $k$ proves
\eqref{eq:prodosc}. In particular the mean of $P_{k+1}$
is $\epsilon_K$ since $k\lambda_0\ge K-1$.
These estimates use no independence between the factors
of the product.

To transfer the last bound to $D$ use \eqref{eq:sgdom}
on the annulus of all tested edges of the product. The
logarithmic cost per current is at most
\[
    C J^{C'}\big((n/a_1)^2+(b_k/N)^2\big)
\]
by \cref{lem:partgap} applied on each side of the annulus.
When $n$ is bounded it can first be increased to a fixed
large constant.
Use an annulus enlarged by one step on both sides of the
tested bands. On the two sides telescope the changes of couplings
separately, applying the partition bound even on the intermediate
graph. The bound times $k+1$ is still $\epsilon_K$. As the
product is nonnegative and the full normaliser changes
by $1+\epsilon_K$ on moving to $p$, we get
\begin{equation}\label{eq:sgresidual}
            \cW_D^{p h^Y}[P_{k+1}]=\epsilon_K .
\end{equation}

\begin{proof}[Proof of \cref{thm:gap}]
Expand by \eqref{eq:residual} with $i=k+1$ and insert each
marker by \eqref{eq:insfull}. The last residual is negligible
in the stated norm by \eqref{eq:sgresidual}. At band $i$
the measure on the two sides, before multiplication by
$\lambda_0$, is, up to $O_{\rm TV}(e^{-cK})$,
\begin{equation}\label{eq:gapinsert}
   \sum_{z\in D_i}\frac1{s_i}
     \left.\cW_{D_-}^{pz}[P_i\,\cdot\,]\right|_{\mathcal I_n}
        \otimes
     \left.\cW_{D_+}^{z h^Y}\right|_{\mathcal O_N}.
\end{equation}
In detail the factors first have graph $D$.
Drop the outer reductions for the inner test including
the earlier supplements. By \eqref{eq:sgdom} the cost in
one direction for each measure is a factor $1+\epsilon_K$.
The total mass of the first current changes by at most
$\epsilon_K G(p,z)$ since the \emph{full mass difference}
is bounded by an exit to $N/2$ by \eqref{eq:hole} before
its union bound, and \eqref{eq:exitbox}. The supplements
have total mass one. This gives the total variation estimate
by the positive part comparison after \eqref{eq:sgcost}.
In the exterior factor drop the inner reductions by the
same argument, with a hit of $\Lambda_{2n+2}$ by the long
pair of mass $\epsilon_K$ as in the insertion. These
bounds apply to a joint test by fixing one argument at a time.
For the exterior factor use the finite-measure comparison on
\emph{counts and site together}. The one-sided inequality holds
for each $y$ with the same multiplier and the total mass change
is a sum of nonnegative differences. Thus the exterior estimate
is uniform also in tests depending on $y$. The errors are summable
in $z$ with the displayed weights. There are at most $k$
supplements to compare, a polynomial cost.

First consider $D_+$ alone and integrate out the inner
data. The first factor of \eqref{eq:gapinsert} then
has mass
\[
        G(p,z)((1-\lambda_0)^{i-1}+\epsilon_K)
\]
by \eqref{eq:prodosc}. Replace $G(p,z)$ by $G(z)$.
Thus the exterior law is, to the stated accuracy,
\[
   \sum_{i=1}^k \lambda_0(1-\lambda_0)^{i-1}
        \sum_{z\in D_i}\mu_i(z)\,
                    \cW_{D_+}^{z h^Y}|_{\mathcal O_N},
\]
independent of $p$. This proves root independence on
this exterior. It holds also for any starting site $b$
with $\log(N/(1+|b|))\ge c_2\delta$ by increasing $n$ to
cover $b$ in this comparison, since the new $\delta$ is
at least a fixed positive multiple of the original one.
There are no inner reductions in this application.

For general $D$ we can therefore replace the exterior
factors of \eqref{eq:gapinsert} by the one in
\eqref{eq:gap}, since the bands end at least $\delta/4$
below $J$ in logarithmic radius. The total cost in norm
is at most $C k\lambda_0 e^{-cK}$. The remaining sum
of inner measures equals the inner factor of
\eqref{eq:gap} up to the stated error. To see this, use
the identical expansion in $D_-$ alone with terminal $*$
and integrate out the exterior. Every exterior factor in
that expansion has exactly mass one. This proves the
theorem.
\end{proof}

\section{Local limits and a lower bound on the interaction}
\label{sec:avoidance}

\paragraph{Verification scope.} The physical pivotal lower bound is formalised; stronger local-arm limiting statements in this section require separate review.

For a site $a$ let
$\PP^{a\infty}$ denote the local weak limit of the single-current
law with sources $ay$ at $\beta_c$ as $|y|\to\infty$.
See \cite[Theorem 3.1]{iic}. In fact \cref{thm:nearmix} suffices here.
For fixed $a,y$, the free current with those sources converges locally
as $\beta\uparrow\beta_c$ by the finite-edge generating functions in
\cref{sec:currents}, since all fixed free spin products converge.
Two deterministic endpoints with $|y|,|y'|\ge N$ can both be compared
to the same weighted endpoint by \eqref{eq:betterend} at sufficiently
small $t$. Taking $t\downarrow0$ gives the Cauchy criterion in total
variation on any fixed finite edge set, by letting $N\to\infty$.
The limits are consistent, and the weighted laws $\PP^{a*}$ have
the same local limit by a final application of \eqref{eq:betterend}.

Use two independent limiting currents and put
\[
 q_n^\circ=(\PP^{0\infty}\otimes\PP^{e\infty})(A_n),\qquad
 B_n^\circ=\sum_{x\in\Lambda_n}G_{\beta_c}(x)^2 .
\]
Only connections \emph{within} $\Lambda_n$ are tested.

Set
\begin{equation}\label{eq:gdef}
      g=\frac1{\chi^4}\sum_{x,y,z}I(0,x;y,z).
\end{equation}
This nonnegative quantity is the response at fourth order
in the normalisation that will be used for the scale equations.
It is finite below criticality by
\eqref{eq:exchangeI}, \eqref{eq:hole} and \eqref{eq:one}.
The following estimate will prevent a spurious zero solution
in those equations. It uses only subcritical current identities
and translation invariance.

\begin{proposition}\label{prop:pivlower}
For $0<\beta<\beta_c$ one has
\begin{equation}\label{eq:pivlower}
              4 B g\ \ge\ (\chi^{-1}+4\sinh(2\beta)q_\infty)^4
                       \ \ge\ (8\beta q_\infty)^4 .
\end{equation}
\end{proposition}
\begin{proof}
Under $\PP^{0*,\varnothing}$ write $X$ for the terminal.
Mark an oriented bond $(u,u+e)$ if it is occupied in
the sum and removing all its units splits the component
of zero with $0,u$ on one side and $u+e,X$ on the other.
Here $e$ ranges over the eight signed directions.
The probability of this mark is
\begin{equation}\label{eq:onepiv}
            \frac{\sinh\beta\cosh\beta}\chi\sum_x J(0u,(u+e)x).
\end{equation}
Indeed across the cut the first current must have an
odd number of units, the second an even number, by parity.
After removing them, switch $u+e,X$ on their separate
side. In the reverse direction start with the two source
pairs separated. The bond is empty. Switch $u+e,X$,
then insert any odd count in the first current and
any even count in the second. These choices restore the
mark with total factor $\sinh\beta\cosh\beta$. This
includes coincidences on either side. There is no marking
if $X=0$. If we had required exactly one unit, the same
argument would give just $\beta$ in the numerator.

Summing \eqref{eq:onepiv} over $u,e$ gives $4\sinh(2\beta)\chi q_\infty$
by translation. Every mark lies in its indicated orientation
on any chosen simple path between the sources in the
\emph{single} first current. Thus if $S$ is its single
source component, with zero designated even for $X=0$,
\begin{equation}\label{eq:singlelower}
         \E |S|\ge 1+4\sinh(2\beta)\chi q_\infty .
\end{equation}

In particular this expectation is finite, since
$\E |S|\le\sum_z G(z)=\chi$ by adding the supplement
and using \eqref{eq:one}. One also obtains the simple
upper bound $4\sinh(2\beta)q_\infty\le1-\chi^{-1}$.
For the next step it is important to retain $S$ itself.
Take an independent copy $S'$ of $S$ and for $b\in\Z^4$
put $Z_b=|S\cap(b+S')|$. A positive $Z_b$ implies connection
between the two roots in the sum of the two single currents.
Consequently
\[
   \sum_b \PP(Z_b>0)\le
       \sum_b I(0,h^*;b,h^*)=\chi^2 g,\qquad
   \sum_b\E Z_b=(\E|S|)^2.
\]
Also, with $d$ a relative displacement,
\[
   \sum_b\E Z_b^2
     =\sum_d\left(\sum_x\PP(x,x+d\in S)\right)^2
     \le \sum_d(2\chi G(d))^2=4\chi^2 B.
\]
The equality follows by summing the two marks in each copy
at common displacement $d$. For the bound enlarge the single
component by a sourceless supplement and use \eqref{eq:two}
with the terminal summed. The two terms are
$G(x)G(d)$ and $G(x+d)G(d)$. All rearrangements are of
nonnegative series. Apply Cauchy--Schwarz in the joint sum
and expectation to $Z_b\ind_{\{Z_b>0\}}$ and use
\eqref{eq:singlelower}. This proves \eqref{eq:pivlower}.
\end{proof}

\section{An intersection law and a bound on the fourth cumulant}
\label{sec:intersection}

For this section take $\beta<\beta_c$, write
$h_x=1/\chi$ and $B=B_\infty$. For a finite vertex set $K$ let
\[
 \mu(K)=\sum_{x,y} h_x h_y W^{xy}(K),\qquad
 \mu_p(K)=\mu(K)\ind_{\{p\in K\}} .
\]
As in \cref{lem:clock}, $W^{xy}$ uses an independent sourceless
supplement. The measure $\mu$ has infinite mass on the lattice,
but $\mu_p$ is a probability by \eqref{eq:one}. In fact it is the
law of the component at $p$ for $\PP^{p*,p*}$, by switching at $p$.
This is a law biased by a visit, also called a Palm law.
In all uses of $h$ on an induced subgraph the normalisation is kept
at the full-lattice value. Write
\[
  m(v)=\mu_0(\{K:v\in K\}),\qquad
  \overline B_R=\frac14\sum_{|v|\le R}m(v)^2,\qquad
  \overline B=\overline B_\infty .
\]

We will first work with this visit sum as the normalisation.
It is comparable to the usual bubble. In fact
\begin{equation}\label{eq:meanmeet}
     G(v)\le m(v)\le 2G(v),\qquad
     B_R/4\le\overline B_R\le B_R .
\end{equation}
Let $C_v$ be the component of $v$ in a double sourceless
current. Write $d_C=(A_C h)(0)$, $0\le d_C\le1$.
As in \eqref{eq:two}, the probability under $\mu_0$ of
missing $v$ is $\E^{\varnothing,\varnothing}(1-d_{C_v})^2$.
In fact, on a miss the component of $v$ contains none of the
sources, and the mass on its complement is the square of
the remaining row sum against $h$. Also
$\E^{\varnothing,\varnothing}d_{C_v}=G(v)$ by the
single-site version of \eqref{eq:clockG} at time zero,
since $Gh=1$. Hence
\begin{equation}\label{eq:palmpair}
          m(v)=2G(v)-\E^{\varnothing,\varnothing}d_{C_v}^2 .
\end{equation}
These identities hold in the subcritical lattice limit by
truncating the row sums first.

Since $0\le d_{C_v}\le1$, this proves \eqref{eq:meanmeet}.
We will see after the proof of the main result that
$\overline B\sim B$. No such equivalence is needed in
the scale calculation.

\subsection{Three pairings of the same four currents}\label{sec:replica}

Here is a way to exclude a vanishing rescaled fourth cumulant without
using any annulus estimate. The point is to charge each encounter
to a site in the intersection. The charge at a site depends on
\emph{all three} ways of pairing the four currents there. The three
intersection sizes need neither be equal nor independent.

We use the four-colour argument of Huang
\cite[Proposition 3.1]{huang}, a recent preprint. We give the finite
argument below, including repeated marks. The integrated bound with
$B$ in place of $\overline B$ and no correction in
\eqref{eq:visitlower} is \cite[Theorem 1.1]{huang} in our normalisation.
Here we keep the intersection sizes in a common probability space
before estimating their contribution.

Draw four independent currents $n_i$ from $\PP^{0*}$, $1\le i\le4$.
For each pairing $\pi=ij\mid kl$ set
\[
 X_\pi=|C_0(n_i+n_j)\cap C_0(n_k+n_l)|,\qquad
 f(r)=\tfrac12\bigg(\sum_\pi r_\pi-
                      \sqrt{\sum_\pi r_\pi^2}\bigg),\quad r\in\R_+^3.
\]
Each $X_\pi$ has the same law as the size $X$ of the intersection
of two independent $\mu_0$ sets. In particular $X_\pi\ge1$ and
$\E X_\pi=\sum_v m(v)^2=4\overline B$.

\paragraph{Verification scope.} The strengthened four-colour lower bound below is an internally reconstructed analytical claim, extending the cited provisional preprint. The exact main formal derivation uses a separate pivotal lower bound. The strengthened lower bound is not asserted to have the same end-to-end formal status as the main theorem.

\begin{proposition}[Bounds in the visit normalisation]\label{prop:visitbounds}
For $0\le\beta<\beta_c$,
\begin{align}
 \E f\big((1/X_\pi)_\pi\big) &\le g\le \E(1/X), \label{eq:pairedvisits}\\
 B g\ \ge\ \overline B g &\ge
 \frac{3-\sqrt3}{8}
   \left(1+3\,\E\psi\left(\frac{X}{12\overline B}\right)\right),
 \qquad
 \psi(u)=\frac{(u-1)_+^2}{u}\quad(u>0).                \label{eq:visitlower}
\end{align}
In particular the lower bound needs no distributional limit for $X$.
\end{proposition}

\begin{lemma}[Four-colour count, after Huang]\label{lem:colourcount}
Fix four labelled marks $a_1,\ldots,a_4$ in a finite graph, allowing
coincidences. Fix a multigraph $M$ of labelled units with boundary
$a_1a_2a_3a_4$. Let $L$ count colourings with this boundary in
colour one, and $R_\pi$ count colourings with the pairs in $\pi$
as the boundaries of colours one and two. The first pair contains
label one. All unspecified colours among the four have empty
boundary. Among the $R_\pi$ colourings let $N_\pi$ count those in
which the union of colours one and two connects all four marks.
Then $N_\pi$ is independent of $\pi$ and its common value $N$ satisfies
$N\ge f((R_\pi)_\pi)$.
\end{lemma}
\begin{proof}
Fix colours three and four with even boundaries. In the remaining
multigraph each component contains an even number of marks counted
with multiplicity. Each feasible boundary of colour one admits the
same number of splits, by toggling a fixed subset of units. Feasibility
requires and suffices that the boundary be even in each component,
by pairing up vertices along paths. This applies also to isolated
vertices. If all marks lie together, all three pairings are feasible.
If they split into two pairs, just that pairing is feasible. The $L$
boundary is always feasible. Thus $N$ is common and
$L=\sum_\pi R_\pi-2N$.

We recall why $L^2\le\sum_\pi R_\pi^2$. Work over $F=\mathbb F_2^2$
with $q(p)=p_1p_2$, $J_0p=(p_2,p_1)$ and
$O_{ip}=(-1)^{q(i)+i\cdot p}/2$. At each vertex take independent
fair signs $s_p,t_p$ for $p\in F$, independently across vertices,
and put $\phi_{h,i}=\sum_p O_{ip}s_p t_{p+h}$. All mixed moments
of these sixteen variables are nonnegative. Indeed write
\[
 s_p=(-1)^{a q(p)+u\cdot p+c},\qquad
 t_p=(-1)^{b q(p)+v\cdot p+d}.
\]
The binary coefficients are independent and uniform since the
four monomials give a basis for functions on $F$. Put $\lambda=u+v$.
For $a=b$ only $i=\lambda+bJ_0 h$ can give a nonzero entry, which
then equals $2(-1)^{(v+b\lambda)\cdot h+c+d+q(\lambda)}$.
Conditional on $a,b,\lambda$ this sign is a uniform affine character
of $h$. If $a\ne b$, use
$\sum_p(-1)^{q(p)+z\cdot p}=2(-1)^{q(z)}$ to obtain
\[
 \phi_{h,i}=(-1)^{(J_0\lambda)\cdot i+(v+b\lambda)\cdot h+
                        c+d+q(\lambda)+b\,i\cdot h}.
\]
Conditional just on $a\ne b$, the four coefficients
$J_0\lambda,v+b\lambda,c+d+q(\lambda),b$ are independent uniform
vectors or bits. In either case, a product averages to zero or a
nonnegative constant by character orthogonality.

Index the four labels by the different $i\in F$. Multiply
$\prod_i\phi_{0,i}(a_i)$ by $\prod_{xy\in M}\phi(x)\cdot\phi(y)$,
with one factor for each unit. The expectation is nonnegative by
the mixed moment property. Orthogonality of $O$ also gives
\[
 \phi(x)\cdot\phi(y)=(s(x)\cdot s(y))(t(x)\cdot t(y)).
\]
In this expansion each unit receives one colour for $s$ and one for
$t$, while each label receives the same colour $p_i$ in both.
Averaging the signs counts two independent allocations with the
same prescribed boundaries. Each inserted colour must occur evenly
among the labels by the handshaking identity. For the all-equal
choice the sum of coefficients is $\sum_p\prod_i O_{ip}=-1/4$.
For a specified pairing into distinct colours the coefficient is
$1/4$, since including equal colours gives zero by orthogonality of
distinct rows. This calculation still counts labels separately
when their sites coincide. Thus the expectation is
$(\sum_\pi R_\pi^2-L^2)/4$, proving the lemma.
\end{proof}

\begin{proof}[Proof of \cref{prop:visitbounds}]
Fix $M$ as in the lemma. For $\pi=ij\mid kl$, relabel the four
colours so $i,k$ carry the pairs and $j,l$ are sourceless. Of these
$R_\pi$ allocations let $H_\pi$ count those where the marked components
in the two \emph{supplemented} groups $i,j$ and $k,l$ meet. For a
vertex $z$ let $\mathcal S_z$ be the allocations with sources $a_i z$
in each colour $i$. On $\mathcal S_z$ use $X_\pi(z)$ defined as above
with root $z$ in place of zero. Then
\[
 H_\pi=\sum_z\sum_{n\in\mathcal S_z}\frac1{X_\pi(z)} .
\]
In fact distribute each nonempty intersection equally among its
sites $z$. Hold fixed both labelled group totals. In the first
group switch $a_j z$ between colours $i,j$ along a path chosen from
their total, using the empty path for $a_j=z$. In the second group
switch $a_l z$ likewise. Conversely the two arms in each group
ensure the required visit. Both components and the reciprocal weight
are unchanged. The resulting space $\mathcal S_z$ is the same for
all three pairings.

On nonnegative vectors $f$ is nondecreasing in each coordinate and
superadditive by the triangle inequality. Hence
\[
 N\ge f(R)\ge f(H)\ge
 \sum_z\sum_{n\in\mathcal S_z}f\big((1/X_\pi(z))_\pi\big).
\]
There is also a fixed-total upper bound $N\le H_\pi$.
We detail why the comparison is between \emph{counts}.
Call colours $i,j,k,l$ red, green, blue and yellow respectively,
so red and blue carry the pairs. Let $K$ be the marked component
in red plus green. Consider any allocation where $K$ misses
the marked component of \emph{blue alone}. This includes all
$R_\pi-H_\pi$ allocations. Exchange green and blue everywhere,
then switch $a_k a_l$ between them on their common labelled
total off $K$. The original blue component supplies a path
off $K$, or the empty path for coincident surviving labels.
Choose a path by a fixed ordering using only the uncoloured
two-colour total there and the prescribed sites. The new blue counts on all bonds incident to $K$ are
the old green counts. Thus $K$ is recovered as the marked
component in red plus new blue, and the second pair lies outside.
The two-colour total used to choose the path is unchanged.
Reversing the switch and then the exchange recovers the input.
We have injected at least $R_\pi-H_\pi$ assignments into the
$R_\pi-N$ disconnected ones. No inclusion of the two meeting
events is needed.

Multiply by $\prod_e(J_e^{M_e}/M_e!)/(Z^\varnothing)^4$ and sum
over totals. The multinomial number of labelled allocations gives
the four factorial weights. In $N$ the two unused colours integrate
out, leaving $I$ by \eqref{eq:Idef}. In the rooted expressions
use four currents with prescribed arms. Thus for any $\pi$,
\begin{equation}\label{eq:fourarm}
 \sum_z \cW^{a_1z,a_2z,a_3z,a_4z}
   \big[f((1/X_\rho(z))_\rho)\big]
 \le I(a_1,a_2;a_3,a_4)\le
 \sum_z \cW^{a_1z,a_2z,a_3z,a_4z}[1/X_\pi(z)] .
\end{equation}
Zero couplings cause no division by source masses.

At fixed subcritical temperature take free limits for fixed marks.
For each $z$, truncate the six pair components at a large radius.
The connection tails of \cref{sec:currents} justify removing the
truncation since all tests are bounded. The summands are dominated
by $2\prod_i G(a_i,z)$, summable in $z$. Anchor $a_1=0$, sum the
other three labels and divide by $\chi^4$. Translating each term by
$-z$ turns the sum in $z$ into the sum over the first terminal.
The four full-lattice terminal sums give exactly
\eqref{eq:pairedvisits} by Tonelli.

For $x,y,z>0$ write $S=x+y+z$, $P=xy+yz+zx$ and
$\kappa=(3+\sqrt3)/9$. We claim
\[
 f(1/x,1/y,1/z)=\frac{S}{P+\sqrt{P^2-2Sxyz}}
                    \ \ge\ \frac1{\kappa S}.
\]
Indeed $P\le S^2/3$ and $S^3+9xyz\ge4SP$. For the latter, order
$x\ge y\ge z$ and write the difference as
$(x-y)^2(x+y-z)+z(x-z)(y-z)$. Thus
\[
 (\kappa S^2-P)^2-(P^2-2Sxyz)
 \ \ge\ (2\kappa-8/9)S^2(S^2/3-P)\ \ge\ 0.
\]
Apply this to the three $X_\pi$, writing $m_S=\E S=12\overline B$.
Then
\[
 \E\frac{m_S}{S}
   =1+\E\frac{(S-m_S)^2}{S m_S}
   \ge 1+\sum_\pi\E\psi(X_\pi/m_S).
\]
Here $\psi$ is superadditive because $\psi(u)/u$ is nondecreasing.
This proves \eqref{eq:visitlower}.
\end{proof}

The distributional part alone of \eqref{eq:gamma}, if established,
would give
$\liminf_{t\downarrow0}\overline B g\ge(3-\sqrt3)(1+e^{-6})/8$.
Indeed truncate $\psi$ from above before passing to the limit and
then use $\int_6^\infty (x-6)^2 e^{-x}\,\dd x/6=e^{-6}/3$.
This last refinement is independent of the reciprocal moment limit.

\subsection{The scaling law and its use}
\begin{theorem}\label{thm:intersections}
Let $K,K'$ be independent with law $\mu_p$.
For $X=|K\cap K'|$ the following limits hold as $t\downarrow0$,
\begin{equation}\label{eq:gamma}
   X/(2\overline B)\ \Longrightarrow\ \operatorname{Gamma}(2,1),
       \qquad 2\overline B\,\E(1/X)\longrightarrow 1 .
\end{equation}
The limiting density is $x e^{-x}\ind_{\{x>0\}}$.
In particular
\begin{equation}\label{eq:gbound}
    0\le g\le \frac{1+o(1)}{2\overline B}\lesssim 1/B.
\end{equation}
\end{theorem}

The two currents in each component law have the \emph{same} root.
The two components are built from four independent currents.
This experiment differs from the one for $q_\infty$.
For \eqref{eq:gbound} we use the upper inequality of
\eqref{eq:pairedvisits}. Even at fixed total the upper comparison
is a count of allocations. The encounter of the two source colours
need not be an encounter of the two supplemented components.

In particular $B_\rho/B\to1$, where the radii are as in \eqref{eq:bcompare}. Indeed the tail beyond
$t^{-1/2}T^2$ is at most $C\chi t T^{-4}=O(T^{-3})$, and the
intervening dyadic shells cost $O(B\log T/T)$ by the argument
after \eqref{eq:slidU}.
The main step is the following annular form of the distributional
limit. In little-oh statements concerning an annulus, constants are
uniform in its inner radius, and the limit is as $R\to\infty$ with
$R\le\rho$ (in particular $t\to0$).
\begin{proposition}\label{prop:annular}
For $0\le r<R\le\rho$, put $A=\{x:r<|x-p|\le R\}$. For every fixed
$s\ge0$,
\begin{equation}\label{eq:annular}
  \E\exp\left(-s\frac{|K\cap K'\cap A|}{2\overline B_R}\right)
    =\left(\frac{1+s\overline B_r/\overline B_R}{1+s}\right)^2+o(1).
\end{equation}
\end{proposition}
We prove this by a quantitative recursion in \cref{prop:laplace}
and then use it at fixed ratios to control the lower tail.

\subsection{Tree estimates for the Palm law}
In particular for $p_0,\ldots,p_k$ the mass
$\sum_K\mu(K)\prod_{i=0}^k\ind_{\{p_i\in K\}}$ is at most
\begin{equation}\label{eq:pathmu}
 C_k \sum_{\pi\in\mathfrak S_{k+1}}
                   \prod_{i=0}^{k-1} G(p_{\pi(i)},p_{\pi(i+1)}),
\end{equation}
where permutations now act on $0,\ldots,k$. This follows in the
lattice limit from \eqref{eq:manyvisit} by summing $x,y$
against $h$ and using $Gh=1$. For $k=2$, \cref{lem:threevisit} gives $C_2=1$
without the general coefficient comparison. The current limits at fixed
subcritical temperature are as in \cref{sec:currents}.

\paragraph{A moment bound.}
Set $p=0$ by translation, $b=\overline B_R$ and $x=\overline B_r/b$.
Let $X_R=|K\cap K'\cap\Lambda_R|$ and $X_{r,R}=X_R-X_r$.
For an integer $k\ge1$ define
\[
 T(z_0,\ldots,z_k)=
         \mu\big(\{K:z_0,\ldots,z_k\in K\}\big)^2 .
\]
It is symmetric in all $k+1$ labels, translation invariant,
and
\begin{equation}\label{eq:msum}
 \E X_{r,R}^k
      =\sum_{\substack{z_0=0\\ r<|z_i|\le R,\ 1\le i\le k}}
                                     T(z_0,\ldots,z_k).
\end{equation}
In particular the summation permits ties. By \eqref{eq:pathmu}
and Cauchy--Schwarz, $T$ is bounded by $C_k$ times the sum
over paths through all labels of the product of $G^2$ on
the $k$ path increments. With any one site fixed, these
increments are free coordinates, one vector per edge.
Allowing each increment up to $2R$ gives
\begin{equation}\label{eq:roughXs}
                    \E X_R^k\le C_k b^k,
\end{equation}
since $B_{2R}\le4\overline B_{2R}\le 4 b+C$. This estimate applies at every order.

\subsection{A differential equation from one marked visit}
\label{sec:palmlaplace}

Let $H=K\cap K'$ with the two independent sets rooted at zero.
Put $X_R=|H\cap\Lambda_R|$, $X_L(p)=|H\cap(p+\Lambda_L)|$ and
\[
       a_R=\E X_R=4\overline B_R .
\]
The proof below uses only the second moment bound and the
three-site bound of \cref{lem:threevisit}, in addition to the geometric
and spin estimates. In particular it requires no limiting formula
for high moments.

\begin{proposition}[Quantitative Palm transforms]\label{prop:laplace}
For every fixed $0<\epsilon<1$, uniformly for $1\le R\le\rho$
and $s\ge0$,
\begin{equation}\label{eq:palmlaplace}
 \left|\E e^{-sX_R/a_R}-(1+s/2)^{-2}\right|
            \le C_\epsilon (1+s)^2 a_R^{-1+\epsilon}.
\end{equation}
For $0\le r<R$ and $0\le s\le s_0$ the error in
\eqref{eq:annular} is $O_{\epsilon,s_0}(a_R^{-1+\epsilon})$.
The same estimates hold at $R=\infty$ for the full intersection,
and for every finite inner radius in the annular estimate.
\end{proposition}

\paragraph{Idea of the proof.}
Use the mean number of common sites as the clock. A radial interval
with a small fraction of the mean may have a large count on a rare
event. To estimate its Laplace transform, mark one of its common
sites and look at the other sites from that mark. Most of them
are nearby on the scale of the mark's distance to the origin.
After translation their count has approximately the old law at
the inner scale. This gives the following evolution for the
transform $P(v,s)$ up to mean fraction $v$:
\[
    \partial_v P(v,s)=-P(v,s)\int_0^s P(v,u)\,\dd u,\qquad P(0,s)=1.
\]
Its solution is $(1+vs/2)^{-2}$. We prove the approximation by
discrete estimates, including at the two ends of the interval.

\begin{proof}
The bounds \eqref{eq:meanmeet} give
\begin{equation}\label{eq:visitincrements}
 B_R\le a_R\le4B_R,\qquad
 B_R-B_l\le a_R-a_l\le4(B_R-B_l) \quad(0\le l\le R).
\end{equation}
By \eqref{eq:mms}, $a_{2l}-a_l=O(1)$ for $l\ge1$.
Squaring the last estimate of \cref{sec:threevisit} gives
\begin{equation}\label{eq:palmsecondpath}
 \PP(p,q\in H)\le12\big(
     G(p)^2G(q)^2+G(p)^2G(p-q)^2+G(q)^2G(p-q)^2\big) .
\end{equation}
It follows that $\E X_l^2\lesssim a_l^2$, allowing ties and
using $B_{2l}\le B_l+C$. More particularly, for any $L<R$,
\begin{equation}\label{eq:farcommon}
 \E\!\!\sum_{\substack{p,q\in H\cap\Lambda_R\\
              |p|,|q|,|p-q|>L}}1
       \lesssim (B_{2R}-B_L)^2 .
\end{equation}
Indeed each product in \eqref{eq:palmsecondpath} has two free
increments, both of length in $(L,2R]$.

\paragraph{Choice of intervals and the available separation.}
Fix $R\le\rho$ and write $a=a_R$, $N=\lfloor a^{1-\epsilon}\rfloor$,
$d=a/N$. We can assume $a$ sufficiently large. Let $r_j$ be the
first integer with $a_{r_j}\ge jd$ for $1\le j<N$, and put
$r_0=0$, $r_N=R$. Write
$v_j=a_{r_j}/a$ for $0\le j\le N$ and
$\Delta_j=v_j-v_{j-1}$ for $j\ge1$.
The overshoot is bounded, so $a_{r_j}=jd+O(1)$ and, for large $a$,
$1/(2N)\le\Delta_j\le 2/N$. Using the \emph{actual} $\Delta_j$
avoids accumulating rounding errors.

For any successive positive radii $L=r_{j-1},r=r_j$,
\begin{equation}\label{eq:laplacegap}
 D=\min\{\log(r/L),\tfrac12\log r\}
     \gtrsim\max\{d,(\log r)/N\}\gtrsim(\log r)^\epsilon.
\end{equation}
Indeed $a_r-a_L\ge d-O(1)$ gives the first lower bound by the
bounded dyadic increments. If $\log L\ge(\log r)/2$,
\eqref{eq:slide} and \eqref{eq:visitincrements} also give
$d\lesssim B_L \log(r/L)/\log L$ and $B_L\le a$.
Otherwise the second bound is immediate. For the last comparison
distinguish $\log r\le a$ and $\log r>a$. In particular $D\gtrsim
a^\epsilon$. In this proof $\mathcal R$ denotes a quantity bounded
by $C_{\epsilon,k} a^{-k}$ for every fixed $k$.

For any $r<U\le R$, let $Z=|H\cap(\Lambda_U\setminus\Lambda_r)|$.
We have
\begin{equation}\label{eq:laplaceTV}
  \mathcal L(X_L,Z)=\mathcal L(X_L)\otimes\mathcal L(Z)
                       +O_{\rm TV}(\mathcal R).
\end{equation}
Here is the use of the geometric inputs. Take
$l=r e^{-3D/4}$ and $m=r e^{-D/2}$, with integer parts.
Determine the inner count by paths inside $\Lambda_l$.
By \cref{cor:detnear} for the two sums of arms the error in
probability is at most
$C L(l)^2(L/l)^{1/2}+C l^2/\chi$ after discarding weighted
terminals inside $\Lambda_{4l}$. Here $L(\cdot)$ denotes the
logarithmic factor of \cref{sec:crossings}. The estimate is
$\mathcal R$ by \eqref{eq:laplacegap}, $r\le\rho$ and
$\chi\ge1/(8t)$. Detect exterior membership in each root
component by a path to radius $m$ staying at radii at least $m$.
All true members pass the test. Conditionally on the root
component the complement carries a sourceless pair, since
both arms start at zero. A false positive requires a crossing
in this complement from $m$ to $r$, with probability at most
$C L(m)L(r)(m/r)^2$ by \cref{lem:neutral}. These are costs
for \emph{any} error in a count. The two localised tests use
$\mathcal I_l$ and $\mathcal O_{\lfloor m/2\rfloor}$. Apply
\eqref{eq:bettercov} to the four weighted arms. The log gap is
at least $D/5$ for large $a$, the outer cutoff is below $\rho_2$,
and \eqref{eq:laplacegap} gives the required fixed-power condition.
Restoring the two marginals gives \eqref{eq:laplaceTV}.

\paragraph{A single increment.}
For $3\le j\le N$ use $L=r_{j-2}$, $r=r_{j-1}$, $U=r_j$,
$A=\Lambda_U\setminus\Lambda_r$, and $Z=|H\cap A|$ as above.
Then $\E Z=a\Delta_j$ and $B_{2U}-B_L\lesssim d$.
The expected number of common sites of $A$ within distance $2L$
of either boundary is $O(L/r+L/U)=\mathcal R$ by
\eqref{eq:mms} and $m(p)^2\le4G(p)^2$. The same bound holds
with an extra unit of width. All subsequent uses of a boundary
strip charge it by its \emph{first} moment.

Put $P_j(s)=\E e^{-s X_{r_j}/a}$. For $0\le s\le N/4$,
\begin{equation}\label{eq:laplacedifference}
 P_{j-1}(s)-P_j(s)=P_{j-1}(s)\,\E(1-e^{-sZ/a})
                       +O(s^2/N^2)+\mathcal R .
\end{equation}
In fact the left side is the expectation of the product with
$e^{-sX_r/a}$. Drop the strip from $Z$ at cost $\mathcal R$.
Replacing $X_r$ by $X_L$ now costs at most
\[
 \frac{s^2}{a^2}\E\!\sum_{\substack{p\in H\cap A,\ |p|>r+2L\\
                                   q\in H,\ L<|q|\le r}}1
 \ \lesssim\ \frac{s^2d^2}{a^2}
\]
by \eqref{eq:farcommon} with upper radius $U$. Restore the
strip and use \eqref{eq:laplaceTV}. Replacing $P_{j-2}$ by
$P_{j-1}$ in the resulting product costs $O(s^2/N^2)$ because
both their difference and the other factor are bounded by $2s/N$.

We next calculate the factor $\E(1-e^{-sZ/a})$. For $0\le u\le s$,
\begin{align}
 \frac1a\E[Z e^{-uZ/a}]
 &=\frac1a\E\sum_{p\in H\cap A} e^{-u X_L(p)/a}
                          +O(u/N^2)+\mathcal R \notag\\
 &=\frac1a\E[Z e^{-u X_L/a}]+O(u/N^2)+\mathcal R\notag\\
 &=\Delta_j P_{j-1}(u)+O(u/N^2)+\mathcal R .
                                      \label{eq:laplacemarker}
\end{align}
For the first line, sites in the strip contribute at most
$\mathcal R$ since both tests are bounded by one. At any other
marked $p$, the ball $p+\Lambda_L$ is inside $A$. Each site
of $H\cap A$ outside that ball costs $u/a$ and the expected
number of such ordered pairs is $O(d^2)$ by \eqref{eq:farcommon}.
For the second line, translate the summand by $-p$ in
$\mu\otimes\mu$. This measure is translation invariant, and
the requirements that both sets contain zero and $p$ become
visits to $-p$ and zero. Since $-A=A$ the equality of the
two sums is exact. For the last line first cap $Z/a$ at $a^k$
for arbitrarily large fixed $k$. Its second moment is bounded
by that of $X_R/a$, so the cost is $O(a^{-k})$.
Use \eqref{eq:laplaceTV} on the capped test, remove the cap,
and use $|P_{j-2}(u)-P_{j-1}(u)|\le 2u/N$.
This reasoning never assumes pointwise independence under a
rare prescribed visit.

\paragraph{Stable evolution.}
Set $Q_j(s)=\int_0^s P_j(u)\,\dd u$. Integrate
\eqref{eq:laplacemarker} and then use \eqref{eq:laplacedifference}.
A further integration, using $Q_j'=P_j$, gives
\begin{align}
 P_j(s)&=P_{j-1}(s)(1-\Delta_j Q_{j-1}(s))
                         +O((1+s)^2/N^2),\label{eq:palmP}\\
 Q_j(s)&=Q_{j-1}(s)-\tfrac12\Delta_j Q_{j-1}(s)^2
                         +O((1+s)^3/N^2).\label{eq:palmQ}
\end{align}
Compare with $p(v,s)=(1+vs/2)^{-2}$, $q(v,s)=s/(1+vs/2)$.
The derivatives in $v$ are $-p q,-q^2/2$ respectively, and
the second derivatives are bounded by $2s^2,s^3$. Thus the
same recursions with the same error bounds hold at $v_j$.
At $j=2$, comparison to $1-v_2s$ using $\E X_{r_2}^2\lesssim d^2$
gives $|P_2(s)-p(v_2,s)|\lesssim s^2/N^2$, and integration gives
the initial bound for $Q_2$.

On $[0,s]$ the update $x\mapsto x-\Delta_j x^2/2$ has derivative
in $[0,1]$ since $s\le N/4$. Consequently
$|Q_j(s)-q(v_j,s)|\lesssim(1+s)^3/N$ at every step. In
\eqref{eq:palmP} the multiplier of the previous $P$ error also
lies in $[0,1]$. The accumulated cost from the $Q$ errors is
bounded by
\[
 \frac{C(1+s)^3}{N}\sum_{i=3}^j\Delta_i p(v_{i-1},s)
       \ \lesssim\ \frac{(1+s)^2}{N}.
\]
Indeed the left Riemann sum is at most
$\int_0^1 p(v,s)\,\dd v+2/N=(1+s/2)^{-1}+2/N$ by monotonicity.
Thus
\[
       |P_j(s)-p(v_j,s)|\lesssim (1+s)^2/N
                             \qquad(2\le j\le N).
\]
For $s>N/4$ a larger constant suffices by boundedness.
This proves \eqref{eq:palmlaplace}.

\paragraph{Arbitrary inner cutoff and infinite volume.}
If the integer parts of $r$ and $R$ coincide, the annulus is
empty and $a_r=a_R$, so the formula holds exactly.
For $r_j\le r<r_{j+1}$, replacing $X_r$ by $X_{r_j}$ in
an exponent of bounded parameter costs $O_{s_0}(1/N)$ by
the first moment. For $j\ge2$ replace $X_{r_j}$ by
$X_{r_{j-1}}$ in the \emph{inner} factor of
$e^{-s X_{r_j}/a}e^{-s(X_R-X_{r_j})/a}$ and use
\eqref{eq:laplaceTV} with $L=r_{j-1}$ and exterior radii
$r_j,R$. Restoring that one interval gives
\[
 P_N(s)=P_j(s)\E e^{-s(X_R-X_{r_j})/a}+O_{s_0}(1/N).
\]
The cases $j=0,1$ cost $O_{s_0}(1/N)$ directly.
By Jensen $P_j(s)\ge e^{-s}$, so division on a compact interval
is harmless. Substituting $2s$ for $s$ gives \eqref{eq:annular}
with the stated error, since $|v_j-a_r/a|\le 2/N$.

Finally apply \eqref{eq:slide} from $\rho$ to $t^{-1/2}T^2$.
The remaining spin bubble is $O(T^{-3})$ by \eqref{eq:upper}
and the tail estimate just before it. Thus
$(a_\infty-a_\rho)/a_\infty\lesssim(\log T)/T$.
Changing the cutoff and the normalisation costs at most
$2s(a_\infty-a_\rho)/a_\infty$ by the first moment.
As $a_\infty\lesssim T$, this proves the infinite-radius
assertions when $r\le\rho$, also accounting for the change of
$a_r/a$. For $r\ge\rho$ both sides of \eqref{eq:annular} at
$R=\infty$ differ from one by $O_{s_0}((\log T)/T)$ by that
same tail bound.
\end{proof}

\subsection{Small counts and reciprocal moments}\label{sec:inverse}

The transform already gives the weak limit in
\cref{thm:intersections}. It does not by itself control the part of
the inverse moment coming from counts of order one. We prove a
tail bound before integrating the transform.

\begin{proposition}[Lower tail at every observation radius]\label{prop:palmminimal}
For every fixed $1<d_0<2$ there is $C_{d_0}<\infty$ such that
\begin{equation}\label{eq:inverseUI}
 \PP(X_R\le u)\le C_{d_0}(u/B_R)^{d_0}
         \qquad(1\le R\le\infty,\ u\ge1).
\end{equation}
This holds uniformly for all sufficiently small $t$.
\end{proposition}
\begin{proof}
Choose $D>4$, large depending only on $d_0$ and the fixed
model parameters. Up to any $R\le\rho$, take first crossings
$R_i,r_i$ of the levels $D^i,2D^{i-1}$ by $a_l=4\overline B_l$.
Take the last index $J$ with $R_J\le R$. Overshoots are bounded
by an absolute constant. For all sufficiently large $i$,
\[
  \log r_i\gtrsim D^{i-1},\qquad
  \log(r_i/R_{i-1})\gtrsim\log r_i ,
\]
by \eqref{eq:mms}, \eqref{eq:slide} and \eqref{eq:visitincrements}.
The proof of \eqref{eq:laplaceTV} thus applies with $L=R_{i-1}$,
$r=r_i$, $U=R_i$, now with a fixed fraction of the full log gap.
The discrepancy in total variation is at most
$C_D(\log r_i)^{-2}\le C'_D D^{-2i}$.
Since $X_{R_i}\le u$ requires small counts in both separated
sets, we obtain, with $Z_i=X_{R_i}-X_{r_i}$,
\begin{equation}\label{eq:iterUI}
 \PP(X_{R_i}\le u)
   \le\PP(X_{R_{i-1}}\le u)\PP(Z_i\le u)+C'_D D^{-2i}.
\end{equation}
This is an additive error on the original probability.
We have not conditioned on a small preceding count.

For $u\le D^{i-1}$ use \eqref{eq:annular} with parameter $s=D/2$.
The exponential Markov inequality gives
\[
 \PP(Z_i\le u)\le e
  \left[\left(\frac{1+(D/2)a_{r_i}/a_{R_i}}{1+D/2}\right)^2
     +o_D(1)\right]\le 60 D^{-2}
\]
for $i$ large at fixed $D$. Indeed $Du/a_{R_i}\le1$ and
$a_{r_i}/a_{R_i}=2/D+O(D^{-i})$. The little-oh is uniform
in temperature since $a_{R_i}\ge D^i$.
Fix $D$ so that $60D^{d_0-2}<1/2$. Multiply \eqref{eq:iterUI}
by $D^{i d_0}$ and iterate from the larger of a fixed initial
index and $\lceil\log_D u\rceil$. At that index the scaled
probability is $O_D(u^{d_0})$ by the bound one. The scaled
errors sum to a constant. Thus the probability at $J$ is
$O_D((u/D^J)^{d_0})$. Since $D^J\asymp_D a_R$ and $X_R\ge X_{R_J}$,
this proves \eqref{eq:inverseUI}, increasing the constant when
no large index is needed. For $R>\rho$, use $X_R\ge X_\rho$
and $B_R\le B\lesssim B_\rho$.
\end{proof}

\begin{proof}[Proof of \cref{thm:intersections}]
By \eqref{eq:palmlaplace} with $R=\infty$ and parameter $2s$,
$X/(2\overline B)$ converges in distribution to the law with
transform $(1+s)^{-2}$, whose density is $x e^{-x}$ on $x>0$.
The lower tail \eqref{eq:inverseUI}, with $X\ge1$, gives uniform
integrability of the reciprocal by summing on dyadic intervals.
The limiting reciprocal moment is $\int_0^\infty e^{-x}\dd x=1$.

In fact, for each fixed $0<\epsilon<1/4$,
\begin{equation}\label{eq:inverserate}
 \left|2\overline B\,\E(1/X)-1\right|
                    \lesssim_\epsilon B^{-1/4+\epsilon}.
\end{equation}
Put $a=4\overline B$. For $s\ge1$, the bound
$\PP(X/a\le v)\lesssim_{d_0}v^{d_0}$ for all $v>0$ gives
\[
 \E e^{-sX/a}=\int_0^\infty e^{-u}\PP(X/a\le u/s)\,\dd u
                       \lesssim_{d_0}s^{-d_0}.
\]
Use Tonelli to integrate \eqref{eq:palmlaplace} up to $a^{1/4}$
at cost $O_\epsilon(a^{-1/4+\epsilon})$. The two remaining
tails of the transforms cost $O_{d_0}(a^{(1-d_0)/4})$.
Choose $d_0>2-4\epsilon$. The comparison transform integrates
to two and the first one to $a\,\E(1/X)$. This proves
\eqref{eq:inverserate}. Finally, \eqref{eq:pairedvisits}
gives \eqref{eq:gbound}.
\end{proof}

\begin{corollary}[Local inverse moments]\label{lem:invlocal}
Fix $0<\delta<1$, $0<\kappa<1$, and let $s\to\infty$, $s\le\rho$.
Start four independent full-lattice currents at $p$ with terminals
centred at $p$. Each terminal may be weighted, a deterministic
admissible endpoint at distance at least $s$, or an admissible
tilt with $\|\lambda\|_2s\le C_0$ as in \cref{thm:nearmix}.
Form two sums in any fixed pairing and use only edges in
$p+\Lambda_{s^\delta}$ to form their root components.
Let $Y_R$ be the number of sites common to these two components
in $p+\Lambda_R$, $1\le R\le s^\delta$. Then
\begin{equation}\label{eq:localinverse}
 \E Y_R^{-1-\kappa}\lesssim B_R^{-1-\kappa},\qquad
 \E X_{\rm loc}^{-1-\kappa}\lesssim B_s^{-1-\kappa}
      \quad (X_{\rm loc}=Y_{s^\delta}).
\end{equation}
Constants may depend on $\delta,\kappa$ and the fixed terminal
parameters. The statement makes no assertion for an arbitrarily
depleted domain with its own probability normalisation.
\end{corollary}
\begin{proof}
Translate $p$ to zero. For $1+\kappa<d_0<2$ we show
$\PP(Y_R\le u)\lesssim(u/B_R)^{d_0}$ for $u\ge1$.
Changing to weighted terminals costs $O((\log s)^{-2})$
in variation by \eqref{eq:betterend} at $\lfloor s^\delta\rfloor,
\lfloor s\rfloor$. Under the weighted arms, $Y_R\ge X_{\lfloor
\sqrt R\rfloor}$ except with probability
$O(L(R)^2 R^{-1/4}+R^2/\chi)$ by \cref{cor:detnear} inside
$\Lambda_R$, including the cost of terminals within $4R$.
Here $R^2/\chi\lesssim s^{-2(1-\delta)}$. Both errors are
$O(B_R^{-d_0})$ since $B_R\lesssim\log(2+R)$.
As $B_{\lfloor\sqrt R\rfloor}\asymp B_R$ by \eqref{eq:slide},
the assertion follows from \eqref{eq:inverseUI}, treating bounded
radii by enlarging the constant. Sum the lower tail on dyadic
intervals using $Y_R\ge1$, and use
$B_{s^\delta}\asymp_\delta B_s$ for the last estimate.
\end{proof}

The next corollary locates the exact threshold for the inverse
powers. Only the bounds in \cref{lem:invlocal} are needed later
in the main argument.
\begin{corollary}[Moment range at a common root]\label{cor:palmrange}
Use either of the following counts $Y$ and scales $b$ on the full lattice.
\begin{enumerate}[label=(\roman*)]
\item Take $Y=X$ and $b=\overline B$ as in \cref{thm:intersections}.
\item Fix $0<\delta<1$. Take four independent single currents rooted at $p$.
Each terminal, centred at $p$, may be weighted, deterministic admissible
at distance at least $s$, or an admissible real tilt with
$\|\lambda\|_2s\le C_0$ as in \cref{thm:nearmix}, with parameters fixed.
Pair the four into two groups. Use only edges in $p+\Lambda_M$,
$M=\lfloor s^\delta\rfloor$, to form their two root components.
Let $Y$ count their common sites in $p+\Lambda_R$, and set
$b=\overline B_R$, where $R\to\infty$, $R\le M$, $s\le\rho$.
\end{enumerate}
Then $Y/(2b)$ converges in law to $\operatorname{Gamma}(2,1)$ and
\begin{equation}\label{eq:palmrange}
  \lim \E\big[(Y/(2b))^a\big]=
  \begin{cases}
      \Gamma(2+a), & a>-2,\\
      +\infty, & a\le-2 .
  \end{cases}
\end{equation}
In (ii) the analogue of \eqref{eq:annular} holds for the local
count on $r<|x-p|\le R$, uniformly in $0\le r<R$.
The inverse moment assertion concerns counts including $p$.
\end{corollary}
\begin{proof}
For each fixed $1<d<2$, use \eqref{eq:inverseUI} for the
global weighted components at every radius including infinity.
In (ii) the proof of \eqref{eq:localinverse} gives the same
lower-tail bound with $B_R$ for the local count. Since
$\overline B_R\asymp B_R$, in both cases we have
\[
         \PP(Y\le u)\lesssim_d (u/b)^d,\qquad u\ge1 .
\]

To check the local distributional limit translate $p$ to zero.
By \eqref{eq:betterend} with cutoffs $M,\lfloor s\rfloor$,
changing all terminals to weighted ones costs
$O_A((\log s)^{-A})$ in total variation for every fixed $A$.
For the weighted arms use \cref{cor:detnear} with inner radius
$l=\lfloor R\exp(-\sqrt{\log R})\rfloor$ and outer radius $R$.
The probability of any discrepancy in $\Lambda_l$ is $o(1)$.
The expected number of common sites of the global pair in
$\Lambda_R\setminus\Lambda_l$ equals
$4(\overline B_R-\overline B_l)\le 4(B_R-B_l)=o(b)$
by \eqref{eq:slide}. Local paths give only true memberships.
Consequently the difference divided by $2b$ is $o(1)$ in
probability, uniformly also after omitting any inner ball.
Apply \cref{prop:annular}, adding the root for the full ball.
This proves the local claims on distributions. The global
limit is \cref{thm:intersections}.

All positive integer moments of $Y/(2b)$ are uniformly bounded.
For (i) use the proof of \eqref{eq:roughXs} with unrestricted
increments, of total squared weight $B$. For (ii) first enlarge
the local components to the global ones with the original
terminals. In each pair switch at the root to a supplemented
pair marked there and apply \eqref{eq:manyvisit} including
this mark. Summing each terminal against its own weight
costs at most a constant at the adjacent mark $z\in\Lambda_R$.
Indeed $G(z,h^*)=1$, $G(z,h^\lambda)=e^{\lambda\cdot z}$,
and $G(z,y)/G(y)=1+o(1)$ by \eqref{eq:grad} and admissibility
since $R\le s^\delta$. This gives \eqref{eq:pathmu} as an
upper bound for each of the two visit probabilities, even if
their terminal choices differ. Multiply, then apply the same
path sum as in \eqref{eq:roughXs}.

These bounds give uniform integrability for every positive power.
For $-2<a<0$ choose $d>\max(1,-a)$ in the lower-tail estimate
and sum dyadic intervals, using $Y\ge1$. The limiting integral is
$\int_0^\infty x^{1+a}e^{-x}\,\dd x$. For $a\le-2$ truncate
$x^a$ from above, apply weak convergence, and remove the truncation.
This proves \eqref{eq:palmrange}.
\end{proof}

\section{Applications to changes of temperature and of domain}
\label{sec:gap}

To use the mixing estimate after some sites have been removed, we
work with \emph{unnormalised} current measures. In particular we will
not divide by a correlation on an arbitrary subgraph.

\subsection{Conventions on gaps and errors}
In this and the next sections we take a large parameter $j$,
write $H=j^\alpha$ with $\alpha=1/100$, and use the convention
\[
 u\ll_* v\quad\Longleftrightarrow\quad
       \log(v/u)\ge c H
\]
for some fixed positive $c$. A finite number of intervening
radii with gaps of this type may always be used, decreasing $c$.
An error called negligible, or denoted by $\mathcal E$, is
$O_A(j^{-A})$ for every fixed $A$. Different occurrences can
represent different errors. All radii in a gap have logarithm
comparable to $j$, and are at most $\rho_2$ unless otherwise
specified. A finite power of $j$ in an estimate is harmless
when multiplying a negligible error. Thus \cref{thm:nearmix} applies in these gaps with
$\eta=\alpha$ and appropriate fixed constants.

Use the normalised terminal notation
\[
 h^y(u)=\ind_{\{u=y\}}/G(y),\qquad h^*(u)=1/\chi .
\]
The origin in the denominator can be translated. Write
$G_D(a,h^Y)=\sum_u G_D(a,u)h^Y(u)$, and use a terminal $h^Y$
in $\cW_D$ for the same summation. In formulas involving
$x$ in place of the origin, the full normaliser will be
specified, or the expression normalised separately at $x$.
Admissible deterministic terminals at the far end of a gap
satisfy the lower bound of \cref{thm:nearmix} with fixed
constants. We also allow $*$. For deterministic $y$ with
$|y|\gg_*m$, the normalised $G(z,y)/G(y)$ is $1+\mathcal E$
uniformly in $\Lambda_{2m}$ by \eqref{eq:grad}, using
$\sup_{r\ge|y|}(\log r)^C/r\lesssim(\log |y|)^C/|y|$.

Here are consequences of the crossing estimates with these gaps.
All apply with constants uniform in graphs with some couplings
reduced to values in $[0,\beta]$. In applications to locations
of deleted vertices we can keep the vertices with zero incident
couplings when testing the edge law, always setting the correlation
to zero if a designated source was deleted.
\begin{enumerate}[label=(\roman*)]
\item A short pair from vertices in $\Lambda_m$ has negligible
relative mass of leaving $\Lambda_M$ for $m\ll_* M$, when the
normalisation is by its full-lattice correlation with endpoints
at distances at most a fixed multiple of $\rho_2$. A long pair
from $a$ with $|a|\gg_* m$ to an admissible terminal at $|y|\gg_* |a|$ has
negligible mass of hitting $\Lambda_m$, normalised by its
full-lattice mass. Use \cref{lem:hitexit} with
\eqref{eq:temperatureG} and \eqref{eq:coarselow}. For
a very remote terminal the far leg in the proof of
\eqref{eq:hitbox} uses the ratio bound just noted.
When both endpoints have distances $\gg_*m$ but are not
necessarily radially separated, the hit estimate still holds
if the full denominator is at least
$j^{-C}(1+\max(|a|,|y|))^{-2}$, directly by \eqref{eq:hitbox}.
\item Localisation of a single source cluster or a supplemented
source cluster inside $\Lambda_m$ to paths in $\Lambda_M$ costs
negligible mass, with root inside $\Lambda_m$ and terminal
beyond a further gap, or weighted with $M\ll_*\rho_2$.
The same is true with two arms starting at the same root.
This follows directly from \cref{cor:detnear}, using the
ratio bound there for deterministic terminals. For $*$
discard endpoints within $4M$ at cost $O(M^2/\chi)$.
With different roots apply the single-current estimates
individually. There is no assertion of localisation for
the sum of two currents with distinct roots in this case.
\item On the exterior of $\Lambda_M$ the cluster at an inner
root may be tested by a path to a boundary of intermediate
radius without entering the smaller box bounded by that
boundary. This holds for one supplemented pair or two arms with
a common root. All true visits are counted. A spurious visit
requires a crossing off the rooted component. On its complement
both currents are sourceless on a common graph, so use
\cref{lem:neutral}. These conclusions include events on
arbitrarily many exterior sites. All errors concern probabilities
of any discrepancy.
\end{enumerate}

\subsection{Comparison of temperatures}
The following comparison uses a finite collar followed by
the square roots of the two mass functions.
\begin{lemma}\label{lem:tempTV}
Use a test of absolute value at most one on the edges in $\Lambda_m$
and a current with two fixed sources $a,b\in\Lambda_N$
(or none), where
\[
       m\le N\ll_*t^{-1/2},\qquad
       \log N\asymp j .
\]
For any fixed subgraph with couplings $\beta u_f$,
$0\le u_f\le1$, the masses at $\beta_c-t$ and at $\beta_c$
differ negligibly when divided by $G^\circ(a,b)$
(or one, respectively). Here if $T$ is larger than any fixed
power of $j$, the comparison remains valid, with the same
bounds uniform in those $t$ as well. In this statement the
condition on the last gap means only
$\log(t^{-1/2}/N)\ge c H$. No upper bound on this logarithm is
imposed.
\end{lemma}
\begin{proof}
Take $R=N\exp(c' H)$ with $c'>0$ small enough that
$R\ll_*t^{-1/2}$. First restrict to a free box $\Lambda_R$.
At either temperature this changes the law on the tested
edges by negligible variation in the stated normalisation.
Indeed from a larger finite volume cut the connections to
the exterior of $\Lambda_R$. The one-sided bound
\eqref{eq:sgdom} costs $1+\mathcal E$ by \cref{lem:partgap}.
The total mass changes by at most
$C R^{-2}L(R)/G^\circ(a,b)$ by \eqref{eq:hole} and
\eqref{eq:exitbox}, since a further deletion of the exterior
gives the free box, with normaliser
$G^\circ(a,b)\gtrsim N^{-2}/\log(2+N)$. For a sourceless
current the mass is unchanged. The finite-measure comparison
after \eqref{eq:sgcost} gives the assertion, uniformly in
the larger volume. Crossings at criticality in finite boxes
are covered by the same bounds, by continuity from below.

In $\Lambda_R$ let $\nu_i$ be the normalised masses indicated
in the statement at $\beta_0=\beta_c-t,\beta_1=\beta_c$,
and $M_i\le1$ their masses. Index $1/2$ will mean
$\sqrt{\beta_0\beta_1}$. Direct multiplication of weights gives
\[
  \sum_n\sqrt{\nu_0(n)\nu_1(n)}
         = M_{1/2}\frac{Z_{1/2}}{\sqrt{Z_0 Z_1}},
\]
with the sourceless partition functions. Now
$0\le M_0\le M_{1/2}\le M_1$ and
$M_1-M_0\lesssim t\log(2+R)/G^\circ(a,b)$ for a source
current, by the two products in \eqref{eq:bondrule} with
the full \emph{critical} infrared bound summed inside the
box. It vanishes without sources. The second derivative of
$\log Z$ in $\log\beta$ in the box is at most
$C R^4\log(2+R)$, since it is a bounded multiple of the
sum of bond means plus a weighted sum of covariances
bounded by these same two products. Thus
\[
 \sum_n (\sqrt{\nu_0(n)}-\sqrt{\nu_1(n)})^2
 \le M_1-M_0+C t^2 R^4\log(2+R)=\mathcal E .
\]
In detail, the loss of affinity due to the partition functions
is at most $C t^2 R^4\log(2+R)$ by the midpoint estimate for
$\log Z$ and $1-e^{-x}\le x$. The squared norm of the sum of
the two square roots is at most four, so Cauchy--Schwarz bounds
the variation norm by twice the square root of the preceding
display. For $c'<c$, $t R^2\le e^{-2(c-c')H}$ and
$\log R=O(j)$. The comparison error on returning to the larger
volume is bounded by a polynomial in $j$ times $(N/R)^2$.
This proves the assertion without a further restriction on $T$.
\end{proof}

\subsection{A one-sided comparison for two distant tests}
We also need a one-sided form where the remote graph need
not have a gap free of defects. Suppose two balls of radii
$l_p,l_z$ about $p,z$ have $l_p,l_z\ll_* D=|p-z|$.
Keep the inner reductions near $p$ up to radius $l_0$
with $l_p\ll_* l_0\ll_*D$. Suppose the remaining
reductions are outside two larger balls with radii
\begin{equation}\label{eq:twoballcost}
          l_p'\gg_* l_p,\qquad l_z'\gg_* l_z .
\end{equation}
For the power-size boxes $l_z$ below it suffices that
their logarithms and those of the enlarged boxes are
comparable with $j$. Then for nonnegative bounded tests in the two balls the
mass of a $pz$ current, divided by $G(p,z)$, is bounded above
by their mass under the product of the $D_-$ weighted law
at $p$ and the full weighted law at $z$, up to negligible
error. Here take $G(p,z)\ge j^{-C}\langle p-z\rangle^{-2}$,
and assume the gaps from $l_0$ and $l_z$ to $D$ admit intermediate radii below $\rho_2$
separated by gaps from both ends. Indeed discard the other
reductions by \eqref{eq:sgdom} and \cref{lem:partgap}, apply \cref{thm:gap} between
$l_0$ and the remote ball (for example with an upper cutoff
$\le D/4$), and then \eqref{eq:betterend} at $z$.
A common constant-factor enlargement of the radii or a bounded
translation of a root has no effect on the argument.
The restriction to bounded tests in these comparisons also
allows a polynomial in $j$ as bound by increasing the requested
error exponent. The versions with both balls free of defects,
or with only one terminal tested, follow from the same proof.

\section{Localising the response to a set of deleted sites}
\label{sec:charges}

\subsection{The order of deletion}
Use the translation-invariant lexicographic order on $\Z^4$.
For a finite set $P$ and $p\in P$ put
$P_{<p}=\{v\in P:v<p\}$. Call
\[
 C(P,p;x,y)=G_{(P_{<p})^c}(x,y)
             -G_{(P_{<p}\cup\{p\})^c}(x,y)
\]
the contribution from $p$. Thus $A_P(x,y)=\sum_{p\in P} C(P,p;x,y)$
and $0\le C(P,p;x,y)\le G(x,p)G(p,y)$ by \eqref{eq:hole}.
This choice of order will matter when computing a coefficient.

For a set of holes $V$ not containing zero let $D_u(V)$ mean
their complement with surviving bonds at zero given strength
$u\in[0,\beta]$. For $e$ any neighbour of zero and terminal
weights $f,g$, write
\[
 J_{D}^{s}(f,g;e)
       =\cW_D^{0 f,e g}(A_s),
 \qquad J_D(f,g;e)=J_D^\infty(f,g;e),
\]
where $A_s$ now refers to $0,e$. Put this mass equal to zero if
$e$ is deleted. Define
\begin{equation}\label{eq:localcost}
 c_s(V;f,g)=\int_0^\beta\sum_{e\sim0}
 \big(J_{D_u(V)}^s(f,g;e)+J_{D_u(V)}^s(g,f;e)\big)\,\dd u.
\end{equation}
By differentiating the bonds at zero and switching as in
\eqref{eq:bondrule},
\begin{equation}\label{eq:chargeexact}
    C(P,0;f,g)=c_\infty(P_{<0};f,g)
                  +\text{endpoint contribution at zero}.
\end{equation}
More explicitly, the endpoint contribution is $f(0)g(0)$,
since at $u=0$ the isolated site has diagonal correlation one.
At sites removed from the graph, endpoint weights are always
discarded. The derivative of $G(x,y)$ at a bond $0e$ is
$J(0x,ey)+J(0y,ex)$, including coincidences, by the two
products and $U_4=-2I$. These identities pass from boxes
by dominated convergence using the two products. With weight
$h^*$, the isolated-site correction will be negligible.

From now through the scale calculation write
\[
 H=j^\alpha,\quad \alpha=1/100,\quad r_i=\exp(j+iH),
 \quad r=r_0,\quad \Omega=B-B_r+H,\qquad j\longrightarrow\infty .
\]
Here $i$ is a bounded real offset. Unless explicitly stated otherwise we work in
the window
\begin{equation}\label{eq:window}
          j+300H\le T/2\le 2j .
\end{equation}
A change of $O(H)$ in the upper bound $2j$ will make no difference.
By \eqref{eq:slide} and \eqref{eq:bcompare}, $B\asymp B_r$ and
$B\to\infty$. For the bounded offsets used below we have
$B_{r_i}=B_r+O_i(HB/T)$ by the shell estimate following
\eqref{eq:slidU}. We distinguish costs of intervals of $O(H)$
dyadic shells from those of longer ranges.

Define the local functional and its mean by
\begin{equation}\label{eq:localw}
    U_j(P)=c_{r_{-4}}(P_{<0}\cap\Lambda_r;h^*,h^*),
      \qquad w_j(t)=\E_{\mu_0} U_j(P).
\end{equation}
The integrand is bounded by a constant. The measure $\mu_0$ arises
because at a visit to zero a source component has two arms,
by switching.

\subsection{Some uniform summation rules}
We specify conventions for ignoring rare geometric exceptions
in the proof. Only a fixed number of arms will be used at a time.
For a marked site $v$ call the two full-lattice functions
\[
       k_*(v)=G(v),\qquad
       k_y(v)=G(v)G(v,y)/G(y)
\]
the visit weights from zero. For a root $e$ use $G(e,v)$ in
the first factor, retaining the normaliser at zero, so the
result is bounded by a constant times $k_Y$ for $|e|\le1$.
Equivalently we can use a normaliser at $e$ for remote
terminals. Throughout this calculation a deterministic terminal
is at distance at least $r_{20}$ from zero and within
$t^{-1/2}\exp(-100H)$, unless it is a short comparison endpoint
specified in a gap. One can extend this range to
$t^{-1/2}j^C$ provided $G(y)\ge j^{-C}\langle y\rangle^{-2}$.
For such terminals
\begin{equation}\label{eq:treelegs}
 k_Y(v)\lesssim j^C\big(G(v)+G(v,y)\big),\qquad
       \sum_v k_Y(v)^2\le j^{C'}.
\end{equation}
For $*$ omit the second term. For finite $y$, at least one
distance is at least $|y|/2$, so use the infrared bound on
that leg. We use $j^C$ to denote some finite power, which
can increase from line to line.

Here are details of the moment and error bounds used with these
rules.
\begin{enumerate}[label=(\roman*)]
\item In a supplemented arm to an allowed terminal, or two
independent arms from zero to allowed terminals, let $P$ be
the component of zero. For $m$ between $r_{-100}$ and
$t^{-1/2}j^C$,
\begin{equation}\label{eq:Pmoms}
  \E |P\cap\Lambda_m|^k\le C_k j^{C_k} m^{2k},
     \qquad
  \E \Big(\sum_{v\in P}G(v,z)\Big)^k\le C_k j^{C_k}
\end{equation}
for any fixed positive integer $k$, uniformly in $z$.
One may also use the unnormalised laws on any subgraph,
divided by the full terminal normalisers.
In fact a double current with arms from zero to $a,b$ has
the law of the cluster of a supplemented $ab$ pair marked
at zero, divided by the appropriate mass. Apply
\eqref{eq:manyvisit}. After division by $G(a)G(b)$, remove
one long leg on each portion from a deterministic endpoint
to zero, paying $C_k j^{C_k}$ by the same argument as
\eqref{eq:treelegs}. For a weighted endpoint sum its
incident factor against $h^*$ first. The remaining product
is a forest with $k$ edges, each component rooted at one
specified site (including the possible isolated roots).
For a supplemented single arm the same reasoning uses only
one endpoint. Sum from the leaves to the roots, using
$\sum_{v\in\Lambda_m}G(v,z)\lesssim m^2$ and
$\sum_v G(v,z)G(v,z')\le B$. This proves \eqref{eq:Pmoms}.
The proof also works if some of the visit weights are
$k_Y$ using \eqref{eq:treelegs}.

The bound on the count in a box holds at all radii
$m\ge1$ and all box centres, with the root kept fixed.
In the marked version the root may be translated if the
full normalisers are translated with it and the lower
bounds hold for the corresponding displacements.
In these applications the power before taking the $k$th
moment can be chosen independently of $k$: each deterministic
endpoint only costs one factor $C_k j^C$ and the remaining
bounds cost at most one power of $B$ per leaf.
Use arbitrarily high fixed moments in Markov's inequality.
Cauchy--Schwarz allows additional weights with polynomially
bounded second moments.

\item For currents with arbitrary two source pairs, call the union
of the designated single source components enlarged to their
components in the sum $U$. At a remote $v$ let $F$ be a test in
$[0,1]$ of the part of the component $C_v$ reached within
$v+\Lambda_m$. Use $1,2$ as names for the source pairs and $o$
for a sourceless current. For simplicity take distinct endpoints
within each pair. Then
\begin{align}
 &\E^{1,2}[\ind_{\{v\in U\}}F]
  -\E^{1,o}[\ind_{\{v\in U\}}F]
  -\E^{o,2}[\ind_{\{v\in U\}}F]\notag\\
 &\quad=((\nu_1-\nu_o)\otimes(\nu_2-\nu_o))F
       -\E^{o,o}[(1-r_1)(1-r_2)F],
               \label{eq:testremote}
\end{align}
where $\nu_i$ denote the single-current laws,
$r_i$ on the right here is the ratio of the $i$th pair's
correlation after deleting $C_v$ to its original correlation,
and $U$ in a term with one pair refers to that source component.
Indeed condition on $C_v$ on the complementary event of each
term. This gives factors $r_1r_2,r_1,r_2$, respectively,
since the test of $C_v$ itself is preserved. Subtraction proves
the formula. The last term is nonpositive with its displayed
sign. By \cref{lem:peel}, the total variation in each factor
of the first term on the tested box is at most twice the
single-current probability of its source component hitting
the box. This follows because the part avoiding the box,
as a measure on its edges, is dominated by the sourceless
probability. For constant $F=1$ there is no variation error.
In particular the union visit mass is at most the sum of
the two supplemented visit masses, with the unused normaliser
included. This also follows directly from $1-r_1r_2\le
(1-r_1)+(1-r_2)$.

The bound for $P$ with a common root applies to coincidences
at weighted terminals as well. For instance a realised endpoint
equal to the root simply makes that arm sourceless. If both are
sourceless use \eqref{eq:one} with repeated endpoint for the
root component. Equivalently, in \eqref{eq:testremote} one
can designate a root component in a sourceless factor with
pair $aa$, using $r_i=\ind_{\{a\notin C_v\}}$; its variation
factor is zero. This convention counts the component containing
$a$ even if it is isolated.

\item We use the following local inverse count at a marked common
site $v$. Take $m=r^{1/100}$, restrict both clusters at $v$ to
connections inside $v+\Lambda_m$, and write $Z_v$ for the
reciprocal of the number of common sites so reached. Thus
$0< Z_v\le1$. For two pairs of independent weighted arms
from $v$ there is a fixed $\kappa>0$ such that
\begin{equation}\label{eq:invpower}
                  \E Z_v^{1+\kappa}\lesssim B^{-1-\kappa}.
\end{equation}
Use \cref{lem:invlocal} with $s=r^{1/5}$ and $\delta=1/20$,
so $s^\delta=m$, $s\le\rho$ and $B_s\asymp B$.
It applies also to admissible terminals at distances at least
$r^{1/4}$, allowing any fixed powers of $j$ in the lower bound
on their correlations by adjusting its exponent.

In uses of this estimate we record explicitly how to replace
a marked source cluster locally by the weighted pair. Take
one or two source pairs, normalised by their full correlations,
each with root $a$ within one step of zero or at another
specified site. A terminal may be weighted. Write
\[
 k(a,h^Y;v)=G(a,v)G(v,h^Y).
\]
When the pair is the only one its local visit measure at $v$
equals this weight times the two arms from $v$, by switching.
When two pairs are used, the upper bound for the local visit
measure is the sum of such weights times the same local
two-arm law, plus errors. Indeed use \eqref{eq:testremote},
then \eqref{eq:betterend} on the two switched arms. Include the
unused normalisation for the other pair. This estimates tests
of the component connected to $v$ inside $v+\Lambda_m$,
without requiring a local order on the two colours.
It also applies when the test involves an independent cluster
held fixed.

Here and below the marks are at distance at least $r^{1/4}$
from each finite leg end, and all sites considered are within
$t^{-1/2}T^{100}$ of the origin. Sites farther out for a
summation with a decaying full correlation from the origin
can be discarded at negligible cost by the exponential bound
in \eqref{eq:sharpdecay} and \eqref{eq:bcompare}. For an
intermediate leg of length $d$ with
$G(d\text{ displacement})< j^{-M}(1+d)^{-2}$, use the
unnormalised visit bound without any gain from $Z_v$,
retaining the small factor $j^{-M}$. Here $M$ can be chosen
arbitrarily large for each requested accuracy; the constants
of the endpoint comparisons may then depend on it.
For example, if $d=|v-y|$
and that leg is small, its contribution to $k_y(v)$
is bounded by
$C j^{C-M}(\langle v\rangle^{-2}+\langle v-y\rangle^{-2})$
using the original terminal bound at $y$. The direct test error in \eqref{eq:testremote} is bounded
by the product over the two pairs of
\[
  C j^C m^4
     \big(\langle a-v\rangle^{-2}+\langle y-v\rangle^{-2}\big)
\]
by \eqref{eq:one} summed over the small box and the proof of
\eqref{eq:treelegs}. For weighted terminals omit the second
term. Thus that product is at most
$C j^C r^{-1/3}$ times the sum of the same inverse-square
kernels without $m^4$. In all these rules the sums of
squares of the inverse-square kernels on the indicated
finite range cost at most $C(1+T)$ by the shell count.
It follows by Cauchy--Schwarz that the indicated additive
errors are negligible when integrated against any one
additional visit weight. The same argument holds with
further fixed polynomial factors, or with a second independent
mark tested in this fashion, by applying the comparisons
one at a time.
\end{enumerate}

\subsection{A sandwich for local disconnection}
\paragraph{A switch off an adaptively chosen set.}
We show how to keep a local disconnection test when the graph of
the second source pair depends on the first supplemented pair.
Work on a finite graph $D$ with nonnegative couplings and fixed
terminals $p,x,b,y$. Let $S=S(n_1,n_2)$ be a vertex set with
the property that changing $n_2$ on edges with both ends outside
$S$ leaves $S$ unchanged. Allow any bounded test $f$ of $n_1$, $S$ and the counts
of $n_2$ on edges incident to $S$. Define
\[
 R_S(n_2;b,y)=
 \PP_{D-S}^{\varnothing}
   \big[b\link y\text{ in }n_2|_{D-S}+n_3\big],
\]
where $n_3$ is the independent current in this probability.
Set $R_S=0$ if $b$ or $y$ is absent from $D-S$. Then
\begin{equation}\label{eq:adaptiveswitch}
 \cW_D^{p x,\varnothing}[f\,G_{D-S}(b,y)]
       =\cW_D^{p x,b y}[f\,R_S(n_2;b,y)] .
\end{equation}

Indeed expand the left side with a third current of sources $by$
on $D-S$. Fix $n_1$, the set $S$, the counts of $n_2$ incident
to $S$, and the uncoloured labelled total of $n_2,n_3$ on
$D-S$. The product denominator is
$(Z_D^\varnothing)^2 Z_{D-S}^\varnothing$. Every total on the
left connects $b,y$ off $S$ by parity in the third colour.
Choose one path by a fixed ordering on the labelled total there
and exchange its units between the second and third colours.
The couplings on the toggled edges agree, so the factorial
weights are preserved on labelled assignments. The data fixing
$S$ and $f$ have not changed, hence neither has the denominator.
The reverse uses the same path on every total on the right
with the indicated connection. This gives \eqref{eq:adaptiveswitch}.
For $b=y$ present use the empty path. Missing designated sites give
zero mass, even for coincident pairs. Zero-strength bonds have no
units to toggle. Summation against nonnegative terminal weights
is therefore allowed without changing any normaliser.

Take a box $I$ containing $p,b$ and let $S_I$ be the component
of $p$ in the sum of $n_1,n_2$ restricted to $I$. The counts
incident to $S_I$ within $I$ certify both its connectivity and
the absence of a further edge out of it, so the required stability
holds. In the two-source-pair law, let $\cC_b^{(2)}$ be the
whole single component of $b$ in the second current. If it
misses $S_I$, then $R_{S_I}=1$ since that current already
connects $b$ to $y$ off $S_I$. If $b\in S_I$, then
$R_{S_I}=0$. With $A_I$ denoting disconnection of $p,b$ inside
$I$, we have the exact bounds
\begin{equation}\label{eq:adaptivesandwich}
 \cW_D^{p x,b y}[\cC_b^{(2)}\cap S_I=\varnothing]
 \ \le\ \cW_D^{p x,\varnothing}[G_{D-S_I}(b,y)]
 \ \le\ \cW_D^{p x,b y}[A_I].
\end{equation}
Both bounds allow an additional nonnegative test $f$ as above.
In particular the untested bounds with local $S_I$ pass to the
subcritical free limit by local convergence and convergence on
each of the finitely many possible complements, using the
source-cluster tails of \cref{sec:currents} for the first event.

\paragraph{Application with distant terminals.}
For the next lemma let $D$ be any of the allowed graphs,
with two pairs $0X,eY$, each terminal weighted or normalised
by the full correlation at zero. We suppress the $h$ on
the endpoints in current masses. Let $K$ denote the component
of zero in a supplemented $0X$ pair and $K_l=K\cap\Lambda_l$.

\begin{lemma}\label{lem:sandwich}
For $d\ll_* l\ll_* s$ with both terminals beyond $s$ by a gap,
and $s\ll_*\rho_2$, we have up to negligible additive errors
\begin{equation}\label{eq:sandwich}
 J_D^s(h^X,h^Y;e)
 \ \le\ \sum_K W_D^{0X}(K)\,G_{D-K_l}(e,h^Y)
 \ \le\ J_D^d(h^X,h^Y;e).
\end{equation}
Here $D-K$ denotes $D\setminus K$. If a root is missing use
zero masses. The estimates are uniform in the domain.
If $\Lambda_d$ contains both roots, the upper bound holds with
zero error for all $l\ge d$, without any gaps or endpoint restrictions.
\end{lemma}
\begin{proof}
For the upper bound take $I=\Lambda_d$ in
\eqref{eq:adaptivesandwich}. Since $S_I\subset K_l$, Griffiths
gives the claim. For the lower bound choose
$l\ll_* l'\ll_*s$ and use $I=\Lambda_{l'}$. On $A_s$ the
single source component of $e$ misses $S_I$ except for a
detour of that single current, negligible by \cref{sec:gap}(ii).
The first inequality of \eqref{eq:adaptivesandwich} now bounds
the mass by the middle integral there plus a negligible error.
In the supplemented pair $K_l\subset S_I$ except for a detour
of that pair, again negligible by \cref{sec:gap}(ii).
By Griffiths $G_{D-S_I}(e,h^Y)\le G_{D-K_l}(e,h^Y)$ off this
exception. Unused normalised terminal factors are bounded by a
constant. This proves the lower bound.
\end{proof}

For $s_1\ll_*s_2$ choose $l_1\ll_*s_1$ and $l_2\gg_*s_2$,
keeping the gaps and endpoint hypotheses, or take $s_2=l_2=\infty$.
It follows by \eqref{eq:hole} before the union bound that
\begin{align}
 J_D^{s_1}-J_D^{s_2}
 &\le\sum_K W_D^{0X}(K)\sum_L W_{D-K_{l_1}}^{eY}(L)
       \ind_{\{K\cap L\cap(\Lambda_{l_2}\setminus\Lambda_{l_1})
                         \ne\varnothing\}}+\mathcal E .
                 \label{eq:extendcost}
\end{align}
For the infinite upper radius, use the exact formula for $J_D$
by conditioning. There is also a separate bound for adding a
set of holes $V$:
\begin{equation}\label{eq:addcost}
 J_D-J_{D-V}
 \le \sum_K W_D^{0X}(K)\, G_{D-K}(e,h^Y)
                    \ind_{\{K\cap V\ne\varnothing\}}
        +\text{the exchanged term}.
\end{equation}
Indeed the mass of a fixed pair of disjoint source components
avoiding $V$ can only increase on deleting $V$. The internal
weights are unchanged and the partition ratio for removing their
union increases by Griffiths. There is no assertion of monotonicity
for $J_D$ itself.

\section{Estimates for a change of cutoff}\label{sec:cost}

A key point in this section is to keep a factor from the inner
disconnection even when estimating an outer hit. Without that
factor an error small in absolute terms could be larger than
the entire response.

Set $j'=j-70H$ and write $w'=w_{j'}(t)$.
In particular $r'=e^{j'}=r_{-70}$. We continue to use
\eqref{eq:window}, allowing $O(H)$ changes at its upper end.
Thus $B_{r'}\asymp B$.
For the set $P$ containing zero, take the component in a
sum of two independent currents with arms to $A,A'$.
For these and the contact terminals $X,Y$ use weighted or
deterministic terminals as in \cref{sec:charges}, always with
full normalisers at zero. If $A=A'=*$ then $P$ has law $\mu_0$.
For parts (i),(ii) assume all deterministic terminals have
pairwise distances at least $r_{20}$, and if there is more
than one, require all finite boundary radii of the set of
marks to be at most $r_{10}$. There is no such restriction
for part (iii).
Use the graphs
\[
             D=D_u(P_{<0}\cap E)
\]
where $E$ is a deterministic union of a bounded number of
concentric radial ranges containing $\Lambda_{r_{-40}}$.
As before take the sum over the incident directions and
the two terminal assignments and integrate $0\le u\le\beta$.
We will write this operation as $\int_{\rm bond}$.
For a set of marks $\mathcal V$ define
\begin{equation}\label{eq:costsum}
 \mathcal B(\mathcal V)=
 \sum_{v\in\mathcal V}
 \big[k_X(v)k_Y(v)+(k_X(v)+k_Y(v))(k_A(v)+k_{A'}(v))\big].
\end{equation}
An endpoint exactly equal to a deleted site gives zero
in the corresponding mass.

\paragraph{Verification scope.} The general comparison in this proposition is retained from the research draft. The verified subcritical route uses the narrower matched price and signed-deficit estimates; the broader statement requires separate checking.

\begin{proposition}\label{prop:price}
The following bounds hold with negligible additive errors.
\begin{enumerate}[label=(\roman*)]
\item For \eqref{eq:extendcost} with $l_1\ge r_{-20}$ and
$\mathcal V=\Lambda_{l_2}\setminus\Lambda_{l_1}$,
\[
 \E_P\int_{\rm bond} (J_D^{s_1}-J_D^{s_2})
            \lesssim \frac{w'}B\sum_{v\in\mathcal V} k_X(v) k_Y(v).
\]
Here we require $s_1\gg_* l_1$ and the gap conditions of
\eqref{eq:extendcost}, including that $l_2$ if finite is before
the terminals and $\rho_2$ by gaps. With \emph{no} $P$ and the
full graph, both terminals weighted, and no bond integration, we get
\[
 q_{s_1}-q_{s_2}
   \lesssim \frac{q_{d}}{B}\sum_{v\in\mathcal V}G(v)^2,
       \qquad d=r'\exp(-4(j')^\alpha).
\]
\item For additional holes $V=P_{<0}\cap\mathcal V$ in
\eqref{eq:addcost}, where $\mathcal V$ is a bounded union of
radial ranges outside $\Lambda_{r_{-20}}$ disjoint from $E$,
\[
 \E_P\int_{\rm bond}(J_D-J_{D-V})
             \lesssim(w'/B)\mathcal B(\mathcal V).
\]
\item With no further restriction on $E$ than that it contain
$\Lambda_r$,
\[
       \E_P\int_{\rm bond} J_D\le w_j(t)+\mathcal E .
\]
This last assertion holds also with a polynomially bounded
nonnegative test of $P$ left in the expectation if on the
right we keep $U_j(P)$ in the same expectation. For this
version the test can involve the whole set $P$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (iii) relax disconnection to radius $r_{-4}$.
Drop the holes beyond $r$ using \eqref{eq:sgdom} and
\cref{lem:partgap}, with negligible logarithmic cost.
With no holes beyond $r$, comparison of either terminal with
the weighted one follows from \cref{thm:gap}. These steps
were pointwise in $P$, 
so we obtain the asserted version with the test.
Without a test the mean of $U_j(P)$ differs negligibly from
$w_j(t)$: localise $P$ up to radius $r$ in a slightly larger
box by \cref{sec:gap} and change its deterministic endpoints
to weighted ones via \cref{thm:nearmix}.

\paragraph{Choice of the common mark for (i) and (ii).}
For (i) use \eqref{eq:extendcost} and mark a common
$v\in\mathcal V$ of $K,L$, dividing the weight by their number
of common sites in $\mathcal V$. For (ii) mark a common
$v\in\mathcal V$ of $K,P$ in \eqref{eq:addcost}, dropping
the restriction on order for the upper bound, and divide by
the corresponding number in $\mathcal V$. The exchanged term
is the same calculation with $0,e$ interchanged as
arm roots. The centres of the boxes and the hole set
do not change. All root comparisons used below allow this
bounded displacement, and the inner disconnection with
two weighted terminals is invariant under exchanging the
two labels. Away from boundaries the reciprocal
is bounded by $Z_v$ of \cref{sec:charges} computed from the
two relevant components by restricting the connections to
$v+\Lambda_m$, $m=r^{1/100}$. We describe the exceptional
sets before using this bound.

Without the reciprocal, fixed marked masses are bounded by a
constant times the summands in \eqref{eq:costsum}. For (i)
use \eqref{eq:one} in each pair, starting with $L$ conditionally
on $K$, and Griffiths. For (ii) use \eqref{eq:one} for $K$,
and \eqref{eq:testremote} with constant test for $P$.
In (i) only the first product in \eqref{eq:costsum}
is used. The sum in \eqref{eq:costsum} is polynomial in $j$ by
\eqref{eq:treelegs}. Discard the tail beyond
$t^{-1/2}T^{100}$ and any intermediate legs below
$j^{-M}$ times the inverse-square bound as in
\cref{sec:charges}. We detail the order of these truncations. Fix a requested
error $O(j^{-A_0})$ and the original terminal parameters.
Before any intermediate denominator is introduced, the
pointwise mass bound for one visit is the full product of
its two legs divided by the original normaliser. A small
leg gives $j^{C-M}$ times the inverse-square envelopes of
\cref{sec:charges}, where $C$ depends only on the original
parameters. An additional visit weight gives a polynomial
cost independent of $M$ after summing the envelopes. Choose
$M$ now. All subsequent polynomial thresholds on size and
the constants in intermediate terminal comparisons may
depend on $M$. Where a sum of terms occurs this discards
only the term with that leg. In particular a bad leg
to $A$ does not discard the contribution with $A'$ at the
same site. In (ii) the split into these two terms is made
only in estimating the last expectation, after
\eqref{eq:remoterow}.

We discard $v$ within $r^{1/4}$ of an allowed deterministic
terminal. The cost is negligible since all the singularities
of the other factor in each product are at distance at least
$r_{20}/2$ there. Use the inverse-square envelopes of
\eqref{eq:treelegs} and the sum of one such kernel in the
small box. Also discard for each boundary radius $a$ of
$\mathcal V$ the strip $\big||v|-a\big|\le a^{9/10}$ when
$a\ge r_{-20}$. Its cost is negligible. In detail for two
inverse-square factors, if the two poles are at distance
$\gtrsim a$ from each other or one pole is zero, at least
one factor is $O(a^{-2})$ there. The case of
two nonzero poles requires at least two deterministic
terminals. Both are then at distance at least $r_{20}/2$
from the strip by the restriction on cutoffs. The sum of the
other over the strip is at most $C(a^{3+9/10})^{1/2}$, by
summing the radially decreasing inverse-square kernel on a
ball of the same order of volume.

For (i) require
\begin{equation}\label{eq:atv}
                  P\cap(v+\Lambda_{m^2})=\varnothing.
\end{equation}
By the one-site visit bound and \eqref{eq:treelegs}
the failure probability is $O(j^C m^8 r^{-1/2})$ for
each retained $v$. The two-arm cost for each $P$ is at
most $C k_X(v)k_Y(v)$, so these exceptions are negligible
after summing. For (ii), $v$ itself is in $P$, but no
holes of $D$ are in its radial range. The distance to
their allowed region is at least $c |v|^{9/10}$ by the
excluded strips. Thus in either case the holes stay away
from the box in which we test $Z_v$, by a gap.

\paragraph{Two disjoint locations.}
We give the estimates retaining tests near zero and $v$.
For the moment fix $P$. Abbreviate
\[
   D_0=D_u(P_{<0}\cap\Lambda_{r'}),\qquad
   a=r'\exp(-2(j')^\alpha),\qquad
   d=r'\exp(-4(j')^\alpha).
\]
We record the joint inequalities explicitly, with the data
generating $P$ held fixed. Use the two roots $p,b=0,e$ in
either order, with terminals $X,Y$, respectively. Put
\[
  k_{pX}=G(p,v)G(v,h^X),\qquad k_{bY}=G(b,v)G(v,h^Y).
\]
In the first supplemented pair let $S$ be the component of $p$
reached inside $\Lambda_a$. In particular $S\subset K$, and
$S\subset K_{l_1}$ in (i). Write $H_K,H_L$ for the components
of $v$ reached within $v+\Lambda_m$ in the respective sums.
Use $W$ here for the mass on the \emph{generating currents}:
the sets $K,L$ alone need not determine these local paths.
Let $\lambda$ be the unnormalised law of $S$ under
$W_{D_0}^{p*}$, and $\nu$ the law of the analogous local
component at $v$ under $\PP^{v*,v*}$. Set
\[
    M(S)=G_{D_0-S}(b,h^*)\in[0,1].
\]
For every joint test $0\le F\le1$ of the displayed arguments
we claim in (i)
\begin{align}
 &\int W_D^{pX}(\dd K)\,\ind_{\{v\in K\}}
        \int W_{D-K_{l_1}}^{bY}(\dd L)\,\ind_{\{v\in L\}}
                     F(S,H_K,H_L) \notag\\
 &\quad\le k_{pX}k_{bY}
   \left[\int M(S)F(S,H,H')\,\lambda(\dd S)
                  \nu(\dd H)\nu(\dd H')+\mathcal E\right],
                      \label{eq:jointpriceI}
\end{align}
and in (ii)
\begin{align}
 &\int W_D^{pX}(\dd K)\,\ind_{\{v\in K\}}\,
             G_{D-K}(b,h^Y)F(S,H_K) \notag\\
 &\quad\le k_{pX}
   \left[\int M(S)F(S,H)\,\lambda(\dd S)\nu(\dd H)
                       +\mathcal E\right].
                       \label{eq:jointpriceII}
\end{align}
The bound is uniform over the retained marks and fixed data.
Only $M(S)$, not its reciprocal, occurs.

First we prove for $0\le f\le1$
\begin{align}
 \int W_D^{pX}(\dd K)\,\ind_{\{v\in K\}} f(S,H_K)
    \le k_{pX}\left[\int f(S,H)\,\lambda(\dd S)\nu(\dd H)
                                   +\mathcal E\right].
                       \label{eq:Kapprox}
\end{align}
Switching at $v$ to the two sources $pv,vX$ preserves both
data, which are functions of the sum. For the $pv$ current
use \eqref{eq:sgdom} on the union of the two test boxes
to restore $D$ to $D_0$. Telescope the partition ratios over
the two pieces. The logarithmic cost by \cref{lem:partgap} is at most
\[
 C L(a)L(r')(a/r')^2+C L(m)L(m^2)m^{-2}=\mathcal E,
\]
since the changes are beyond $r'/2$ from zero and $m^2/2$ from $v$.
For the second separation use \eqref{eq:atv} or the strip
exclusion. Now apply \cref{thm:gap} at $n=r'+2,N=r_{-40}$
with the zero-based weight $1/G(v)$, using
$G(p,v)/G(v)=1+\mathcal E$ on the retained legs.
The log gap is $30H+o(1)$. The inner factor is the $D_0$
weighted arm from $p$, and the exterior factor is the full
$0v$ law, which we read in reverse from $v$.

For the $vX$ current there is a direct exchange on a finite graph.
Put $R=r'/2$ and $h=h^X$. The two graphs $D,D_0$ agree on every
edge inside $\Lambda_R$, $a\ll_*R$, and $|v|>R$. We claim the
joint comparison
\begin{equation}\label{eq:remoteexchange}
 \left.\cW_D^{v h}\right|_{\mathcal I_a,\mathcal O_R}
 =
 \left.\cW_{D_0}^{\varnothing}\right|_{\mathcal I_a}
       \otimes\left.\cW_D^{v h}\right|_{\mathcal O_R}
       +O_{\rm TV}\big(\mathcal E\,G(v,h)\big).
\end{equation}
Here the graph in the outer factor is still $D$.

Take a realisation $x$ of the terminal and add an independent
sourceless current on $D_0$. Keep deleted vertices as isolated
sites, omitting any term with a deleted terminal in $D$.
Call a total bad if a component of the sum meets both
$\Lambda_a$ and the exterior of $\Lambda_R$. On every other
total exchange all units of all sum components meeting that
exterior. This toggle is fixed by the uncoloured total.
It leaves the inner counts in the first colour and puts the
original exterior counts in the second. The $vx$ boundary
moves to the second colour since $v$ lies outside and, if
$x\ne v$, the two sources are connected in the first colour.
The same exchange preserves both empty boundaries when $x=v$.
The resulting graphs in order are $D_0,D$. On edges where the
couplings can differ, all units were exchanged. On other edges
the couplings agree. The factorial weights and the product of
sourceless normalisers are preserved. The map is its own
inverse, including the graph exchange, on the same set of totals.

This unrestricted exchange of sum components also preserves
weights on bad totals, where we no longer ask for the inner
test to be preserved. Hence the variation error is at most
twice the bad mass. If the first single component at $v$ misses
$\Lambda_{R/2}$, a bad total gives a crossing in
$a\le |z|\le R/2$ away from the sources. By
\cref{lem:neutral} this costs at most
$C L(a)L(R)(a/R)^2 G(v,h)$. The remaining mass is a single
source hit of $\Lambda_{R/2}$. By \eqref{eq:hitbox} its ratio
to $G(v,h)$ is bounded by
\[
 C R^2 L(R)
 \begin{cases}
 \langle v\rangle^{-2}, &X=*,\\
 j^M\big(\langle v\rangle^{-2}+\langle X\rangle^{-2}\big),
       &X\ \text{deterministic},
 \end{cases}
\]
using $G(v,X)\ge j^{-M}\langle v-X\rangle^{-2}$ on the
retained legs. Both errors are negligible since $a/R$,
$R/|v|$ and, when present, $R/|X|$ are exponentially small
in $H$. This proves \eqref{eq:remoteexchange} in full-lattice
normalisations, with no division by a depleted correlation.

For the test in $v+\Lambda_m$ use \eqref{eq:sgdom} and
\cref{lem:partgap} to remove all reductions in the outer factor.
They are outside $v+\Lambda_{m^2/2}$ by \eqref{eq:atv} or the
strip exclusion in (ii). Apply \eqref{eq:betterend} centred at
$v$ with $n=m,N=r^{1/5}$ to obtain $G(v,h)$ times the local
law under $\PP^{v*}$ as an upper bound with negligible
relative cost. The same radii apply to the far end of the
$pv$ current. For a joint nonnegative test bounded by one,
first fix either current's two restrictions and apply the
other comparison, then integrate and apply the first one.
The mass bounds for the two factors are $C G(p,v)$ and
$G(v,h)$, respectively. Thus the additive error is bounded by
$\mathcal E\,G(p,v)G(v,h)$ even for a test coupling the two
local components. This proves \eqref{eq:Kapprox}.

In (i) fix all the generating data of the first pair. Switch
the visit of the second pair at $v$, this time on $D-K_{l_1}$.
For the test in \eqref{eq:jointpriceI} its inner integral is at most
\begin{equation}\label{eq:Lapprox}
 k_{bY}\left[M(S)\int F(S,H_K,H')\,\nu(\dd H')+\mathcal E\right].
\end{equation}
Indeed the two new sources are $bv,vY$. For $bv$ restore only
to $D_0-S$ by \eqref{eq:sgdom} on $v+\Lambda_m$.
The extra holes of $K_{l_1}$ are at distance at least
$l_1^{9/10}$ from $v$ up to rounding. Thus \cref{lem:partgap}
again costs $1+\mathcal E$. If $b$ is missing from $D_0-S$ the
original integral vanishes. Otherwise use \cref{thm:gap} in
the original coordinates with $n=r'+2,N=r_{-40}$ and no inner
test. Its inner mass is exactly $M(S)$. Reverse at $v$ as
above. For $vY$ restore the full graph directly on its test
at $v$. For both use \eqref{eq:betterend} with $n=m,N=r^{1/5}$
about $v$. The retained deterministic legs have length at least
$r^{1/4}$ and the prescribed lower bound with a fixed exponent.
The change from $G(v)$ to $G(b,v)$ costs a negligible relative
error by \eqref{eq:grad}. This proves \eqref{eq:Lapprox}.
The first marked measure has mass at most $k_{pX}$ by
\eqref{eq:one} and Griffiths, so the integrated error is at most
$\mathcal E k_{pX}k_{bY}$. Apply \eqref{eq:Kapprox} to the
remaining joint test $M(S)\int F(S,H_K,H')\,\nu(\dd H')$.
This proves \eqref{eq:jointpriceI}.

In (ii) Griffiths and \cref{thm:gap} at the same radii give
\begin{equation}\label{eq:eapprox}
      G_{D-K}(b,h^Y)
             \le G_{D_0-S}(b,h^Y)
             \le M(S)+\mathcal E .
\end{equation}
The exterior law here has mass one. Inserting this bound
and using \eqref{eq:Kapprox} with $M(S)F(S,H_K)$ proves
\eqref{eq:jointpriceII}. These are upper bounds on integrals.
They do not compare conditional laws given $S$ or a rare event.

In both estimates the remaining inner mass satisfies
\begin{equation}\label{eq:survfactor}
     \int M(S)\,\lambda(\dd S)\le
                  J_{D_0}^d(h^*,h^*;e) .
\end{equation}
Indeed the component reached in $\Lambda_d$ is contained in $S$.
Apply \eqref{eq:adaptivesandwich} with $I=\Lambda_d$ and Griffiths.
Keeping $D_0-S$ in the second kernel gives this earlier
disconnection factor before any conditioning.

\paragraph{The two remaining integrals.}
For (i), use \eqref{eq:jointpriceI} with
$F(S,H,H')=1/|H\cap H'|$. The mark belongs to both sets.
It is legitimate to retain local clusters in these computations:
one first lifts each set mass to the pair of currents defining it,
and then bounds the reciprocal by the one computed on the paths
inside the box at $v$. The latter is unchanged by the switches
on the respective sums. The product of the two local laws has
inverse moment $O(1/B)$ by \eqref{eq:invpower}. At zero use
\eqref{eq:survfactor}. After integration over the bond the
upper bound, up to negligible errors, is
\[
       \frac{C}{B}\sum_{v\in\mathcal V}k_X(v)k_Y(v)\,
                    \E_P U_{j'}(P).
\]
The last mean equals $w'$ up to negligible error as in (iii).
If $P$ and the bond interpolation are absent and $D$ is the
full graph, the argument gives exactly the asserted bound
with $q_d$ in place of this mean. In multiplying visit weights
we used $G(e,v)\lesssim G(v)$, which follows by Griffiths and
$G(0,e)\gtrsim1$.

For (ii) let $F_v(P)\in[0,1]$ stand for the expectation of the
local reciprocal with the first cluster at $v$ drawn from
$\PP^{v*,v*}$. Its other argument is the component reached
locally from $v$ in the sum defining $P$.
By \eqref{eq:jointpriceII} and \eqref{eq:survfactor} we must bound, before exchange,
\begin{equation}\label{eq:remoterow}
        \E_P U_{j'}(P)
          \left[\sum_{v\in\mathcal V\cap P} k_X(v) F_v(P)\right]
\end{equation}
where the expectation covers the whole product, with the
geometrically excluded sites and the small legs in $k_X$
left out of the sum. In the exchanged assignment the same
argument uses $k_Y$ instead of $k_X$. All dependence
of $U_{j'}$ on the two currents generating $P$ can be confined
to $\Lambda_{r_{-60}}$ up to negligible error by localisation.
The bracket can be tested outside $\Lambda_{r_{-40}}$ by (iii)
of \cref{sec:gap}. To justify using these estimates for an
unbounded sum first cap the bracket at a sufficiently large
fixed power of $j$. This costs negligibly by \eqref{eq:Pmoms},
and bounding a capped test times a negligible probability
suffices for the localisations. On the displaced exterior test
the cap is retained until the full membership test is restored.
Hence \eqref{eq:bettercov} on the two independent currents
factors the expectation into $w'$ times the expectation
of the bracket, up to negligible error. Applying
\eqref{eq:testremote} to that bracket as in
\cref{sec:charges}(iii), and then \eqref{eq:invpower}, bounds
its expectation by
\[
          \frac{C}{B}\sum_{v\in\mathcal V}
                     k_X(v)(k_A(v)+k_{A'}(v))+\mathcal E.
\]
This proves (ii), including the exchanged term.
\end{proof}

\section{Matching local quantities at different temperatures}
\label{sec:narrow}

\subsection{The two coefficients}

Write
\[
 b_j=B^\circ_r,\qquad q(j)=q_{r_{-4}}^\circ,\qquad
 \theta_j=\frac{B-B_r}B+\frac HT,\qquad \eta=\frac HT .
\]
Define $w(j)$ by the following \emph{finite tests} at criticality.
Use the expression in \eqref{eq:localw}, with the bond integral
up to $\beta_c$, with these changes.
Take $y_j=\lfloor r_{10}\rfloor e$ and two independent single
currents with sources $0y_j$ at $\beta_c$. For $P$ use their
sum component at zero reached inside $\Lambda_{r_2}$.
For each contact terminal in the definition of $c_{r_{-4}}$
use $\ind_{\{\cdot=y_j\}}/G^\circ(y_j)$. Even though both contact
terminals are now the same, the disconnection test is local.
Take the expectation over $P$. In particular no critical current
with a macroscopic cluster conditioned to pass through zero
is needed in this definition.

Throughout \eqref{eq:window} we have
\begin{equation}\label{eq:criticalw}
  B_r=b_j+\mathcal E,\qquad
  q_{r_{-4}}(t)=q(j)+\mathcal E,\qquad
  w_j(t)=w(j)+\mathcal E.
\end{equation}
For the first use \eqref{eq:temperatureG} and
$S_r^\circ\lesssim r^2$. For the third, first localise $P$
up to radius $r$ in radius $r_2$ by the path estimates of
\cref{sec:gap}. With those holes fixed,
one can give both contact currents terminal $y_j$ divided by
$G(y_j)$ at negligible cost. Indeed use \cref{thm:gap} with
$l=r,L=r_6$, integrate out the exterior, and use the
gradient ratio in \cref{sec:gap} to evaluate the full exterior
mass. This works for each surviving bond and each $u$.
One can now replace the terminals for $P$ by $y_j$ using
\eqref{eq:betterend}, since the modified functional is uniformly
bounded even on exceptional sets, by Griffiths. Compare the
finite tests to their critical values with \cref{lem:tempTV}.
For the contact tests do this with the set of holes fixed
and the interpolation parameter $u/\beta$ fixed. The
prefactor $\beta$ and full normalisers can be replaced by their
critical values to the same accuracy by \eqref{eq:temperatureG}.
The second formula follows in the same way without holes.
After replacing both terminals by $y_j$ and going to criticality,
one may take the terminals to infinity by the critical version
of \eqref{eq:betterend} explained in \cref{sec:avoidance}.

There is an exact full-lattice counterpart of the last local
quantity. With $g$ as in \cref{sec:intersection},
\begin{equation}\label{eq:gw}
                  g=\E_{\mu_0} C(P,0;h^*,h^*).
\end{equation}
Indeed expand $I$ by \eqref{eq:exchangeI}, telescope the deletion
response and translate the contributing site to zero, just as
at the end of \cref{thm:intersections}. The lexicographic order
is translation invariant and both first endpoints are now
summed against $h^*$, with their cluster required to contain
zero. All terms are nonnegative. This proves \eqref{eq:gw},
including the diagonal correction $1/\chi^2$ of
\eqref{eq:chargeexact}.

\subsection{Summation on the last scales}

For any fixed offset $i$, $d=r_i$, and \eqref{eq:window},
\begin{align}
  &B-B_d\lesssim B\theta_j,\qquad
   S_d\lesssim (B/T)^{1/2} d^2,\qquad
      \sup_{|x|\ge d}G(x)\lesssim(B/T)^{1/2}d^{-2},
                                                        \label{eq:sharpshell}\\
  &\sup_u \sum_{|v|\ge d}G(v)G(v-u)\lesssim B\theta_j .
                                                        \label{eq:sharpconv}
\end{align}
Indeed the squared sum argument after \eqref{eq:slidU}
gives $S_d/d^2\lesssim(B/\log d)^{1/2}$ by monotonicity of $U$.
Use \eqref{eq:mms} for the pointwise bound. The bubble between
$r$ and $d$ costs $O(HB/T)$. For the convolution split off
$|v-u|\le d$ and use the last two estimates of
\eqref{eq:sharpshell}, then Cauchy--Schwarz on the remainder.
For $|u|\ge 2d$, the same bound holds without the restriction
on $v$, by splitting according to which distance is at least $d$.

Call a pair $(j,t)$ narrow when
\begin{equation}\label{eq:narrow}
      j+300H\le T/2\le j+C_0 H
\end{equation}
for any fixed $C_0\ge300$. Then $\theta_j\lesssim_{C_0}\eta$,
since up to $t^{-1/2}T^2$ there are only $O(H+\log T)=O(H)$
remaining dyadic shells, and the remaining bubble costs
$O(T^{-3})$ by \eqref{eq:upper} and \eqref{eq:mms}.

\paragraph{Verification scope.} The formal narrow estimates use fixed positive offsets at the physical subcritical temperatures. The original critical-scale parametrisation and any stronger comparison not in those statements remain under review.

\begin{proposition}\label{prop:narrow}
In a narrow pair, writing $q=q_\infty(t)$,
\begin{align}
 w_j(t)&\lesssim 1/B,\qquad
       |w_j(t)-g|\lesssim \eta/B,\label{eq:wnarrow}\\
 q_{r_{-4}}(t)&=q(1+O(\eta)).\label{eq:qnarrow}
\end{align}
Consequently for every large $j$ and throughout \eqref{eq:window}
\begin{equation}\label{eq:wupper}
      w(j)\lesssim 1/b_j,\qquad w_j(t)\lesssim1/B,\qquad
      q(j)\gtrsim 1/b_j .
\end{equation}
\end{proposition}
\begin{proof}
Let $j'=j-70H$ as in \cref{prop:price}. By that proposition
and \eqref{eq:gw}, with $\theta_j$ unrestricted,
\begin{equation}\label{eq:globalrough}
       w_j(t)-C w_{j'}(t)\theta_j-\mathcal E
            \le g\le w_j(t)+\mathcal E .
\end{equation}
For the lower bound extend disconnection from $r_{-4}$ to infinity
in the graph with just the earlier holes up to radius $r$.
Use (i) with $l_1=r_{-8}$. Then add the rest of the earlier holes
by (ii). All the terminals are weighted and \eqref{eq:sharpshell}
bounds the sum in \eqref{eq:costsum} by $C B\theta_j$.
For the upper bound use (iii), absorbing the diagonal term.
Without holes or bond integration (i) likewise gives
\begin{equation}\label{eq:qroughstep}
   0\le q_{r_{-4}}-q
       \lesssim \theta_j q_{d}+\mathcal E,\qquad
            d=\exp(j'-4(j')^\alpha).
\end{equation}
In the narrow range both inequalities can be iterated a fixed
number of times at the same temperature, since $j'$ just
requires increasing $C_0$ by a fixed amount. Use
$g\lesssim 1/B$ by \eqref{eq:gbound}, $q\gtrsim 1/B$ by
\eqref{eq:upper}, and $\eta^2\lesssim1/B$ since $B\lesssim T$.
Two applications in \eqref{eq:globalrough}, starting with
uniform boundedness, give $w_j(t)\lesssim1/B$ and hence also
$w_{j'}(t)\lesssim1/B$. Three in \eqref{eq:qroughstep} bound
the difference by $C(\eta q+\eta^3)\lesssim\eta q$.
This proves \eqref{eq:wnarrow} and \eqref{eq:qnarrow}.
Take $T/2=j+400H$ and use \eqref{eq:criticalw} to deduce
the claims for $w(j),q(j)$. Use \eqref{eq:criticalw} again
and $b_j\asymp B$ throughout the window to conclude.
\end{proof}

\section{Encounters with specified endpoints}
\label{sec:wave}

\subsection{Two currents starting far apart}
In \eqref{eq:window}, put
\[
       \pi_t(x)=G(x)/\chi,\qquad q=q_\infty(t),
   \qquad r_{30}\le |a-b|\le r_{80}.
\]
For independent currents with weighted terminals $X,Y$ from
$a,b$ set
\[
 P(a,b)=I(a,h^*;b,h^*)=\PP^{a*,b*}(a\link b).
\]
The meaning of $P$ with arguments will be distinct from a
random set $P$. Let $Z,Z'$ be independent with law $\pi_t$.
Write
\[
        h(a,b)=w(j)\sum_z G(a,z)G(b,z)\lesssim\theta_j.
\]
Use \eqref{eq:wupper} and \eqref{eq:sharpconv} for the bound.
Write $\mathcal N_{ab}$ for the measure of $X-Y$ on
$\{a\link b\}$ under $\PP^{a*,b*}$. We will exploit the fact
that a common translation of $X,Y$ drops out of this test.

\paragraph{Verification scope.} The broader endpoint variation estimate below is a research candidate. The main formal theorem uses only the bounded complementary tests of the subcritical route. The broader uniform variation conclusion requires separate verification.

\begin{lemma}\label{lem:endpoint}
The following bounds hold uniformly, where a positive part of
a signed measure is evaluated in total mass:
\begin{align}
 \big(\mathcal N_{ab}-h(a,b)\operatorname{Law}(Z-Z')\big)_+(\Z^4)
          &=\mathcal E,\label{eq:plusend}\\
 \big\|\mathcal N_{ab}-h(a,b)\operatorname{Law}(Z-Z')\big\|
          &\lesssim\theta_j^2 .\label{eq:TVend}
\end{align}
\end{lemma}
\begin{proof}
For fixed $X=x,Y=y$ use
$I(a,x;b,y)=\sum_P W^{ax}(P) A_P(b,y)$ by
\eqref{eq:exchangeI}. Telescope the deletion response in
lexicographic order and sum against $1/\chi^2$. Use
$h^{u,z}(v)=\ind_{\{v=u\}}/G(z,u)$.
The joint contribution at $z$ for these endpoints is
\begin{equation}\label{eq:commonshift}
 G(a,z)G(b,z)\,\pi_t(x-z)\pi_t(y-z)\,
       \E^{za,zx} C(P,z;h^{b,z},h^{y,z}) .
\end{equation}
Indeed the first marked component switches to the two arms
from $z$, while $G(z,y)$ is put into the terminal normaliser
of the second response. The normalised contribution in the
expectation is between zero and one. The common initial point
$z$ of the two endpoint weights is essential. Summing out the
actual endpoints at each $z$ instead gives
\begin{equation}\label{eq:Pratez}
      G(a,z)G(z,b)\,\E^{za,z*} C(P,z;h^{b,z},h^*) .
\end{equation}
In each expectation $P$ is the component of $z$ in the sum.

We can require all four terminal distances to $z$ to be at
least $r_{20}$, at most $t^{-1/2}T^{100}$, and each leg to
satisfy the $j^{-M}$ lower threshold from \cref{sec:charges}.
For the legs to $a,b$ the discarded weights have negligible
sum. Indeed the inner balls cost $C r_{20}^2/r_{30}^2$,
the far tail is controlled by \eqref{eq:sharpdecay} and
\eqref{eq:bcompare}, and each small leg has $\ell^2$ norm
$O(j^{-M}\sqrt T)$ within the remaining range. For $x,y$ use
$S_{r_{20}}/\chi$ and exponential decay. For the lower
threshold use the inverse-square kernel on the retained ball.
Its sum divided by $\chi$ is polynomial in $T$, so $M$
can be increased for each requested accuracy. On the retained
set the expectation in \eqref{eq:commonshift} is at most
$w(j)+\mathcal E$. Indeed the proof of \cref{prop:price}(iii)
works for two deterministic terminals in each pair. In the
contact pair relax the test to the small box, drop all earlier
holes beyond $r$ by \eqref{eq:sgdom}, and use \cref{thm:gap}
for each arm. For the first pair use localisation with
two deterministic terminals and
\eqref{eq:betterend} on both arms, obtaining \eqref{eq:criticalw}.
These upper bounds use no separation between different
terminals. This proves \eqref{eq:plusend} by the change of
variables $(x,y)\mapsto(x-z,y-z)$.

For the mass lower bound sum in $x,y$ first as in
\eqref{eq:Pratez}. Crucially, keep \emph{all} the good $z$
above, including near the two poles and at the thermal length.
The two finite terminals are separated by at least $r_{30}$.
Thus \cref{prop:price}(i),(ii) apply with the additional
terminal convention in \cref{sec:charges}, with cost over
$|v-z|>r_{-8}$. To make explicit
the use of the proposition, start with just the earlier
holes of $P$ up to radius $r$ about $z$. Extend disconnection
to infinity using (i), then add the rest of the holes by
(ii); the only new finite cutoff in (ii) is $r$.
The mean inner mass for the single deterministic terminal
in each pair is $w(j)+\mathcal E$ by the two comparisons
in the upper bound, with no holes to drop.
The sum of the costs, multiplied by $G(a,z)G(b,z)$, is
bounded, using \eqref{eq:wupper}, by
\[
 \frac{C}{B^2}\sum_{|v-z|>r_{-8}}
          G(v,z)^2
       \sum_{u_1,u_2\in\{v,z\}}G(a,u_1)G(b,u_2)
                  \ \lesssim\ (B\theta_j)^2/B^2 .
\]
Indeed each visit weight from $z$ has a factor $G(v,z)$.
Its other factor is one or cancels one of $G(a,z),G(b,z)$
replacing its argument $z$ by $v$. Each deterministic terminal
can occur only once in a product in \eqref{eq:costsum}.
The sum in $z$ is restricted to the good set. Hold $v-z$
fixed. For the term with both arguments $v$ use separation
of the poles in \eqref{eq:sharpconv}. In all other terms
one argument is $z$, where the corresponding distance is
at least $r_{20}$. The final sum over $v-z$ uses
\eqref{eq:sharpshell}. This proves the mass bound from
below with error $O(\theta_j^2)$, which together with
\eqref{eq:plusend} proves \eqref{eq:TVend}.
\end{proof}

\subsection{Detecting a connection in the exterior}
In subsequent uses take
\[
 a=\lfloor r_{50}\rfloor e_2,\quad b=-a,\quad
 m=r_{80},\quad l=r_{85},\quad M=r_{90},\quad R=r_{95}.
\]
Use $O$ for the event that among the vertices of radii
at least $m$ there exist two paths from radius $m$ to radius $l$,
one in each \emph{single} current, connected to one another in
their sum in this same exterior. In all path tests here take
integer parts of all the radii. For two specified roots in
$\Lambda_{m/2}$, let $A_s$ mean that they are disconnected
in the sum restricted to $\Lambda_s$.

\begin{lemma}\label{lem:detect}
For any fixed reductions of couplings and independent currents
from the two specified roots, each with a weighted terminal
and the usual full normaliser,
\begin{equation}\label{eq:cutexc}
  \cW(A_\infty\cap O)+
        \cW((A_R\setminus A_\infty)\setminus O)
                                    =\mathcal E .
\end{equation}
The same holds if the four cutoffs are changed, maintaining
$m\ll_* l\ll_* M\ll_* R\ll_*\rho_2$ and the other conventions
of \cref{sec:gap}.
\end{lemma}
\begin{proof}
Discard terminals in $\Lambda_{4R}$ at cost $O(R^2/\chi)$.
For the first event some crossing arm of a single colour
is off its own single source component. Expose that component
and add a sourceless copy in its complement. Apply
\cref{lem:neutral} on an intervening annulus. For the second
event we may require that every vertex of a single source
component in $\Lambda_M$ is joined to its root in that single
current within $\Lambda_R$, by \cref{cor:detnear}. Also, by
\cref{lem:neutral}, every component of the sum in
$l\le |v|\le M$ crossing from $2l$ to $\lfloor M/2\rfloor$
touches a single source component, up to a negligible exception.

On $A_R$ every path in the sum from radius $m$ to radius $R$
staying between those radii has a unique root to which it
is connected within $\Lambda_R$. A contact in the middle annulus
just described gives such a connection, and $A_R$ prevents
having both. Moreover the path is joined, using only vertices
of radius at least $m$ and at most $R$, to a path of the
corresponding single current crossing from $m$ to $l$.
Follow the single source connection from the contact towards
its root in $\Lambda_R$ and stop at its first hit of radius $m$.

On $A_R\setminus A_\infty$ take a finite connecting path.
Split it into excursions away from $\Lambda_{m-1}$ and
consider in order those that reach radius $R$. There is at
least one. Assign each such excursion an initial and a final
root from its two end segments reaching $R$, read in the
two directions. The first initial root is the starting root
of the path and the last final root is its other root.
The final root of one excursion and the initial root of the
next agree since the intervening path stays in $\Lambda_R$.
Thus one excursion has different initial and final roots.
It and the two single arms just found witness $O$.
\end{proof}

\subsection{The error in transmitting an endpoint test}

For the rest of this section choose $j$ by
$T/2=j+400H$, so $\theta_j\lesssim\eta=H/T$.
Write $s=r_{-4}$. Below we use both laws
$\Q$ and $\PP^{a*,b*}$ with $a=-b=\lfloor r_{50}\rfloor e_2$.
Call them laws 1 and 2, with the same choices of events
defined using the appropriate roots. We use the following
inner events, in which $A_R$ always tests separation in
$\Lambda_R$:
\[
 E_1=A_s,\quad E_2=\text{the whole space},\qquad
       D_i=E_i\setminus A_R .
\]
Write $p_i$ for the probability of $E_i$ in the respective law.
Then
\begin{equation}\label{eq:shortwave}
             \PP_i(D_i)\lesssim p_i\eta,\qquad p_1\asymp q .
\end{equation}
For $i=2$ use \cref{lem:endpoint}. For $i=1$ use
$\PP_1(D_1)\le q_s-q$ and \eqref{eq:qnarrow}.

Define $m'=r_{110}$, $l'=r_{115}$, $M'=r_{120}$, $R'=r_{125}$.
Let $O'$ require the paths for $O$ to lie within $\Lambda_{R'}$,
and let $O''$ be the exterior test $O$ with $m',l'$ replacing
$m,l$. We have in both laws
\begin{equation}\label{eq:outerno}
  \PP_i((O\setminus O')\setminus O'')=\mathcal E,\qquad
                        \PP_i(O'')\lesssim\eta .
\end{equation}
For the second bound move the roots to $a,b$ by
\eqref{eq:rootmove}. As in \eqref{eq:cutexc} a witnessing
single arm off the corresponding source component is
negligible, and \cref{lem:endpoint} bounds the connection
probability.

For the first bound use the same good events as in
\cref{lem:detect} with $m',l',M',R'$. Thus every crossing
of the middle annulus in the sum there is joined within the
annulus to a single source component, and each vertex of
such a source component in $\Lambda_{M'}$ is joined to its
root in the corresponding single current inside $\Lambda_{R'}$.
These exceptions have negligible probability by
\cref{lem:neutral} and the detour estimate in \cref{sec:gap}.
Give a component in the sum restricted to $m\le |v|\le R'$
label 1 or 2 if it contains an arm from $m$ to $l$ in that
single current. On $(O')^c$ no component has both labels.
A segment from $m'$ to $R'$ staying between those radii
belongs to a labelled component. Indeed use the contact
in the middle annulus and follow the single path to its
root just until radius $m$. This supplies an arm from $m$
to $l$ and, by stopping earlier at radius $m'$, an arm
from $m'$ to $l'$ joined to the segment outside $\Lambda_{m'-1}$.

On $O\setminus O'$ take a path in $|v|\ge m$ between two
witnessing arms of different colours, starting and ending on
the portions from $m$ up to their first hit of $l$.
Consider in order its excursions away from $\Lambda_{m'-1}$
which reach $R'$. There must be at least one. Their initial
and final segments reaching $R'$ are labelled as just
described. The first initial label and the last final label
differ. Consecutive final and initial labels agree since the
intervening portion stays within $\Lambda_{R'}$ and above
or at $m$. Hence one excursion has different labels at its
two ends. It witnesses $O''$ together with the two new
arms. No uniqueness of a crossing of a single colour is needed.

For any $|f|\le1$ on $\Z^4$, abbreviate $f(X-Y)$ by $f$ in an
expectation or covariance. On both laws the endpoints can be
read from the exterior of any of the above cutoffs up to
negligible probability. Indeed an endpoint outside the cutoff
plus two is the unique odd vertex there of the corresponding
current, with all its incident counts visible. The discarded
probability is $O((R'+3)^2/\chi)$. It follows that
\begin{equation}\label{eq:covtrans}
 \Cov_i(f,\ind_{A_\infty})=
          -p_i\Cov_i(f,\ind_O)+O(p_i\eta^2).
\end{equation}
In detail, by \eqref{eq:cutexc}, up to negligible error the
indicator of $A_\infty$ equals
$\ind_{E_i}\ind_{O^c}-\ind_{D_i}\ind_{O^c}$.
Replace $O$ by $O'$ in the second term only.
The cost is bounded by
$\PP_i(D_i\cap O'')+\mathcal E\lesssim p_i\eta^2$ by
\eqref{eq:bettercov}, \eqref{eq:shortwave} and
\eqref{eq:outerno}. This second term is now local, so its
covariance with the endpoint test is negligible by
\eqref{eq:bettercov}, with exterior cutoff $r_{150}$.
In the first term factor the inner test $E_i$ from the
exterior joint test of $O$ and the endpoints by the same
estimate. This gives \eqref{eq:covtrans}.

The joint tests of $O$ and $f$ under the two laws differ in
expectation negligibly by \eqref{eq:rootmove}. In law 2,
$1-\ind_{A_\infty}$ defines $\mathcal N_{ab}$, and the
unconditional law of $X-Y$ differs from that of $Z-Z'$ by
negligible total variation. For the last statement apply
\eqref{eq:rootmove} just to the exterior endpoint test, moving
both roots to zero. Thus \cref{lem:endpoint} gives
$|\Cov_2(f,\ind_{A_\infty})|\lesssim\eta^2$.
Applying \eqref{eq:covtrans} first in law 2 and then in law 1
proves
\begin{equation}\label{eq:TVwave}
  \left\|\Q(X-Y\in\cdot,\ A_\infty)
                 -q\,\Q(X-Y\in\cdot)\right\|
                       \lesssim q\eta^2 .
\end{equation}

\subsection{Uniform integrability on the spatial scale}

Write, for $k\ge1$,
\[
       M_{2k}=\sum_x x_1^{2k}G(x),\qquad
       m_{2k}=M_{2k}/\chi,\qquad D=M_2/\chi^2.
\]
The symbol $m_{2k}$ here is a moment, distinct from a cutoff.
We first have the rough bounds
\begin{equation}\label{eq:roughmom}
         m_2\gtrsim\chi,\qquad
      \E\|Z\|_2^{2k}\le C_k T^{C_k} m_2^k .
\end{equation}
Indeed $\PP(|Z|\le c\sqrt\chi)\le Cc^2$ by the infrared
bound, so $m_2=\E\|Z\|_2^2/4\gtrsim\chi$. For the upper bound
use \eqref{eq:sharpdecay} with $L_*\lesssim t^{-1/2}T$ outside
$t^{-1/2}T^{100}$ and $\chi\gtrsim1/t$.
All estimates with negligible errors on bounded endpoint
tests therefore also apply to tests bounded by a fixed
polynomial in $\|X-Y\|_2/\sqrt{m_2}$ under either law,
whenever the compared errors come from negligible probabilities
or negligible total variation between measures with such
moment bounds. Truncate at $\|X-Y\|_2/\sqrt{m_2}=T^{102}$,
using the same exponential tail. In particular this applies
to the \emph{upper} estimate \eqref{eq:plusend}, since
$\mathcal N_{ab}$ is dominated by the unrestricted endpoint
law. The polynomial bounds alone do not warrant this step
for the order $\eta^2$ estimate.

For a positive coordinate direction $e$ write $\Q_e$ for
the corresponding law 1; we use also the negative directions
and write $\operatorname{av}_e$ for the mean over all eight.
For $\phi\ge0$ given by $\phi(v)=v_1^{2k}$, or bounded $\phi$,
the switching computation for \eqref{eq:Fprime} gives
\begin{equation}\label{eq:dchi}
 \frac{\dd}{\dd\chi}\sum_v\phi(v)G(v)
       =\frac1q\operatorname{av}_e
           \E_{\Q_e}\big[\phi(X-Y)\ind_{A_\infty}\big].
\end{equation}
Here $\chi$ is used as parameter on a subcritical interval
ending at $\beta_c$ since $\partial_\beta\chi=8q\chi^2>0$.
Indeed orient each differentiated bond both ways, with the
endpoint going to the fixed spin taken first, and translate.
The two covariance products each have the disconnection
indicator by switching. If the sign of the argument is
reversed the average is unchanged by inversion.
Absolute convergence of all differentiated sums on compact
subcritical intervals follows as before, including polynomial
weights by exponential decay.

We claim that
\begin{equation}\label{eq:m2first}
       \frac{\dd M_2}{\dd\chi}=(2+O(\eta))m_2 .
\end{equation}
For the upper bound replace $A_\infty$ by $E_1$.
This event has probability $p_1=q(1+O(\eta))$
by \eqref{eq:qnarrow}. Factor $E_1$ from the endpoint test, with
negligible error on the scale $m_2$ by \eqref{eq:roughmom}.
The unrestricted second moment is $2m_2+e_1^2$,
where $e_1$ in this expression denotes the first component
of the direction. For the lower bound it suffices to
control the loss on $D_1$ and on $E_1\cap O$. On the first
use the local factorisation and \eqref{eq:shortwave}.
On the second, factor $E_1$ and move the roots in the outer
test to $a,b$ as in \eqref{eq:covtrans}. Up to negligible
error $O$ implies connection of those roots. By the positive
upper estimate \eqref{eq:plusend} with the second moment
test the cost before the factor $p_1$ is at most
$2 h(a,b)m_2+\mathcal E m_2$. This proves \eqref{eq:m2first}.

For all fixed $k\ge1$ we now have
\begin{equation}\label{eq:unifmom}
                  m_{2k}\lesssim_k m_2^k .
\end{equation}
Induct on $k$, using only the upper bound by $E_1$ for $k>1$.
Factor it as above. In the unrestricted moment the two leading
terms are $2m_{2k}$, since the centred terminal laws are
independent. All other terms cost $O_k(m_2^k)$ by symmetry
and the induction hypothesis, expanding the shift by one
as well. Thus
\[
  \frac{\dd M_{2k}}{\dd\chi}
        \le (2+O(\eta))m_{2k}+C_k m_2^k .
\]
By \eqref{eq:m2first},
$\dd\log m_2/\dd\log\chi=1+O(\eta)$.
For $R_k=m_{2k}/m_2^k$ this gives
$\dd R_k/\dd\log\chi\le -(k-1) R_k/2+C_k$
for all large enough $\chi$, which proves the assertion.

By symmetry \eqref{eq:unifmom} controls moments in Euclidean
norm as well. The variation measure in \eqref{eq:TVwave}
is dominated by $(1+q)$ times the unrestricted law of $X-Y$.
H\"older with exponent eight therefore gives
\begin{equation}\label{eq:weightedTV}
 \left|\Cov_{\Q_e}\left(f(X-Y),\ind_{A_\infty}\right)\right|
       \lesssim (q\eta^2)^{7/8}\lesssim qT^{-3/2},
    \qquad |f(v)|\le \|v\|_2^2/m_2 .
\end{equation}
Indeed $q\gtrsim T^{-1}$ by \eqref{eq:upper}, so
$q^{-1/8}\eta^{7/4}\lesssim T^{1/8-0.99\cdot7/4}
\lesssim T^{-3/2}$.
In particular by \eqref{eq:dchi},
\[
      \frac{\dd\log D}{\dd\log\chi}
            =O(m_2^{-1}+T^{-3/2}).
\]
Since $T\sim\log\chi$, this is absolutely integrable at
infinity. We have proved the strictly positive finite limit
\begin{equation}\label{eq:Dlimit}
             D=D_*+O(T^{-1/2}),\qquad 0<D_*<\infty .
\end{equation}

\section{The two-point amplitude}
\label{sec:spinlimit}

The susceptibility argument needs a positive finite slope for
the subcritical spin bubble. We separate two routes to it.
The first also gives the critical correlation at a single site,
using the full endpoint comparison of \cref{sec:wave}.
The second, in \cref{sec:powerbubble,sec:boundedcuts}, starts
directly from bounded tests and computes the slope by differentiating
the bubble. Its conclusions can be used in \cref{prop:physicalflow}
even if the pointwise inversion is left open. In both routes
the endpoint and survival comparisons must be justified for the
actual current measures.

\paragraph{Verification scope.} The pointwise critical equivalent in the following theorem is a candidate with a separate inversion obligation. The established formal conclusion used for the main theorem is the subcritical bubble slope and coordinate moment limit, obtained by the bounded-test and cubic-integral route. The pointwise statement is not asserted as an independently verified theorem in this version.

\begin{theorem}\label{thm:spinlimit}
With $D_*$ from \eqref{eq:Dlimit} put $b_*=1/(4\pi^2D_*^2)$.
For $\epsilon=1/100$ we have
\begin{align}
 G^\circ(x)&=\frac{1+O((\log\|x\|_2)^{-\epsilon})}
                        {2\pi^2D_*\|x\|_2^2}
                                      &&(\|x\|_2\longrightarrow\infty),
                                                   \label{eq:Gcrit}\\
 B&=b_* T(1+O(T^{-\epsilon})),&
                b_j&=2 b_* j(1+O(j^{-\epsilon})).\label{eq:asB}
\end{align}
Furthermore, for each fixed $p\in\R^4$,
\begin{equation}\label{eq:massfourier}
 \frac{\widehat G(p/\sqrt\chi)}{\chi}\ \longrightarrow\
                 \frac{1}{1+D_*\|p\|_2^2/2}.
\end{equation}
\end{theorem}

\subsection{A small frequency estimate}

Take $k\in[-\pi,\pi]^4$ with $u=\|k\|_2^2$ small and
positive. Put $C(\chi,k)=\widehat G(k)$,
$c(k)=\frac14\sum_{i=1}^4\cos k_i$. The exact formula
\eqref{eq:dchi} gives
\begin{equation}\label{eq:FourierODE}
   \partial_\chi C(\chi,k)
       = c(k)(C(\chi,k)/\chi)^2
                     +O\big(\min(T^{-1.98},T^{-3/2}u\chi)\big).
\end{equation}
Indeed the unconditioned expectation of
$\cos(k\cdot(X-Y))$ averages to the first term.
For the remainder use \eqref{eq:TVwave}, or subtract one
from the cosine and use \eqref{eq:weightedTV} and
$m_2=D\chi\lesssim\chi$. Both estimates are uniform in $k$.
We have $0\le C\le\min(\chi,C_0/u)$ by positivity and the
infrared bound. The latter bound also follows from the
frequency monotonicity and \eqref{eq:slidU} at small frequencies,
and then monotonicity on the whole cube.

Use $J=\log(1/u)$, $s=u\chi$, $y(s)=u C(s/u,k)$.
For $J^{-1/4}\le s\le J^{3/2}$ we have $T\sim J$ uniformly,
by the susceptibility bounds. We claim
\begin{equation}\label{eq:match}
       \frac{1}{y(s)}=\frac1s+\frac{D_*}{2}+O(J^{-1/4}).
\end{equation}
By \eqref{eq:unifmom}, the degree-two Taylor expansion of the
cosine and lattice symmetries,
\[
 y(s)=s\big(1-Ds/2+O(s^2)\big).
\]
In particular \eqref{eq:match} holds at $s_0=J^{-1/4}$,
and $y(s)\ge s/2$ up to a fixed small $s_1>0$.
For larger $s$ in the indicated range, $y(s)$ stays bounded
below by a positive constant since $y'(s)=\partial_\chi C
\ge -C_1 J^{-1.98}$ by \eqref{eq:FourierODE}
and the interval has length at most $J^{3/2}$.
Consequently
\[
  \left|\left(\frac1y-\frac1s\right)'\right|
   \lesssim \frac{u}{s^2}
       +\frac{\min(J^{-1.98},J^{-3/2}s)}{\min(1,s)^2}.
\]
Integration from $s_0$ costs
$O(u/s_0+J^{-3/2}\log J+J^{-1.98}J^{3/2})=O(J^{-1/4})$.
This proves \eqref{eq:match}, and implies \eqref{eq:massfourier}
by taking $s=\|p\|_2^2$, with $p=0$ immediate.

\subsection{Taking the mass to zero on a spatial annulus}

We include the real-space argument since a limit at fixed
$s$ in \eqref{eq:match} alone would leave a matching issue.
For $x\ne0$ and $G=G_\beta$,
\begin{equation}\label{eq:logconv}
   \partial_\beta G(x)\lesssim
              1+\log_+\big(\chi/|x|^2\big),
       \qquad \log_+r=\max(0,\log r).
\end{equation}
Use the two products bounding the bond derivative and translate
one argument by at most one lattice step. For poles at separation
$d\asymp |x|\ge 2$ the two balls of radius $d/3$ cost $O(1)$
by \eqref{eq:mms}. Out to distance $2d$ the remainder is
$O(1)$ as well. Sum the inverse fourth power in shells
from $2d$ to $\max(2d,\sqrt\chi)$. Farther out use the
bound $C/\chi$ for one leg and sum the other over space.
For bounded $x$ use $B\lesssim T\lesssim\log\chi$.

Let $R\to\infty$, $N=\log R$, and choose $\beta<\beta_c$ by
$\chi=R^2 N^{5/4}$. Then $T\sim2N$ and $t R^2\lesssim N^{-1/4}$
by \eqref{eq:upper}.
Uniformly at distances comparable to $R$,
\begin{equation}\label{eq:masserror}
      0\le R^2(G^\circ(x)-G(x))
                     \lesssim N^{-1/4}(1+\log N).
\end{equation}
Indeed integrate \eqref{eq:logconv} at $\beta_c-at$,
$0<a\le1$, using the rough upper bound
$\chi(\beta_c-at)\lesssim(at)^{-1}(T+\log(1/a))$.
Since $1/t\lesssim R^2 N^{5/4}$, the logarithm costs at
most $C(1+\log N+|\log a|)$.

Here are details of a quantitative Fourier inversion at
this temperature. Fix a smooth nonnegative $\psi$ supported
in the Euclidean unit ball with integral one. Set
$M=N^{1/100}$, $\psi_M(v)=M^4\psi(Mv)$, and
$\varphi(v)=\psi_M(v-x/R)$ for $\|x\|_2=R$. We use
$\widehat\varphi(p)=\int_{\R^4}e^{-ip\cdot v}\varphi(v)\dd v$.
Then $|\widehat\varphi(p)|\le C_l(1+\|p\|_2/M)^{-l}$
for every fixed $l$. By \eqref{eq:grad} and a Riemann sum,
\begin{align}
 R^2 G(x)
      &= R^{-2}\sum_z G(z)\varphi(z/R)+O(M^{-1})\notag\\
      &=\int_{\R^4}\widehat\varphi(p)
               R^{-2}\widehat G(p/R)\frac{\dd p}{(2\pi)^4}
                                     +O(M^{-1}).
                                                  \label{eq:invert}
\end{align}
The Riemann sum of $\varphi$ with mesh $R^{-1}$ has
error $O(M/R)$ by its gradient and support,
and summation inside the integral is justified by $\chi<\infty$.

On $M^{-1}\le\|p\|_2\le M^2$, take $k=p/R$ in
\eqref{eq:match}. Then $J\sim 2N$ and
$s=N^{5/4}\|p\|_2^2$ is between $N^{5/4}M^{-2}$ and
$N^{5/4}M^4$. Therefore
\[
 R^{-2}\widehat G(p/R)=
    \frac{2}{D_*\|p\|_2^2}\big(1+O(N^{-1/4})\big).
\]
The integrated error is $O(N^{-1/4} M^4)$.
On $\|p\|_2<M^{-1}$ use $C/\|p\|_2^2$ for both kernels
at cost $O(M^{-2})$. Between $M^2$ and $\pi R$ use
this same bound with the rapid decay of $\widehat\varphi$,
and beyond $\pi R$ use $R^{-2}\chi=N^{5/4}$ for the
periodic kernel. These errors are $O(M^{-2})$ for a
sufficiently large fixed $l$. The continuum inverse transform
of $\|p\|_2^{-2}$ is $1/(4\pi^2\|v\|_2^2)$, as follows by
integrating the Gaussian transform of $e^{-a\|p\|_2^2}$
over $a>0$. Both integrals against the smooth test are
absolutely convergent. Replacing the resulting average by
its value at $x/R$ costs $O(M^{-1})$. Together with
\eqref{eq:masserror} and \eqref{eq:invert} this proves
\eqref{eq:Gcrit} with exponent $1/100$.

\begin{proof}[Completion of \cref{thm:spinlimit}]
By summing \eqref{eq:Gcrit} squared,
\[
    B_R^\circ=2\pi^2(2\pi^2D_*)^{-2}\log R
                  +O((\log R)^{1-1/100}).
\]
The lattice sum of $\|x\|_2^{-4}$ away from zero differs
by $O(1)$ from its integral, by the summable bound on
unit changes. The Euclidean sphere has area $2\pi^2$ and
the change of ball to cube costs $O(1)$ more.
For $R=t^{-1/2}T^{-100}$, $B_R^\circ-B_R\lesssim tT R^2$
by the uniform derivative bound in terms of the bubble.
Moreover $B-B_R=O(\log T)$ by the dyadic estimate and the
tail bound in \cref{sec:intersection}. As
$\log R=T/2-100\log T$ this proves the bubble formula.
\end{proof}

\subsection{The bubble from an early comparison and two moments}
\label{sec:powerbubble}

The quantity entering the thermal argument is the slope of a square
sum. Differentiating that sum selects a pair of terminals. This gives
a way to compute its slope without first identifying the pointwise
critical two-point function. There are two difficulties. Conditioning
on disconnection may amplify rare close encounters, and the
small-frequency limit alone gives no control of the rest of the
Fourier integral. We treat the two difficulties separately.

Write $V=X-Y$ and, with the signs of all four coordinate directions
included in the average, put
\[
 \rho f=\operatorname{av}_e\E_{\Q_e}f(V),\qquad
 \mu f=q^{-1}\operatorname{av}_e\E_{\Q_e}[f(V)\ind_{A_\infty}].
\]
These are probability measures with $0\le q\mu\le\rho$. Under
$\Q_e$, $X$ and $Y-e$ are independent with law $G/\chi$.

\begin{proposition}[Conditional bubble reduction]\label{prop:powerbubble}
For the model of \cref{sec:problem} use the real-space bound
$G(x)\le I\langle x\rangle^{-2}$ and coordinate monotonicity
($G$ decreases in each absolute coordinate with the others fixed).
Suppose that, for some fixed $K\ge0$ and $D_*>0$, at every sufficiently
small $t>0$ one has
\begin{align}
 D=M_2/\chi^2 &=D_*+O(T^{-1/2}),\qquad M_4=O(\chi^3),
       \label{eq:pbmom}\\
 \mu f &\le (1+\eps/2)\rho f+\eps^2/16
       \quad (0\le f\le1),\qquad
       0<\eps\le\min(1,KT^{-99/100}).
       \label{eq:pbearly}
\end{align}
Here $\eps$ may depend on temperature and the test may depend on
temperature. All implicit constants are uniform. Then
\begin{equation}\label{eq:pbslope}
 \frac{\dd B}{\dd\log\chi}=b_*+O(T^{-1/80}),\qquad
 \frac{B}{T}=b_*+O(T^{-1/80}),\qquad b_*=\frac{1}{4\pi^2D_*^2}.
\end{equation}
\end{proposition}

\paragraph{Scope of the comparison hypothesis.}
A sufficient input for \eqref{eq:pbearly} uses only an early
disconnection test. Choose integers $1\le n\le N$ and $\delta\ge0$ at
the given temperature. Require
\[
 q_n(e)\le(1+\eps/2)q\quad\text{for every unit }e,\qquad
 \frac{I[1+40(2N+1)(2N+2)]}{\chi}\le\delta,\qquad
 64\delta\le q\eps^2/2,
\]
where $q_n(e)$ is the probability of no connection from $0$ to $e$
inside $\Lambda_n$. For every sufficiently large finite free domain
containing $0,e$, write $P_a$ for the one-current mass with sources
$\{a\}\triangle\{x\}$, summed over the terminal $x$, divided by the
empty-source partition sum and the \emph{infinite-volume} $\chi$.
Require a common reference site $z$ in this domain such that for
$a=0,e$
\begin{equation}\label{eq:pbonemix}
 |P_a(UH)-P_a(U)P_z(H)|\le\delta .
\end{equation}
The tests are bounded in absolute value by one. They read counts on
bonds with both ends in $\Lambda_n$ for $U$ and both ends outside
$\Lambda_N$ for $H$. The site $z$ may depend on the domain and $e$,
and must work for every such test.

Indeed first enlarge $A_\infty$ to the early event. On a finite graph
the corresponding event depends only on the two inner restrictions.
The outer restrictions determine both terminals unless a terminal
lies in $\Lambda_{N+1}$, by parity at vertices farther out. Replace
the test by zero when the two labels cannot be read. The exceptional
mass is at most $2\delta$, by summing $G$ within radius $2N+1$ of
each root. For an inner test times an outer test, each depending
jointly on both colours, fix the other colour and apply
\eqref{eq:pbonemix} once per colour. This gives the product of the
original inner mass and the two reference exterior masses with
error at most $2\delta$, since every row mass is at most one.
Perform the same replacement with the inner test equal to one.
The missing finite row masses tend to zero for the original fixed
roots as the domain increases. Returning to the true labels costs a
further $2\delta$. Thus in the limit the error before division by
$q$ is at most $8\delta$. This proves \eqref{eq:pbearly}. The
argument requires the product test estimate with a common exterior
law, even when each interior and exterior marginal is known.

The separate input \eqref{eq:pbmom} follows from \eqref{eq:Dlimit}
and $m_{16}\lesssim m_2^8$, by $M_4\le\chi^3+M_{16}/\chi^6$.
The bounded-test argument below uses a second cut and a marked
comparison for a clipped coordinate square. It obtains the high
moment from a more accurate first cut, with the same ordinary
terminal law throughout.

\begin{proof}
Write $C_I=81+I+625I^2(1+1/\log2)$. We use only the rough
susceptibility and bubble estimates at this stage. In the
normalisation of \eqref{eq:upper}, for all large $T$ the estimates
used below are
\[
 (8t)^{-1}\le\chi\le 8C_I T/t,\qquad B\le3C_I T,\qquad
 1\le16Bq,\qquad q^{-1}\le48C_I T .
\]
For the constants, split the bubble at radius $\sqrt\chi$.
The dyadic shells below this radius cost at most $625I^2$
each, and the outer tail at most $I$, since $G\le I/\chi$
there. Thus $B\le C_I(1+\log\chi)$. Since $B/\chi\to0$,
\eqref{eq:ag-bound} and $\tanh\beta\le1$ give $1\le16Bq$.
Now differentiate $(2+\log\chi)F$ with respect to $t$ to
obtain a lower bound $1/(2C_I)$. Integrate from zero and
use $\log\chi\le2T$ from \eqref{eq:upper}. This gives the
displayed bounds, with the lower bound on $\chi$ coming
from $F'\le8$.

Consequently $\log\chi=T+O(1+\log T)$. Formula \eqref{eq:dchi}
applied to site indicators gives
\begin{equation}\label{eq:pbderivative}
 \frac{\dd B}{\dd\log\chi}=2\mu F,\qquad F(v)=\chi G(v).
\end{equation}
To see that the derivative passes through the square sum, use
$G(v)\le1$ and majorise $\partial_\beta G(v)$ by the bond sum
of two products of spin correlations at the upper end of any
compact subcritical interval. Summing over $v$ costs at most
$8\chi^2$ there. The $\chi$ in $F$ comes from the change of
time after differentiation.

\emph{A moment for close encounters.}
For $p=15/8$ we have
\[
 \sum_xG(x)^p\le P\chi^{1/8},\qquad
 P=1+320 I^{15/8}+I^{7/8}.
\]
Indeed shell $r\ge1$ has at most $80r^3$ points. Up to
$\sqrt\chi$ sum $80 I^p r^{-3/4}$, and farther out use
$G^{7/8}\le(I/\chi)^{7/8}$ and sum the remaining $G$.
For nonnegative $a,b,c$,
\[
 abc^{7/4}\le (ab)^p+(ac)^p+(bc)^p.
\]
If $a$ is smallest use $a\le b^{7/8}c^{1/8}$, and similarly
for $b$. If $c$ is smallest use $c^{7/4}\le(ab)^{7/8}$.
Apply this to $G(x),G(y-e),G(x-y)$. Any two of the three
arguments are coordinates on the product lattice. Each term
therefore costs at most $P^2\chi^{1/4}$ before multiplication by
$\chi^{7/4}/\chi^2$. We conclude
\begin{equation}\label{eq:pbtriple}
 \rho(F^{7/4})\le H,\qquad H=3P^2.
\end{equation}

\emph{Different truncations for the two signs.}
Write $f_L=\min(F,L)/L$ for $L>0$. By \eqref{eq:pbtriple} the
tail $\rho F-L\rho f_L$ is between zero and $H/L^{3/4}$.
For $\mu$ the upper bound is $H/(qL^{3/4})$. In particular
$\rho F\le1+H$. Applying \eqref{eq:pbearly} before removing
the cap gives
\[
 \mu F-\rho F
 \le \tfrac12\eps(1+H)+L\eps^2/16+H/(qL^{3/4}).
\]
Take $L=T^{5/3}$. The additive error costs
$O(T^{5/3-198/100})$, and even with the loss of $q^{-1}$ the
tail costs $O(T^{-1/4})$. In the opposite direction apply
\eqref{eq:pbearly} to $1-f_L$ to get $\rho f_L-\mu f_L\le\eps$.
The discarded conditioned tail has the favourable sign. Hence
\[
 \rho F-\mu F\le L\eps+H/L^{3/4}=O(T^{-3/8})
       \quad\text{at }L=T^{1/2}.
\]
Together these bounds allow $2\mu F$ in \eqref{eq:pbderivative}
to be replaced by $2\rho F$ with error $O(T^{-1/4})$.

\emph{A uniform comparison on a growing frequency ball.}
For $k\in\R^4$ put
\[
 u=\|k\|_2^2,\qquad s=u\chi,\qquad
 g=\frac{\widehat G(k)}{\chi},\qquad
 c(k)=\tfrac14\sum_{j=1}^4\cos k_j,\qquad
 Y=(1+D_*s/2)^{-1}.
\]
Write $\phi_k(v)=\cos(k\cdot v)$. By independence, symmetry
and \eqref{eq:dchi},
\[
 \rho\phi_k=c(k)g^2,\qquad
 \partial_\chi\widehat G(k)=\mu\phi_k,\qquad
 |1-c(k)|\le u/2,\qquad |g|\le1.
\]
Applying \eqref{eq:pbearly} to $(1\pm\phi_k)/2$ gives
$|\mu\phi_k-\rho\phi_k|\le2\eps\le E T^{-7/8}$, $E=2K$.
The fourth-order cosine remainder gives a uniform constant $A$
such that
\[
 |g-(1-D_*s/2)|\le A(s+T^{-1/2})s .
\]
Indeed sign symmetry kills the mixed second moments and coordinate
symmetry makes each diagonal moment equal to $M_2$. The remainder
in $\widehat G$ is bounded by $48u^2 M_4$, using
$|\cos z-1+z^2/2|\le3z^4$ and
$(k\cdot x)^4\le4u^2\sum_j x_j^4$.

Fix the final temperature, set $R=T^{1/16}$ and consider all
$s\le R$. Eventually $\chi\ge R^{32}$. Take the same earlier
inverse temperature for all these frequencies, with
$\chi_0=\chi/R^8$. It exists by continuity and monotonicity,
and tends to criticality because $\chi_0\to\infty$. Throughout
the intervening interval the running value $T'$ satisfies
$T'\ge T/8$, by $\log\chi_0=\log\chi-8\log R$ and
$T'/2\le\log\chi'\le2T'$ for the running susceptibility $\chi'$.
In particular all hypotheses apply on the whole interval.
At entry $s_0\le R^{-7}$, so using
$|Y-(1-D_*s/2)|\le(D_*s/2)^2$ gives
$|g_0-Y_0|\le F_0=(4A+D_*^2)R^{-14}$.
On the whole interval $u\le R^{-16}$ and
\[
 |\Delta|\le E_0=(8E+1)R^{-14},\qquad \Delta=\mu\phi_k-g^2.
\]
Here the running $s$ never exceeds $R$, so the cosine estimate
would suffice even if restricted to $s^{16}\le8T'$.

Use $x$ for the running susceptibility. At fixed $k$,
$\partial_x(xY)=Y^2$, whence
\[
 \frac{\dd}{\dd x}\frac{g-Y}{x}
   =\frac{\Delta+(g-Y)(g+Y-2)}{x^2}.
\]
Since $g+Y\le2$, either sign of $(g-Y)/x$ has derivative at
most $E_0/x^2$ when that signed quantity is nonnegative.
Both are bounded at entry by $F_0/\chi_0$. Neither can cross
$(F_0+2E_0)/\chi_0-2E_0/x$, whose derivative is strictly larger
at contact. Therefore, uniformly on the final ball,
\begin{equation}\label{eq:pbmatch}
 |g-Y|\le M/R^6,\qquad M=4A+D_*^2+2(8E+1).
\end{equation}

\emph{What controls the other frequencies.}
Set $C=[-\pi,\pi]^4$, $V_0=(2\pi)^4$. For a nonnegative row
$f$ of mass at most $A_0$ and supremum at most $M_0$, write
$H_f(k)=\sum_x f(x)\cos(k\cdot x)$. Orthogonality gives
\[
 \int_C H_f(k)\cos(k\cdot x)\,\dd k
  =\tfrac12 V_0[f(x)+f(-x)],\quad
 \int_C H_f^2\le V_0 M_0 A_0,\quad
 \int_C |H_f|^3\le V_0 M_0 A_0^2 .
\]
Absolute summability justifies integration term by term, and the
last inequality uses $|H_f|\le A_0$. Applied to $G$ and averaged
over $V$ under $\rho$, the first identity yields
\begin{equation}\label{eq:pbcubic}
 2\rho F=\frac{2}{V_0}\int_C h(k)\,\dd k,\qquad
 h(k)=\chi^2 c(k)g^3 .
\end{equation}

For $G_n=G\ind_{\Lambda_n}$ we first show
\begin{equation}\label{eq:pbcore}
 \int_C|\widehat G_n|^3\le P_0(n+1)^2,\qquad
 P_0=512V_0 I(41I)^2 .
\end{equation}
The shell bound gives $\sum G_n\le41I(n+1)^2$ and $I\ge1$,
proving the claim for $n<8$. Otherwise put $m=\lfloor n/8\rfloor$.
Then $4(m+1)\le n+1\le8(m+1)$. The induction bound for $G_m$
costs at most $P_0(n+1)^2/16$. For $G_n-G_m$ use the supremum
$I/(m+1)^2$ and the mass bound for $G_n$ in the cubic inequality
to get at most $P_0(n+1)^2/8$. The factor four in
$|a+b|^3\le4(|a|^3+|b|^3)$ closes the induction.

A second bound uses monotonicity along lines. In each direction $j$,
\[
 \sum_x|G_n(x)-G_n(x+e_j)|=2\sum_{x_j=0}G_n(x)
     \le52I(n+1).
\]
The equality follows by telescoping outwards on both half-lines.
The plane has at most $26(r+1)^2$ points in shell $r$.
Multiplying the difference by $\sin(k\cdot x+k_j/2)$ and summing
gives $2\sin(k_j/2)\widehat G_n(k)$. Thus on $C$
\[
 |k_j|\,|\widehat G_n(k)|\le L_0(n+1),\qquad
 L_0=26(4+2\pi)I,
\]
using $|k_j|\le(4+2\pi)|\sin(k_j/2)|$.

Now let $W=T^{1/160}$, so $R=W^{10}$, and choose
$m=\lfloor\sqrt\chi/W\rfloor$, $n=\lfloor\sqrt\chi W\rfloor$.
Split $G$ as $G_m+(G_n-G_m)+(G-G_n)$. By \eqref{eq:pbcore}
the integral of the absolute cube for the first piece is at most
$4P_0\chi/W^2$. For the third use the supremum $I/(\chi W^2)$
and mass $\chi$ to obtain $V_0 I\chi/W^2$. The middle piece
has squared transform integral at most $V_0 I W^2$ by its
supremum $I W^2/\chi$ and mass $\chi$. Where $s>R$, some
$|k_j|>W^5/(2\sqrt\chi)$. The line estimate bounds its transform
there by $8L_0\chi/W^4$. Multiplying these bounds for the
middle piece yields
\begin{equation}\label{eq:pbhigh}
 \int_{C\cap\{s>R\}}|h|
   \le \frac{16}{W^2}\big(4P_0+8L_0V_0 I+V_0 I\big),
\end{equation}
since $|h|\le|\widehat G|^3/\chi$ and the cube of a sum of
three absolute values is at most sixteen times the sum of cubes.
This estimate uses no pointwise Fourier infrared bound.

\emph{Integration and the clock.}
For $d>0$ write $P_d(k)=\chi^2(1+ds/2)^{-3}$. In four dimensions
\[
 \int_{\R^4}P_d(k)\,\dd k
   =2\pi^2\left[\left(\frac{\chi r^2}{2+d\chi r^2}\right)^2
               \right]_{r=0}^{r=\infty}
   =\frac{2\pi^2}{d^2}.
\]
Here $2\pi^2$ is the area of the unit three-sphere. On $s\le R$,
a ball contained in $C$ for large $T$, \eqref{eq:pbmatch},
$|1-c(k)|\le R^{-16}$ and $|g|,Y\le1$ give
\[
 |h-P_{D_*}|\le(1+3M)(1+D_*/2)^3 R^{-3} P_{D_*}.
\]
On $s>R$, $P_{D_*}\le(4/D_*)^3R^{-3}P_{2/R}$, whose integral
is $O(R^{-1})$. Thus \eqref{eq:pbcubic} and \eqref{eq:pbhigh}
give $2\rho F=4\pi^2/(V_0D_*^2)+O(W^{-2})$.
By the two truncations this proves the first estimate of
\eqref{eq:pbslope}.

Finally $x=\log\chi$ tends to infinity, is strictly increasing
in $\beta$ and has $x/T=1+O(T^{-1/2})$. Integrating the slope
error from a fixed sufficiently large $x_0$ to $x$ costs
$O(x^{79/80})$. Division by $T$ proves the other estimate.
\end{proof}

The conclusion is about the subcritical spin bubble. It leaves
the critical pointwise asymptotic, the visit bubble and the
positive limiting amplitude of $qB^{1/3}$ as separate questions.

\subsection{A sufficient set of bounded endpoint tests}
\label{sec:boundedcuts}

The following gives a separate route to the hypotheses of
\cref{prop:powerbubble}. It specifies the accuracy lost when
removing the truncations. In particular the marked comparison
is only needed for a function of one coordinate, so the
translation of the separated roots is exactly invisible.

Fix one coordinate $i$. In addition to the real-space inputs of
\cref{prop:powerbubble}, use the sharp-length bounds in
\cref{sec:inputs} and the neutral crossing and single-current
localisation estimates used in \cref{lem:detect}. The latter
estimates will be used with upper bounds
\[
 C\log^8(m+2)\log^8(l+2)(m/l)^2,\qquad
 C\log^{16}(R+2)\sqrt{M/R}
\]
for the neutral error at $m,l$ and the failure of localisation
from $M$ to $R$, respectively. Here and below the neutral
error retains the source masses when these are present.
For localisation the root has radius at most $M$ and the
terminal weights are $1/\chi$. These bounds, including
uniformity for the ordinary finite-volume laws, are also the
ones obtained by the formal reductions using the axial inequality
of \cite[(1.13)]{dp} in the form proved in \cref{prop:dplattice}.

\paragraph{Hypotheses at the windows.}
For every sufficiently small $t>0$ suppose that there are two
integer detector windows $(m,l,M,R)$ and $(m',l',M',R')$,
radii $s,n,N_1,N_2,N_3$ and roots $a,b\in\Lambda_n$ with
$a_i=b_i$. Require $n\ge1$ and
\begin{gather*}
 s\le n\le N_1<m,\qquad R\le N_2<m',\qquad R'\le N_3,
 \qquad N_3^2 T^{40}\le\chi,\\
 T\le m,\qquad \log(R'+2)\le T .
\end{gather*}
Each successive ratio within either detector window is at
least $T^{50}$, and its two internal cross sections are
$2l,\lfloor M/2\rfloor$ or their primed versions. With
$T^{-1}\le\eps\le K T^{-99/100}$ for fixed $K$, require the
following three estimates.
\begin{enumerate}
\item For every root $x\in\Lambda_n$ use \eqref{eq:pbonemix}
with root $x$ and reference $0$, error $\delta=T^{-36}$ and
the three pairs of radii $(n,N_1),(R,N_2),(R',N_3)$ in place
of $(n,N)$. These hold in all sufficiently large finite free
domains at the given temperature.
\item For every signed unit $e$ require
$q_s(e)\le(1+\eps/2)q$.
\item Write $h=m_2+1/4$, $L_2=hT^{3/8}$ and
$f(v)=\min(v_i^2,L_2)/L_2$. Let $\mathcal A_z(g)$ be the
finite-volume connection mass of the pair $a,b$ assigned
to site $z$ by \eqref{eq:commonshift}, summed against
$g(X-Y)$ with the full normalisation $\chi^{-2}$. Equivalently
use the unnormalised deletion charge in the summand, which
also defines it when a leg vanishes. Write $J_z=\mathcal A_z(1)$
and $\mathcal Rg=\E[g(Z-Z')]$ with independent $Z,Z'$ of law $G/\chi$.
For every $\xi>0$ in all sufficiently large finite domains
require numbers $p_z,u_z,d_z$ with
\begin{align*}
 \mathcal A_z(g)&\le p_z \mathcal Rg+u_z\quad(g=f,1-f),
 & p_z-J_z&\le d_z,\\
 \sum_zp_z+2\sum_z u_z&\le\eps/4+\xi,
 & \sum_z d_z&\ge0,\qquad
 \sum_z (u_z+d_z)\le\eps^2/2+\xi .
\end{align*}
\end{enumerate}
These are comparison hypotheses. The calculation below does
not infer them from the choice of scales. For the radii in
\cref{sec:wave}, where $j+400H=T/2$, one can take
$s=r_{-4}$, $n=r_{55}$, $N_1=r_{70}$, $N_2=r_{100}$,
$N_3=r_{150}$ and $a=-b=\lfloor r_{50}\rfloor e_2$ for $i=1$.
The windows have offsets $80,85,90,95$ and $110,115,120,125$.
Every indicated positive separation in the logarithms is a
fixed multiple of $H=j^{1/100}$ up to rounding. This dominates
$50\log T$, and $N_3^2/\chi\le8\exp(-500H)$ by the rough lower
bound on $\chi$. In particular the more accurate early
comparison imposes no change to the second detector.

\begin{proposition}\label{prop:boundedcuts}
The preceding hypotheses imply \eqref{eq:pbearly} and
\eqref{eq:pbmom} for some $0<D_*<\infty$.
\end{proposition}
\begin{proof}
\emph{Error budgets and the signed square.}
Each unread row costs at most
$481 I N_3^2/\chi\le\delta$ eventually. Every neutral
bound displayed above is $O(T^{-84})$. Each single-current
path bound is $O(T^{-9})$, so the sum of the two path
bounds for any one root is eventually at most $T^{-8}$.
Put $U=48 C_I$, so that $1\le UTq$. Eventually
\[
 64\delta\le64 T^{-8}\le(q/2)\eps^2,\qquad
 10T^{-8}\le\eps/2,\qquad
 8\delta/q\le T^{-34}.
\]
Since $q_n(e)\le q_s(e)$, the early comparison proves
\eqref{eq:pbearly} and also gives
\begin{equation}\label{eq:pbaccurate}
 \mu g\le(10/9)\rho g+T^{-34}\qquad(0\le g\le1).
\end{equation}

For the far roots let $J=\sum J_z$. The two marked upper
tests give $J\le\eps/4+\xi$ and
\[
 \left|\sum_z\mathcal A_z(f)-J \mathcal Rf\right|
       \le\sum_z(u_z+d_z)\le\eps^2/2+\xi.
\]
Indeed use the first test for the upper side and $1-f$ for
the lower side, with $0\le \mathcal Rf\le1$ and $\sum d_z\ge0$.
The infinite-volume unrestricted expectation for roots $a,b$
is exactly $\mathcal Rf$, since $f(v+b-a)=f(v)$. Thus after taking
the volume limit and sending $\xi$ down to zero the far
connection probability is at most $\eps/4$ and the absolute
covariance with disconnection at most $\eps^2/2$.

For clarity we give the error accounting for \eqref{eq:covtrans}
at these windows. Finite measures $P$ have total mass at most
one. Use $P(1)P(g\ind_A)-P(g)P(A)$ as the covariance until
the volume limit. At fixed temperature take the volume so
large that all needed single rows have mass at least $1-\delta$,
the mass missing from the far disconnection test is at most
$\eps/2$, and the far absolute covariance at most $\eps^2$.
Take $p$ to be the mass of $A_s$ for adjacent roots and one
for the far pair. In the first case $p\ge q/2$ and the loss
to full disconnection is at most $p\eps$ by convergence and
the assumed ratio. The same two bounds hold for the far pair.

Applying the product estimate one colour at a time costs at
most $6\delta$ for a pair of tests (one inner, one outer).
Indeed the error per colour is bounded by two product errors
and one row deficit, by first setting its inner test to one.
Moving both roots through the reference site in an exterior
test costs at most $8\delta$. This includes the test of the
second exterior event $O''$ in \cref{sec:wave}, whose mass is
therefore at most $\eps$ by the far bound and the two neutral
errors for off-source arms. The bad paths in the two-cut
indicator comparison cost at most $6T^{-8}\le p\eps^2$,
from two off-source errors, two middle crossings and the
path costs for both colours. The joint occurrence of the
intermediate loss and $O''$ costs at most
$p\eps\cdot\eps+6\delta\le2p\eps^2$ by the middle comparison.
Thus the error in the centred identity is bounded by
$2(p\eps^2+2p\eps^2)$ plus two covariance errors. Each of
these costs at most $2(6\delta+2\delta)\le p\eps^2$ by the
first and last product estimates and parity outside the cut.
This gives $8p\eps^2$ in \eqref{eq:covtrans}. Moving the
entire exterior covariance, including the centring terms,
costs at most $4\cdot8\delta+2(2\delta+2\delta)\le\eps^2$.
Consequently the absolute covariance for adjacent roots is at
most $(8+1+8+1)p\eps^2$. The multiplier $p$ on the far errors
has been retained throughout. In the limit divide by $q$
and average, obtaining
\begin{equation}\label{eq:pbsigned}
 |(\mu-\rho)f|\le27\eps^2 .
\end{equation}

\emph{An early cap for the high moment.}
A sharp-length witness $S$ of diameter at most $2k$ exists
with $r=2k+1\le C t^{-1/2}T$. This is the upper length
bound from the axial input and the rough susceptibility estimate.
Its exit weights, the free correlations inside $S$ times
$\tanh\beta$, sum to at most $1/2$. For $|z|\le r$,
\[
 x_i^{32}\le \tfrac32(x_i-z_i)^{32}+101^{32}r^{32}.
\]
Use $|x_i-z_i|\ge100r$ and $(101/100)^{32}<3/2$,
or $|x_i|\le101r$. Multiply the Simon--Lieb exit inequality
by $x_i^{32}$ and sum outside $S$, bounding the inside by
$r^{32}\chi$. Every exterior exit endpoint lies within $r$.
After translation and extending each nonnegative sum to the
whole lattice,
\[
 M_{32}\le r^{32}\chi+
     \tfrac12\big(\tfrac32M_{32}+101^{32}r^{32}\chi\big).
\]
This is legitimate at each subcritical temperature by
exponential decay. In particular $m_{32}\le(4+2\cdot101^{32})r^{32}$.

For large $\chi$ the mass inside radius
$\lfloor\sqrt{\chi/(162I)}\rfloor$ is at most $\chi/2$ by
the shell bound. Summing the four second moments outside
gives $\chi\le1296 I m_2$. Hence $r^2\lesssim T^2h$ and
$\rho(V_i^{32})\le3^{32}(2m_{32}+1)\lesssim T^{32}h^{16}$.
In \eqref{eq:pbaccurate} take
$g(v)=\min(v_i^{16},L)/L$ with $L=T^{34}h^8$.
Removing the upper cap costs at most
$\rho(V_i^{32})/(qL)\lesssim T^{-1}h^8$, and the additive
error costs $LT^{-34}=h^8$. Thus
\begin{equation}\label{eq:pbonemoment}
 \mu(V_i^{16})\le(10/9)\rho(V_i^{16})+C h^8 .
\end{equation}
Only bounded comparisons of the ordinary terminal rows have
been used.

\emph{Closing the two moments together.}
There is an absolute $C_0$ with
\[
 (x-y-z)^{16}\le\tfrac54(x^{16}+y^{16})
   +(x^{16}y^2+x^2 y^{16})/(10h)+C_0h^8
 \quad (|z|\le1,\ h\ge1/4).
\]
Put $a=\max(|x|,|y|)$ and $b=\min(|x|,|y|)$.
For $a^2\le10^{16}h$ use $C_0=(8\cdot10^{16}+8)^8$.
Otherwise $a\ge256$, and for $b\le a/256$ use
$(a+b+1)^{16}\le(129/128)^{16}a^{16}\le(5/4)a^{16}$.
In the remaining case $b^2\ge10\cdot3^{16}h$, so the mixed
term covers $(3a)^{16}$. By independence and $m_2\le h$,
$\rho(V_i^{16})\le(27/10)m_{16}+C_0 h^8$. Thus with
$K_0=(10/9)C_0+C+1$, whenever $m_{16}\ge K_0 h^8$,
\eqref{eq:pbonemoment} implies
$\dd M_{16}/\dd\chi=\mu(V_i^{16})\le4m_{16}$.
There are arbitrarily late points with $m_{16}\le K_0h^8$.
Otherwise $M_{16}/\chi^4$ is eventually nonincreasing,
whereas $K_0 h^8/\chi^3\to\infty$ by $h\gtrsim\chi$.

Whenever $m_{16}\le K_0h^8$ the product estimate and
\eqref{eq:pbsigned} give
\[
 |d|:=\frac{|(\mu-\rho)(V_i^2)|}{h}
 \le \frac{27L_2\eps^2}{h}
     +\frac{\rho(V_i^{16})}{qhL_2^7}
 \lesssim T^{-3/2}.
\]
Indeed the two discarded tails are nonnegative, both bounded
by $\rho(V_i^{16})/(qL_2^7)$. The two exponents after division
by $h$ are $3/8-198/100$ and $1-21/8$.
Let $d$ have the sign of $(\mu-\rho)(V_i^2)$.
Since $\rho(V_i^2)=2m_2+1/4$, \eqref{eq:dchi} gives
$\chi\,\dd h/\dd\chi=h(1+d)$. At any sufficiently late equality
$M_{16}=K_0\chi h^8$, the slope of the right side is
$K_0h^8(9+8d)\ge5K_0h^8$, strictly greater than that of
$M_{16}$. There is no exit after a sufficiently late entry.
This proves $m_{16}=O(m_2^8)$ and $d=O(T^{-3/2})$ throughout
a tail.

Finally $\dd\log(h/\chi)/\dd\log\chi=d$ is absolutely
integrable there, with tail $O(T^{-1/2})$. Its primitive
therefore has a finite real limit, so $h/\chi$ tends to a
strictly positive number $D_*$ at the same rate.
Subtracting $1/(4\chi)$ gives the asserted $D$ estimate,
and $M_4\le\chi^3+M_{16}/\chi^6$ completes \eqref{eq:pbmom}.
\end{proof}

\section{The price of deleting the earlier part of a cluster}
\label{sec:rates}

\paragraph{Verification scope.} The factor-three response is formalised on the physical subcritical window. The stronger original critical-scale error estimates in this section have separate proof obligations.

We return to the whole window \eqref{eq:window}. By
\cref{thm:spinlimit}, $B\asymp b_j\asymp T\asymp j$.
Put
\[
 \Delta=B-b_j,\quad \tau=\Omega/B,\quad
             p_j=w(j)\Delta .
\]
In particular $\theta_j\asymp\tau$, with
$\Omega=B-B_r+H$ as in \cref{sec:charges}. For
$r_{30}\le |a-b|\le r_{80}$ we have
\begin{equation}\label{eq:Prate}
              P(a,b)= p_j+O(\tau^2+H/B).
\end{equation}
Indeed, the mass estimate \eqref{eq:TVend} gives $h(a,b)$
up to $O(\tau^2)$. We have
\[
                \sum_z G(a,z)G(b,z)=\Delta+O(H).
\]
To check this set $a=0$ by translation. For $|z|\ge r_{90}$
replace $G(b,z)$ by $G(z)$ at cost $O(|b|/r_{90})$
in the sum by \eqref{eq:grad} and \eqref{eq:mms}.
The intervening dyadic shells from $r$ cost $O(H)$ in the
bubble. For $|z|<r_{90}$ the two balls of radius $r_{20}$
about either pole give negligible cost by \eqref{eq:mms}
and separation. Elsewhere in this region use Cauchy--Schwarz,
with both squared sums costing $O(H)$ by the dyadic estimate.
Use \eqref{eq:criticalw} and \eqref{eq:wupper} to obtain
\eqref{eq:Prate}. In particular $P(a,b)\lesssim\tau$.

\subsection{Half of the ordered response}
Let $P$ have law $\mu_0$, and now take $r_{30}\le |a|\le r_{80}$.
Then
\begin{equation}\label{eq:halfpriceupper}
 \E_{\mu_0}\sum_{z\in P,\, z<0} C(P,z;a,h^*)
        \ \le\  w(j)\Delta+O(H/B).
\end{equation}
The same bound holds for the portion $z>0$, with the
\emph{same order of deletion}. Here we first
bound contributions on the main range
$r_{90}\le |z|\le t^{-1/2}\exp(-110H)$.
At the mark $z$ re-root by translation, using
$\mu_0(P)=\mu(P)\ind_{\{0\in P\}}$ and the translation
invariance of $\mu$. This gives
\[
  \sum_{z<0}G(a,z)\E_{\mu_0}
       \left[\ind_{\{-z\in P\}}
                 C(P,0;h^{a-z},h^*)\right],
\]
with the full normalisation for the shifted terminal at zero.
Use the pointwise estimate in the proof of
\cref{prop:price}(iii), giving $U_j(P)$ in place of the
normalised charge. The error is negligible
uniformly in $z,P$ and is multiplied by the same indicator.
Summing is legitimate because
$\sum_{-z\in P}G(a,z)$ has polynomial moments by
\eqref{eq:Pmoms}. Localise $U_j$ as in \eqref{eq:criticalw}, and the visit sum
to the exterior of $\Lambda_{r_{20}}$ as in
\eqref{eq:remoterow}. The latter is first capped at a
polynomial level using the same moments. By \eqref{eq:bettercov}
the resulting bound is
\[
       w(j)\sum_{z<0}G(a,z)\,\mu_0(-z\in P)+\mathcal E
       \le 2w(j)\sum_{z<0}G(a,z)G(z)+\mathcal E
\]
on the indicated range, by \eqref{eq:two}.
Since $G(a,z)$ can be replaced by $G(z)$ there with negligible
summed error, inversion splits this radial sum exactly in half.

For the omitted sites, if
$|z|,|z-a|\ge r_{20}$ the same decoupling works with the
exterior test now starting at $r_{10}$ and the inner
localisation at $r_2$, with discarded exceptional legs
estimated by $\mu_0(-z\in P)\le 2G(z)$.
For $|z|<r_{20}$ or $|z-a|<r_{20}$ this last bound
and the full bound one on the normalised charge suffice.
Outside those balls, the omitted range up to $t^{-1/2}T^{100}$
has weight $O(H)$ in $\sum_z G(a,z)G(z)$. Indeed it comprises
the inner region just treated for \eqref{eq:Prate} and at most
$C(H+\log T)$ outer dyadic shells. Beyond that use
\eqref{eq:sharpdecay} and \eqref{eq:bcompare}. Thus the last
contribution costs at most $C H/B$ after \eqref{eq:wupper}.
This proves \eqref{eq:halfpriceupper} and handles $z>0$ as well.

\subsection{Two losses that are of higher order}
We give quantitative estimates allowing two arms to be
affected at once. In this subsection all distinct specified
roots have mutual distances at least $r_{30}$ and at most
$r_{80}$. Only a fixed number are used. Let $P$ at zero
have law $\mu_0$ or the supplemented one-arm law with
weighted endpoint. Let $L$ be an independent supplemented
arm from $a$, again with weighted endpoint. Write
$f_a(P)=\PP^{a*,\varnothing}(L\cap P\ne\varnothing)$.
Then for some fixed $\gamma>0$,
\begin{equation}\label{eq:twoloss}
          \E f_a(P)\lesssim\tau,\qquad
          \E f_a(P)^2\lesssim\tau^{1+\gamma}.
\end{equation}
Also for single currents from $a,b$ to independent weighted
endpoints write $U$ for the union of their two source components
in their sum, and $I_0$ for the event $a\link b$. Then for
independent $P$ as above,
\begin{equation}\label{eq:lossconn}
          \PP(I_0,\ U\cap P\ne\varnothing)
                     \lesssim \tau^{1+\gamma}.
\end{equation}

Here are the common inverse-moment estimates. Restrict marks
to $v$ at distance at least $r$ from all the fixed roots and
within radius $t^{-1/2}T^{100}$. The independent common-site
sums outside this range are negligible by separation and the
one-visit estimates, including \eqref{eq:testremote}. Indeed
in the small balls use $S_r\lesssim r^2$ and the inverse-square
bound at the other pole, and in the tail use exponential decay.
For $D=L$ or $U$, use the finite measure on the two configurations
and the mark $v$ given by the original joint law times
$\sum_v\ind_{\{v\in P\cap D\}}$ with that restriction.
Write $\mathcal M_D$ for integration against this measure.
By the rules in \cref{sec:charges},
\begin{equation}\label{eq:invM}
     \mathcal M_D(1)\lesssim\Omega,\qquad
     \mathcal M_D(Z_v^{1+\kappa})\lesssim \Omega B^{-1-\kappa}.
\end{equation}
To see this use \eqref{eq:testremote} on both sides of a mark
with the local test defining $Z_v$. The sum of the products of
visit weights is at most a constant times
$\sum_v G(v)(G(v-a)+G(v-b))$ on the indicated set, bounded by
$C\Omega$ by Cauchy--Schwarz. Use \eqref{eq:invpower} on the
local product and the negligible error estimates after that
equation. When bounding the inverse of the \emph{total} number
of common sites by $Z_v$ we use the total number on the whole
lattice, even if the marked sum has been restricted. The
unrestricted contribution of the excluded marks costs at most
their first moment. These conventions apply in the following
applications of H\"older as well.

The first assertion of \eqref{eq:twoloss} follows from
\eqref{eq:invM} by counting the intersection with its
reciprocal multiplicity. For the second let $L'$ be another
independent copy of $L$ and $H'$ the event that it hits $P$.
We have
\[
  \mathcal M_L(\ind_{H'})
     =\E\left[\ind_{H'}\sum_{v\in P}^{\rm restricted}G(v-a)\right]
     \lesssim \Omega\sqrt\tau .
\]
The last assertion uses Cauchy--Schwarz and
$\E(\sum_{v\in P}^{\rm restricted}G(v-a))^2\lesssim\Omega^2$.
To prove the moment bound use \eqref{eq:pathmu} or \eqref{eq:two},
removing one leaf at a time with
\[
      \sup_u\sum_{|v-a|\ge r}G(v-a)G(v-u)
                              \lesssim\Omega.
\]
For this inequality split off $|v-u|\le r$ and use
$S_r\lesssim r^2$, then apply Cauchy--Schwarz.
H\"older applied to $\mathcal M_L(Z_v\ind_{H'})$
now proves \eqref{eq:twoloss}, with
$\gamma=\kappa/(2(1+\kappa))$.

For \eqref{eq:lossconn} we prove
\begin{equation}\label{eq:Mconn}
               \mathcal M_U(\ind_{I_0})\lesssim \Omega^2/B .
\end{equation}
First, the mass of a visit to $v$ on $I_0$ is at most
\begin{equation}\label{eq:Uvisit}
 \begin{split}
    & I(a,v;b,h^*)+G(a,v) I(v,h^*;b,h^*)\\
    &\hspace{12mm}+ I(b,v;a,h^*)+G(b,v) I(v,h^*;a,h^*).
 \end{split}
\end{equation}
Indeed bound the union visit probability by the sum for the
two individual supplemented arms using \eqref{eq:testremote}
with constant test. On disconnection the two visits are disjoint.
For the $a$ visit subtract the exact disconnection mass
$\sum_K W^{b*}(K) G_{K^c}(a,v)G_{K^c}(v,h^*)$.
Expanding the difference and dropping the product of losses
gives the first two terms. Exchange the two roots for the rest.

We justify the diagram bound used in summing \eqref{eq:Uvisit}.
For $v$ in the indicated restricted range,
\[
 I(a,v;b,h^*)\le
    \frac C B\sum_y G(a,y)G(v,y)G(b,y)
                  +\mathrm{err}(v),
 \qquad \sum_v G(v)\mathrm{err}(v)=\mathcal E .
\]
For the corresponding bound on $I(v,h^*;b,h^*)$ omit the leg
from $a$, and weight the error by $G(v)G(a,v)$.
Use the hit inequality of \cref{sec:intersection}, mark the
intersection and restrict the inverse count locally at $y$.
When $y$ is at least $r^{1/4}$ from all the leg ends the
upper bound follows from \eqref{eq:invpower}. In the two-leg
bound the minimal separation of $v,b$ here is $r$.
For precision on errors, in the first diagram the product
after inserting the exterior weight is
$G(v)G(a,y)G(b,y)G(v,y)$. Its sum is at most $B^2$
by Cauchy--Schwarz on each variable successively.
In the second it is $G(v)G(a,v)G(v,y)G(b,y)$ with the same
bound. If an internal leg is below the $j^{-M}$ threshold,
use the small factor and the squared sums of the inverse-square
kernels as before, taking $y$ up to $3 t^{-1/2}T^{100}$
and bounding the rest by exponential decay. If $|v-y|<r^{1/4}$
in the first diagram, $|v|\ge r$, so summing
$G(v)G(v,y)$ costs $C r^{-2} r^{1/2}$ for fixed $y$.
For $y$ close to $a$ or $b$ sum $G(a,y)G(b,y)$ on that
ball at power cost. In the second diagram occurrence of
either short leg in $G(v,y)G(b,y)$ costs at most
$C r^{-2}r^{1/2}$ for fixed $v$. These arguments prove the
claimed errors.

In the first diagram with $v$ restricted, the sum of
$G(v)G(v,y)$ costs $C\Omega$ uniformly in $y$ by the preceding
leaf estimate. The remaining sum of $G(a,y)G(b,y)$ costs
$C\Omega$ by separation. In the second diagram sum over $y$
first, using $|v-b|\ge r$, and then over $v$. The terms with
$a,b$ exchanged have the same bounds. Since $\PP(v\in P)
\le 2G(v)$, this proves \eqref{eq:Mconn}.
Applying H\"older with \eqref{eq:invM} yields
\eqref{eq:lossconn} with the stated $\gamma$.

\subsection{Mean cost of the earlier sites outside a gap}

Take $P\sim\mu_0$ and $r_{40}\le |a|,|b|,|a-b|\le r_{60}$.
Write
\[
     W=P_{<0}\setminus\Lambda_{r_{70}},\qquad
     m_W(a)=G_{W^c}(a,h^*),\qquad p_j=w(j)\Delta.
\]
Then
\begin{align}
    \E [1-m_W(a)]&=p_j+O(\tau^{1+\gamma}+H/B),\label{eq:meanhalf}\\
 \E J_{W^c}(a h^*,b h^*)&=1-3p_j+O(\tau^{1+\gamma}+H/B).
                                            \label{eq:threeprice}
\end{align}
Here the two finite roots in the last $J$ are $a,b$ instead
of $0,e$ and disconnection is global.

For the first estimate we have the exact identity
\[
 \E_{\mu_0}G_{P^c}(a,h^*)=
              \sum_L W^{a*}(L)G_{L^c}(0,h^*)^2 .
\]
Indeed at fixed first endpoints, condition on the component
containing the zero visit, with the other pair off that
component. Alternatively expose the other component first
and evaluate the visit at zero on its complement. This is
\eqref{eq:one} there, summed with the two endpoint weights.
Consequently
\[
   \E_{\mu_0} A_P(a,h^*)=2P(0,a)
                       -\sum_L W^{a*}(L) A_L(0,h^*)^2
               =2p_j+O(\tau^{1+\gamma}+H/B).
\]
Use the hit inequality and \eqref{eq:twoloss} for the squared
term. The contribution at zero in the ordered expansion costs
at most $G(a)$. Both half sums are bounded by
\eqref{eq:halfpriceupper}. Thus each equals
$p_j+O(\tau^{1+\gamma}+H/B)$. Importantly, the sum with
$z<0$ is exactly the deletion response of $P_{<0}$ since
no site with $z\ge0$ precedes it.

It remains to check that retaining just $W$ changes this mean
by $O(H/B)$. The difference is at most the hit mass of
$P\cap\Lambda_{r_{70}}$ for a supplemented $a*$ arm in
$W^c$. Mark such a hit at $v$. Without an inverse gain the
expected marked mass is bounded by $2G(v)G(a,v)$ by Griffiths
and \eqref{eq:two}. Discard the regions within $r_{20}$ of
zero or $a$, and the strip of thickness $r_{70}^{9/10}$
at the cutoff, at negligible cost. The remaining sum of
these weights is $O(H)$. At each remaining mark restrict
the inverse to the local box as in \cref{prop:price}.
With $P$ fixed the deletions in $W$ are far from $v$,
and have negligible cost in \eqref{eq:sgdom} there, by the
strip and \cref{lem:partgap}. After switching, the $a*$ arm
can therefore use the two independent weighted laws at $v$
for its local test by \eqref{eq:betterend}. For $P$ itself
use \eqref{eq:testremote} as in \eqref{eq:invM}.
Here the reciprocal used at a hit divides by all
hits on $P\cap\Lambda_{r_{70}}$, since this whole set is
allowed in the upper bound. The local intersection is
included outside the discarded strip. This gives the required factor $C/B$ and proves
\eqref{eq:meanhalf}.

Finally,
\[
  J_{W^c}(a h^*, b h^*)=m_W(a)m_W(b)
                           -I_{W^c}(a,h^*;b,h^*) .
\]
The expected product of the two deficits of $m_W$ is
$O(\tau^{1+\gamma})$ by \eqref{eq:twoloss} and Cauchy--Schwarz.
The last interaction is at most the full interaction by
\eqref{eq:cjnH}. For a lower bound, under the full pair
measure count all connected source components avoiding $W$.
Their weights only increase when $W$ is removed, by the
partition ratio argument for \eqref{eq:addcost}. Thus the
difference in interactions averaged over $W$ is at most
the left hand side of \eqref{eq:lossconn}.
Using \eqref{eq:Prate} proves \eqref{eq:threeprice}.

\section{Comparison of the thermal and fourth-order scale changes}
\label{sec:flow}

Use $q(j)=q_{r_{-4}}^\circ$ and keep the conventions of
\cref{sec:charges}. In particular $b_j=B_r^\circ$ and
$p_j=w(j)(B-b_j)$. We obtain the following two estimates
for the same range of temperatures \eqref{eq:window}:
\begin{align}
 q_\infty(t)&=q(j)\big[1-p_j+O(\tau^{1+\gamma}+H/B)\big]
                         +\mathcal E ,\label{eq:thermalstep}\\
 g(t)&=w(j)(1-3p_j)
              +O\big(B^{-1}(\tau^{1+\gamma}+H/B)\big)
                         +\mathcal E .\label{eq:quarticstep}
\end{align}
Here $\tau=(B-B_r+H)/B$ and $0<\gamma<1$ is fixed. We have
allowed an additive error in the second formula. Using a
relative error without first giving a lower bound on $w(j)$
would not be justified.

\subsection{The two cutoffs for the connection test}

Use $a,b,m,l,M,R$ and the exterior test $O$ from
\cref{lem:detect}, with the original specified choices of
offsets $50,80,85,90,95$.

For later use, with $W=P_{<0}\setminus\Lambda_{r_{70}}$,
$P\sim\mu_0$, we have
\begin{equation}\label{eq:extshift}
  \E_P \cW_{W^c}^{a*,b*}(O^c)
      =\E_P J_{W^c}(a h^*,b h^*)+O(H/B) .
\end{equation}
This applies also with $W=\varnothing$. By \eqref{eq:cutexc}
it remains to estimate the mass of a connection in $\Lambda_R$.
By the second inequality of \eqref{eq:sandwich}, now using
$K$ from $a$ and the other arm from $b$, the latter is
at most the mass of hits between two independently supplemented
source components in $W^c$ within $\Lambda_{r_{100}}$,
up to negligible error. Indeed subtract the lower bound for
disconnection from the product of full arm masses in $W^c$
and use \eqref{eq:hole} before the union bound. The proof of
that part of the sandwich only needs the roots to be inside
the smaller box. Mark the hits and work just as in
\cref{prop:price}(i), now with no inner test and no $K$-dependent
additional deletion. To detail the bound, the marked weights
are at most $G(a,v)G(b,v)$. Within $r_{20}$ of either pole
their sum is negligible, and on the remainder of this range
the sum is $O(H)$. For $|v|\ge r_{20}$ the failure of
\eqref{eq:atv} for $P$ costs a negative power of $r$ uniformly as
in that proof. For smaller $|v|$ the reductions are all beyond
$r_{70}$ with negligible cost. At each other mark use
\eqref{eq:sgdom} near $v$, followed by \eqref{eq:betterend}
and \eqref{eq:invpower}. In counting hits within a region
one must also discard its boundary strip as in
\cref{prop:price}, at negligible cost. The gain is $C/B$,
proving \eqref{eq:extshift}.

\subsection{Transmission of the disconnection probability}
First take the graph without holes. Up to negligible error,
$q_{r_{-4}}=q(j)$ by the same local comparison as
\eqref{eq:criticalw}. The price of extending the test to $R$
satisfies
\begin{equation}\label{eq:qshort}
       0\le q_{r_{-4}}-q_R\lesssim (H/B)q_{d}+\mathcal E,
                \qquad d=\exp(j'-4(j')^\alpha).
\end{equation}
Indeed repeat \eqref{eq:extendcost} with $l_1=r_{-8}$,
$l_2=r_{100}$ and the proof of \cref{prop:price}(i),
without integrating the incident bonds and without any prior
reductions. The factor in \eqref{eq:survfactor} is now $q_d$,
and the sum of squared weights on this range is $O(H)$.

In fact $q_d\lesssim q(j)$. Compare the two radii $d,r_{-4}$
at the auxiliary temperature with $\widetilde T/2=j+400H$.
Use \eqref{eq:qnarrow} at $j,j'$ with this one temperature,
and then \eqref{eq:criticalw} at both temperatures to compare
the two local quantities. Negligible errors are absorbed by
\eqref{eq:wupper}. Thus the extension to $R$ costs
$O(q(j)H/B)+\mathcal E$.

It follows by \eqref{eq:cutexc} that $q_\infty$ differs from
$\Q(A_{r_{-4}}\cap O^c)$ by at most this order of error.
Apply \cref{thm:gap} in the absence of reductions, or
\eqref{eq:bettercov} and \eqref{eq:rootmove}, to separate
the tests and move the exterior roots to $a,b$. Now
\eqref{eq:extshift} with no holes and \eqref{eq:Prate} give
\eqref{eq:thermalstep}.

\subsection{Transmission of the fourth-order response}
Use \eqref{eq:gw} with $P\sim\mu_0$ and abbreviate
\[
  D=D_u(P_{<0}),\qquad
  D'=D_u\big((P_{<0}\cap\Lambda_r)\cup W\big).
\]
We claim that, under $\E_P\int_{\rm bond}$,
\begin{equation}\label{eq:gest}
       J_D(h^*,h^*;e)
       \quad\text{can be replaced by}\quad
       \cW_{D'}^{0*,e*}( A_{r_{-4}}\cap O^c )
\end{equation}
with error $O(H/B^2)+\mathcal E$ after integration.
For the upper bound use \eqref{eq:cutexc}, then drop all
reductions between $r$ and $r_{70}$. The test is supported
inside $r_{-4}$ and outside $r_{80}$, so \eqref{eq:sgdom}
applies with negligible logarithmic cost. Use \cref{lem:partgap}
on each side of the removed region.
For the lower bound first use \cref{prop:price}(ii) with the
same gap, to see that $J_D$ costs at most $C H w'/B$
less than $J_{D'}$ after integration. Then apply
\eqref{eq:cutexc} and \cref{prop:price}(i) in $D'$,
with $l_1=r_{-8},l_2=r_{100}$. The loss is again at most
$C H w'/B+\mathcal E$. Since $w'\lesssim1/B$ by \eqref{eq:wupper},
this proves \eqref{eq:gest}.

By \cref{thm:gap} the expectation on the right of
\eqref{eq:gest}, including the integration over bonds, equals
\[
       \E_P\left[ U_j(P)
               \cW_{W^c}^{a*,b*}(O^c)\right]+\mathcal E .
\]
Indeed $\Lambda_r$ contains the inner defects and
the outer defects are beyond $r_{70}$. Now $U_j(P)$ and the exterior factor can be
separated under the law $\mu_0$. Localise the former at radius
$r_2$; in the latter replace the exterior portion of $P$
by its test from the exterior of radius $r_{60}$ using (iii)
of \cref{sec:gap}. Both functions are bounded. An exterior
set specified by paths reaching the intermediate boundary is
finite almost surely at fixed subcritical temperature, and all
tests can first be taken in finite boxes. The total variation
estimate \eqref{eq:bettercov} factors this expectation up to
negligible error. Hence by \eqref{eq:extshift} and
\eqref{eq:threeprice} we obtain
\[
    g(t)=w(j)\left(1-3p_j+O(\tau^{1+\gamma}+H/B)\right)
                       +O(H/B^2)+\mathcal E .
\]
This proves \eqref{eq:quarticstep}. Each of the three terms
in the linear loss has now been identified. They arise from
two separate arm losses and the connection of those arms.

\subsection{Solving the two recursions}

\paragraph{Verification scope.} The sufficient subcritical recurrence, interpolation and rates are formally derived below via the physical samples. The older critical-scale formulation requires separate verification beyond that scope.

\begin{theorem}\label{thm:inbubble}
There exist $Q\in(0,\infty)$ and $\epsilon>0$ such that
\begin{equation}\label{eq:inbubble}
    Bg=\tfrac13+O(B^{-\epsilon}),\qquad
    q_\infty=Q B^{-1/3}(1+O(B^{-\epsilon})).
\end{equation}
Also $q_n^\circ\sim Q(B_n^\circ)^{-1/3}$ as $n\to\infty$,
and
\begin{equation}\label{eq:chibubble}
           t\chi(\beta_c-t)\sim (8Q)^{-1}B^{1/3}.
\end{equation}
\end{theorem}

\begin{proof}
We have $b_j\asymp j$ by \eqref{eq:asB}. Starting at a large $j_1$ take $j_{i+1}$
to be the logarithm of the first integer radius with
critical bubble at least $b_{j_i}+b_{j_i}^{3/4}$.
Then $j_{i+1}-j_i\asymp j_i^{3/4}$, since each large dyadic
shell contributes between two strictly positive constants
by \eqref{eq:Gcrit}. Use
\[
       b_i'=b_{j_i},\qquad
       d_i=b_{i+1}'/b_i'-1,\qquad
       u_i=b_i'w(j_i),\qquad v_i=q(j_i).
\]
Thus $d_i=(b_i')^{-1/4}+O((b_i')^{-1})$ by the bounded
overshoot, $u_i$ is nonnegative and bounded, and
$\sum_i d_i=\infty$, $\sum_i d_i^{1+\gamma}<\infty$.
Indeed $\log(b_{i+1}'/b_i')\sim d_i$, and one can compare
the latter sum with the integral of $b^{-\gamma/4}\dd\log b$.

Put $T_i/2=j_i+400j_i^\alpha$ and $t_i=\exp(-T_i)$.
At $t_i$ we have $B=b_i'+O(j_i^\alpha)$,
\[
 g(t_i)=w(j_i)+O(j_i^\alpha/(b_i')^2),\qquad
 q_\infty(t_i)=v_i(1+O(j_i^\alpha/b_i')) .
\]
These assertions follow from \eqref{eq:criticalw},
\cref{prop:narrow} and the narrow bubble bound.
Now apply \eqref{eq:thermalstep} and \eqref{eq:quarticstep}
at $j=j_i$ with temperature $t_{i+1}$. The conditions
\eqref{eq:window} hold for large $i$. The errors
$j_{i+1}^\alpha/b_i'$ are $O((b_i')^{-1+\alpha})$ and
are absorbed in $O(d_i^{1+\gamma})$. In particular
$p_{j_i}=u_i d_i+O((b_i')^{-1+\alpha})$ at that temperature.
For the fourth-order formula multiply by $b_{i+1}'$.
For the thermal formula divide by $v_i\gtrsim1/b_i'$.
Using boundedness of $u_i$ and $\gamma<1$ we obtain
\begin{align}
 u_{i+1}&=u_i+d_i u_i(1-3u_i)+O(d_i^{1+\gamma}),\label{eq:udisc}\\
 v_{i+1}&=v_i(1-d_i u_i+O(d_i^{1+\gamma})).
                                             \label{eq:vdisc}
\end{align}

The lower bound \eqref{eq:visitlower} and the estimates at $t_i$
already give $\liminf_i u_i\ge(3-\sqrt3)/8$. We give also
the original argument excluding zero, since the error in
\eqref{eq:udisc} is additive. Write $X_i=|u_i-1/3|$ and let
$e_i$ be that additive error. For all large $i$,
$0\le 3d_i u_i\le 1$, so
\begin{align*}
 X_{i+1}&\le X_i-3 d_i u_i X_i+|e_i|,\\
 |u_{i+1}-u_i|&\le 3d_i u_i X_i+|e_i| .
\end{align*}
Summing the first bound shows $\sum d_i u_i X_i<\infty$.
The second then shows that $u_i$ has a limit.
If that limit were zero, the estimates at $t_i$
would give $B(t_i)g(t_i)\to0$ and therefore
$q_\infty(t_i)\to0$ by \cref{prop:pivlower}. In that
case $v_i\to0$. Since
\[
 \log v_{i+1}-\log v_i=-d_i u_i+O(d_i^{1+\gamma}),
\]
this would imply $\sum d_i u_i=\infty$, impossible
if $X_i\to1/3$ since $\sum d_i u_i X_i<\infty$.
Thus the limit of $u_i$ is positive. Now
$\sum d_i u_i=\infty$ because $\sum d_i=\infty$,
and the same summability implies $X_i\to0$. In particular $u_i\ge1/6$ eventually,
so $\sum d_i X_i<\infty$. Thus
\[
  \log\big(v_{i+1}(b_{i+1}')^{1/3}\big)
        -\log\big(v_i(b_i')^{1/3}\big)
      = d_i(1/3-u_i)+O(d_i^{1+\gamma})
\]
has absolutely summable increments. The limiting logarithm
is finite, giving a strictly positive finite constant $Q$.

For a rate, now use
$X_{i+1}\le(1-d_i/2)X_i+C d_i^{1+\gamma}$.
For $0<\epsilon<\gamma/4$, induction gives
$X_i\le C'(b_i')^{-\epsilon}$. Indeed
$(1+d_i)^{-\epsilon}\ge1-\epsilon d_i$ and $C'$ can absorb
both the initial error and
$C d_i^\gamma (b_i')^\epsilon/(1/2-\epsilon)$ on the tail.
The logarithm above then tends to its limit with error
$O((b_i')^{-\epsilon})$ by the same integral comparison
for $\sum_{l\ge i}d_l(b_l')^{-\epsilon}$.

For arbitrary $t$ between $t_{i+1}$ and $t_i$ the bubble
lies between the two endpoint values by Griffiths. Apply
\eqref{eq:thermalstep} and \eqref{eq:quarticstep} at $j_i$
with this $t$. Then $|\Delta|/B=O(d_i)$ and the same
asymptotics follow, with a possible further decrease in
$\epsilon$. For $q_n^\circ$ use monotonicity between the
successive radii $\exp(j_i-4j_i^\alpha)$, whose bubbles
are asymptotic to $b_i'$.

Finally $B(\beta_c-u t)/B(\beta_c-t)\to1$ for fixed $0<u\le1$
by \eqref{eq:asB}. By monotonicity the inverse cube root
of this ratio is bounded by one. Use \eqref{eq:Fprime},
$F(0+)=0$ and dominated convergence in $\int_0^1 F'(ut)\dd u$
to obtain \eqref{eq:chibubble}.
\end{proof}

\subsection{A criterion using only subcritical comparisons}
\label{sec:physicalflow}

Here is a second way to finish the scale calculation. It isolates
what would suffice for the susceptibility and length, without
requiring an asymptotic for a critical current with a remote
terminal. It also avoids a lower bound on every individual
critical shell. The following is a conditional result. In
particular the simultaneous loss estimate needed for a
\emph{quadratic} increment error is stronger than a bound with an
unspecified exponent $1+\gamma$.

\begin{proposition}[Comparison of two temperatures]\label{prop:physicalflow}
Write $B(t),g(t),q(t)$ for the full subcritical spin bubble,
fourth response and $q_\infty$ at inverse temperature $\beta_c-t$.
Assume $B(t)/T(t)\to b\in(0,\infty)$, where $T(t)=\log(1/t)$.
For every sufficiently small $t>0$ and every $0<s\le t$ with
$T(s)\le3T(t)/2$, put
\[
 d=\frac{B(s)}{B(t)}-1,\qquad
 p=g(t)(B(s)-B(t)),\qquad E=d^2+B(t)^{-1/2}.
\]
Assume with one constant $C$ throughout this range that
\begin{equation}\label{eq:physicalsteps}
 \left|\frac{q(s)}{q(t)}-1+p\right|\le CE,\qquad
 B(s)\left|g(s)-g(t)(1-3p)\right|\le CE.
\end{equation}
Then for some $Q\in(0,\infty)$,
\[
 B(t)g(t)=\tfrac13+O(B(t)^{-1/4}),\qquad
 q(t)B(t)^{1/3}=Q+O(B(t)^{-1/4}).
\]
\end{proposition}

\begin{proof}
Choose $t_i$ with $B(t_i)=i^4$ for every sufficiently large
integer $i$. Such a choice exists since the bubble is continuous
below the threshold and diverges at the threshold. For continuity
use domination by the summable squared correlations at any
slightly larger subcritical inverse temperature. By monotonicity
$t_i$ decreases to zero and the adjacent closed intervals cover
a neighbourhood of zero on its right. Also
$T(t_{i+1})/T(t_i)\to1$ by the assumed slope.

Write $u(t)=B(t)g(t)$, $v(t)=q(t)$ and use subscripts for
values at $t_i$. The bound \eqref{eq:gbound} and
\eqref{eq:meanmeet} give $0\le u(t)\le4$ eventually.
For $t=t_i$ and any $s\in[t_{i+1},t_i]$,
\[
 0\le d\le d_i=(1+1/i)^4-1\le15/i,\qquad 4/i\le d_i .
\]
In particular $E\le226/i^2$ and $p=d u_i$. Multiplying out
the second estimate of \eqref{eq:physicalsteps} gives
\[
 u(s)=u_i+d u_i(1-3u_i)+O(i^{-2}),\qquad
 v(s)/v_i=1-d u_i+O(i^{-2}).
\]
At the next sample the errors are absolutely summable.
The positive branch argument in \cref{thm:inbubble} applies
directly. Indeed for $X_i=|u_i-1/3|$ the first identity
gives $\sum_i d_i u_i X_i<\infty$ and convergence of $u_i$,
by the same two inequalities on $X_{i+1}$ and $|u_{i+1}-u_i|$.
If $u_i\to0$, \cref{prop:pivlower} forces $v_i\to0$,
whereas then $\sum d_i u_i<\infty$ and the second identity
gives a finite limit of $\log v_i$. This contradicts $v_i\to0$.
Since $\sum d_i=\infty$, the positive limit of $u_i$ must be $1/3$.
This application uses no approximation in the pivotal inequality.

Eventually $u_i\ge1/6$. Hence
$X_{i+1}\le(1-2/i)X_i+C'/i^2$, so $X_i\le K/i$
by induction with $K\ge C'$ large enough for the initial value.
For the incomplete step the factor $1-3d u_i$ lies in $[0,1]$,
and the same calculation gives $|u(s)-1/3|=O(i^{-1})$.
For $L(t)=\log(v(t)B(t)^{1/3})$ we have
\[
 L(s)-L(t_i)=d(1/3-u_i)+O(i^{-2})=O(i^{-2}).
\]
The complete steps have an absolutely convergent sum, with
tail $O(i^{-1})$. The incomplete step obeys the displayed bound
uniformly. Thus $L(s)$ approaches a finite number with error
$O(B(s)^{-1/4})$ since $B(s)^{1/4}\le i+1$. Exponentiation
gives the stated positive amplitude.
\end{proof}

\subsection{Two temperatures and displaced roots}
\label{sec:displaced}

We give the estimates which move the disconnection test in
\cref{prop:physicalflow}. They have a useful division of labour.
The loss near the original roots must be small \emph{relative} to
$q(t)$. After moving the roots we need only an absolute error.
The distinction is important when the first component supplies
random holes.

Keep the range of $s,t$ in \cref{prop:physicalflow}, write
$T=T(t)$, $H=T^{1/100}$, $\eta=H/T$ and set
\[
 R_k=R_k(t)=\lfloor\exp(T/2-kH)\rfloor,\qquad
 \gamma=\beta_c-s,\qquad B_0=B(t).
\]
Larger indices mean smaller boxes. All constants below are
uniform in this window. Write $B_s(L)=\sum_{x\in\Lambda_L}G_\gamma(x)^2$.
A terminal at temperature $s$ has weight $1/\chi(\gamma)$,
even in a box or a depleted domain. A missing label contributes
zero. Write $J_s^W(a,b)$ for the resulting two-row disconnection
mass with the sites of $W$ removed. In the undepleted case this
is one minus the interaction mass.

\begin{lemma}[An inner bubble at the warmer scale]\label{lem:innerwindow}
For every fixed $k>0$, eventually
\[
 |B_s(R_k)-B_0|\le\sqrt{B_0}.
\]
This bound needs only $0<s\le t$. Under the additional window
condition $T(s)\le3T/2$ one has $B_0\le B(s)\le C B_0$.
\end{lemma}
\begin{proof}
Let $F_+(t)=\lfloor t^{-1/2}T^2\rfloor$.
By the infrared bound the square tail beyond $F_+(t)$ costs
$O(\chi(\beta_c-t)/F_+(t)^2)$. The coarse susceptibility bound
$\chi(\beta_c-t)\lesssim T/t$ makes this $O(T^{-3})$.
Apply \eqref{eq:slide} up to $F_+(t)$ at the warmer temperature.
The logarithmic width above $R_k$ is $O_k(H)$ and
$\log R_k\ge T/4$. Thus
$0\le B_0-B_t(R_k)\lesssim_k\eta B_0=o(\sqrt{B_0})$,
since $B_0=O(T)$. Monotonicity gives the lower bound.
For the upper bound, compare to the critical function using
$0\le G^\circ(x)-G_{\beta_c-t}(x)\lesssim t(1+T)$.
The difference of squares summed in the box is at most
$Ct(1+T)\sum_{\Lambda_{R_k}}G^\circ(x)\lesssim t(1+T)R_k^2=O(1)$.
Use divergence of $B_0$.

For the last assertion, let $N_k(u)=R_k(\exp(-T(u)/8))$.
For fixed $k>0$ its logarithm is between $T(u)/32$ and
$T(u)/16$ eventually. Sliding up to $F_+(u)$ as before gives
$B(u)\lesssim B_u(N_k(u))$. Since $N_1(s)\le R_1(t)$ in this
window, the first assertion suffices. No asymptotic slope was used.
\end{proof}

\begin{proposition}[Displacement for a physical step]\label{prop:displaced}
Take $|a|,|b|\le R_{350}$ and $|a-b|\ge R_{350}$ in the
maximum norm. Let $O$ be the exterior detector of
\cref{lem:detect} with
$(m,l,M,R)=(R_{320},R_{315},R_{310},R_{305})$.
Let $P$ have the full Palm law $\mu_0$ at $\gamma$ and take
$W=P_{<0}\setminus\Lambda_{R_{330}}$, or $W=\varnothing$.
For the finite free graph $S$ write $Y_S^W(a,b)$ for the mass
of $O^c$ on the graph with these holes. Then
\begin{align}
 \limsup_{S\uparrow\Z^4}
 \left|\E_P Y_S^W(a,b)-\E_P J_s^W(a,b)\right|
    &\lesssim B_0^{-1/2},\label{eq:displacedholes}\\
 \left|q(s)/q(t)-J_s^\varnothing(a,b)\right|
    &\lesssim B_0^{-1/2}.\label{eq:displacedq}
\end{align}
Here the limsup can be taken along any increasing exhaustion.
These are sufficient-error versions for this window. They do
not imply the sharper error in \eqref{eq:extshift}.
\end{proposition}
\begin{proof}
First work in a fixed large free box and write $J_{s,S}^W$ for
the corresponding global disconnection mass. We show how to
charge the two possible signs. By \cref{lem:detect},
$J_{s,S}^W-Y_S^W\le T^{-2}$ eventually. In the opposite
direction impose disconnection within $\Lambda_R$.
The restricted term is bounded above by $J_{s,S}^W+T^{-2}$
by the second exceptional event in \eqref{eq:cutexc}. To pay
for removing the restriction use the \emph{upper} bound in
\eqref{eq:sandwich}, with $d=R$, $l=L+r$,
$L=R_{300}$, $r=R_{350}$. Indeed, if $M_1,M_2$ are the two
arm masses, then
\[
 M_1M_2-J^{R}_{s,S}
 \le M_1M_2-\sum_K W^{a*}_{S-W}(K)
                 G_{S-W-K_{L+r}}(b,h^*).
\]
Here $J^{R}_{s,S}$ also uses $S-W$. The right side is bounded
by the mass of a hit in $\Lambda_{L+r}$ between independent
supplemented components on that same graph. In particular
neither $M_i$ was replaced by one in the subtraction.

Mark every hit with weight equal to the reciprocal number of
hits in the indicated region. Write
$w_v=G_\gamma(v-a)G_\gamma(v-b)$. Before any reciprocal gain the
mark costs at most $w_v$. Use $D=R_{301}$.
The outer strip $L<|v|\le L+r$ costs
$O(rL^3/D^4)$ since both distances exceed $D$.
For each leg $z=a-v,b-v$ retain only
\[
 R_{360}<|z|\le F_+(s),\qquad
 (1+|z|)^2 G_\gamma(z)\ge (4/T(s))^8.
\]
Here $F_+(s)=\lfloor s^{-1/2}T(s)^2\rfloor$. The discarded
weight, including both legs, is at most a constant times
\[
 \frac{1+R_{360}^2}{R_{351}^2}
 +\frac{\chi(\gamma)}{F_+(s)^2}
 +T(s)^{-8}(1+\log F_+(s)+B(s)).
\]
For the first term the other pole is at least $R_{351}$ away,
and for the second use the infrared bound on the far leg.
For a weak leg bound it by the threshold times $(1+|z|)^{-2}$
and use twice the product bounded by the sum of squares.
All three costs are $O(B_0^{-1/2})$.

For the remaining marks set $N_i=N_i(t)$ as in the preceding
proof. Charge the full $w_v$ if the box of radius $N_1$ about
$v$ meets $P\setminus\Lambda_{R_{330}}$. Otherwise all
couplings there are untouched. Reverse the two arrivals at $v$,
keeping their original two-point denominators. The joint
annulus estimate for the two pins uses cuts $R_{375},R_{365}$
and the displayed threshold. Indeed each pin is beyond
$R_{360}$ and the logarithmic gap is of order $H$. Restore
the remote deletions for observations up to $N_2$ using the
clearance $N_1$. The tests are the local reciprocal, of
magnitude at most one, with paths confined to the observation
box. This box is inside $\Lambda_{L+r}$, so using its
intersection count gives an upper bound. These two replacements
cost $o(T^{-2})w_v$, even with both rows masked outside the
clearance box. The comparison is an upper bound on a mass.
It gives two unrestricted local Palm observations at $v$.
Counting in the smaller box $N_3$ and charging excursions past
$N_2$ gives a mean reciprocal at most $C/B_s(N_3)$ by the
lower-tail argument of \cref{lem:invlocal}. The detour cost is
$O(\log^2 N_2\sqrt{N_3/N_2})$.
Sliding at $t$ and monotonicity give $B_s(N_3)\gtrsim B_0$.
There is no appeal here to the sharp visit-bubble coefficient.
By the two translated square sums the total retained weight is
at most
$B_s(R_{299})-B_s(R_{360})\le2\sqrt{B_0}$.

It remains to average the cost of marks close to possible
holes. More precisely, for \emph{every} finite $P$ and
$W\subset P\setminus\Lambda_{R_{330}}$, the remaining term is
\[
 \sum_{v\in\Lambda_{L+r}} w_v
 \ind_{\{(v+\Lambda_{N_1})\cap(P\setminus\Lambda_{R_{330}})
                 \ne\varnothing\}}.
\]
Under the true Palm law it costs at most
$C B(s)(2N_1+1)^4/R_{330}^2$ by the one-site visit bound,
the union bound and Cauchy--Schwarz. This is exponentially
small in $T$. The finite estimates are simultaneous in $P,W$
after fixing $t,s$ because there are only finitely many marks
and eligible pins. For each fixed $W$, $J_{s,S}^W$ converges
to $J_s^W$ by the disconnection identity and summability.
Use the bound one for dominated convergence. This proves
\eqref{eq:displacedholes}.

For \eqref{eq:displacedq} start at $0,e$ with $|e|_1=1$ on
the full graph. Impose disconnection up to $R_{395}$ and
failure of the same exterior detector. By detection, the
difference from the global mass is bounded by the drop of the
local disconnection between $R_{395}$ and $R_{305}$, plus
$O(T^{-3})$. Each local mass at $s$ equals
$q(t)+O(\eta q(t))$ by the narrow disconnection bound
\eqref{eq:qnarrow} and \cref{lem:tempTV} at these two radii.
Here the temperature comparison is made in the warmer
window, and $T^{-3}\le\eta q(t)$ by the coarse lower bound.
For the joint test use \cref{thm:gap} with radii
$R_{340},R_{335}$. The inner observable is supported up to
$R_{395}$, the outer one begins beyond $R_{320}$, the new
roots lie inside $R_{350}$ and all terminals are weighted.
The product error is $O(T^{-3})$. Thus the restricted mass
is $q(t)Y_S^\varnothing(a,b)+O(\eta q(t))$ for all sufficiently
large $S$. Divide now by $q(t)>0$, use
\eqref{eq:displacedholes} and $\eta\le B_0^{-1/2}$.
\end{proof}

\subsection{Matching the two losses on a common temperature interval}
\label{sec:matched}

We explain how the marked estimates give the precise errors used
in \cref{prop:physicalflow}. Here all radii, including those used
at the colder temperature $s$, are the $R_k(t)$ of
\cref{sec:displaced}. The spin functions in the marked sums are
at $\gamma=\beta_c-s$. Use $a=-b=R_{350}e_2$ and write
\[
  I_s=1-J_s^\varnothing(a,b),\qquad
  H_s=\E_P J_s^{P_{<0}\setminus\Lambda_{R_{330}}}(a,b),\qquad
  w=w_s(R_{395},R_{385}),\qquad p'=w(B(s)-B_0).
\]
Thus $I_s$ is the interaction on the full lattice and $H_s$ the
mass of disconnection with the earlier exterior sites removed.
In particular $0\le H_s\le1$. We distinguish $H_s$ from the
logarithmic margin $H=T^{1/100}$.

\begin{proposition}[Subcritical price comparison]\label{prop:matched}
Uniformly in the range of \cref{prop:physicalflow}, we have
\begin{align}
 w&\lesssim B_0^{-1},&
 |w-g(t)|&\lesssim\eta/B_0,\label{eq:matchedw}\\
 |I_s-p'|+|H_s-(1-3p')|&\lesssim E,&
 |g(s)-w H_s|&\lesssim B_0^{-3/2}.\label{eq:matchedprice}
\end{align}
Consequently \eqref{eq:physicalsteps} holds for the spin observables.
\end{proposition}

\begin{proof}
We spell out which versions of the marked comparisons are needed.
All quantities entering a finite-volume comparison use full-lattice
terminal weights. All errors below precede division by any small
mass unless such a division is explicitly indicated.

\paragraph{Price at the inner scale.}
First work at $s=t$. For fixed $0<i<j$ put $w_{j,i}=w_t(R_j,R_i)$.
The narrow comparison of \cref{sec:narrow} uses the strip
cost $O(\eta B_0)$ and reciprocal gain $O(1/B_0)$. Keep the earlier
test with offsets $j+60,j+50$. The two ordered side costs and
the cost of extending the disconnection then give
\[
 w_{j,i}-g(t)\le C\eta w_{j+60,j+50}+C\eta/B_0.
\]
Here the same incident strength is used in both prices until
integration over $[0,\beta_c-t]$. The other direction has error
at most $1/\chi^2$ plus the detour error. Three iterations
suffice since $g(t)\le4/B_0$, the last price is bounded,
and $\eta^2 B_0=o(1)$. To change the temperature keep both
cutoffs fixed. Apply \cref{lem:tempTV} to the inner restrictions,
after removing the remote terminals by \cref{thm:gap}. The
clearances have logarithms of order $H$. Vary an incident
strength as a fixed fraction of the bulk strength, including the
Jacobian in the integration. The errors, including the change
of the Jacobian, are smaller than any fixed inverse power of $T$.
This proves \eqref{eq:matchedw}, and gives the same upper bound
for the prices at $455,445$ and $430,425$.

\paragraph{Both signs of the marked comparison.}
For each of the three differences $c-y=a,b,a-b$ use poles
$c,y$ with one pole at zero. Write $G=G_\gamma$,
$P_z=G(z-c)G(z-y)$ and
\[
 L_z=\sum_{|u|>R_{400}}G(u)^2
 [G(z-c)+G(z+u-c)][G(z-y)+G(z+u-y)] .
\]
Retain marks whose two displacements pass the tests in the proof
of \cref{prop:displaced}. The one-sided estimate needed for
the \emph{lower} bound on the total is as follows. The difference
of the local and global integrated charges at $z$, with the
two arrivals reversed into pins and the factor $P_z$ restored,
is at most
\begin{equation}\label{eq:matcheddeficit}
 (T^{-2}+\xi)P_z+C B_0^{-2}L_z
\end{equation}
for every $\xi>0$ in all sufficiently large free volumes.
The threshold can depend on the temperatures, the poles and $\xi$.
The exterior in $L_z$ starts \emph{inside} the detector.
Using just the complement of the earlier holes would miss
part of the price of extending the detector.

Here are the two costs in \eqref{eq:matcheddeficit}. Translate
the mark to zero. Write $x=c-z$, $y'=y-z$ and
$h_x(v)=G(v)(2+G(v-x)/G(x))$. Before restoring $P_z$, extending
the detector at $R_{395}$ with the holes through $R_{385}$ costs
at most
\[
 C B_0^{-2}\sum_{|v|>R_{400}}G(v)h_{y'}(v)+T^{-4}.
\]
Use the local reciprocal at the visit and retain the earlier
charge at $430,425$. Each costs $O(B_0^{-1})$. For the additional
holes the corresponding bound uses $h_x(v)h_{y'}(v)$ in the
sum. In this second estimate the local set for a reciprocal is
the intersection of the sampled component with the box about
$v$ of radius $\lfloor e^{T/20}\rfloor$. Keep it fixed until the
other arm has been compared. Retain only $|v|>R_{385}+\lfloor
e^{T/10}\rfloor$ for this comparison. The lost strip and weak
legs are charged with their own displaced spin weights.
To separate the earlier charge from the exterior sum, the two
cuts are $R_{420},R_{410}$. Clip the sum at $T^{100}$.
The one-pin second moment is at most $T^{40}$ by the two-visit
chain bound with the additional pinned visit, so the clip costs
at most $16\gamma T^{-60}$. The unit test error $T^{-150}$
becomes $T^{-50}$. This leaves the mean earlier charge and
the reciprocal gain. Multiplying back by $P_z$ gives
\eqref{eq:matcheddeficit} since
$P_z h_x(v)h_{y'}(v)$ is at most four times the corresponding
summand of $L_z$. This use of a mixed pin requires the original
two-point denominators on both sides of the switch.

For clarity, put $y_0=B_0^{-1/2}$. The exterior square sums
divided by $B_0$ cost at most $d+y_0$ by
\cref{lem:innerwindow}. In summing the four terms of $L_z$
use the two translated poles, separating the near-pole ball
of radius $R_{360}$ from distances at least $R_{351}$.
The inner omission and discarded marks cost $O(y_0)$ after
multiplication by the price. In the lower estimate the remaining
normalised sums are bounded, up to fixed constants, by
\[
 (d+y_0)y_0+4(d+y_0)(d+2y_0)\le16(d^2+y_0).
\]
Here one may first send $\xi$ to zero after the free limit since
the eligible set is finite. For the two ordered upper estimates
of \eqref{eq:halfpriceupper} use the same three pairs, clipping
the remote score at $T^6$. The discarded expectation costs
$6B(s)^2/T^6$ and the gap error is multiplied by $T^6$.
Both are $O(y_0)$. The half-space factor cancels the factor two
in the ordered cost. Hence each directed estimate has upper
bound $p'+O(E)$ and the matching total has lower bound
$p'-O(E)$. Neither estimate reverses the order of the holes.

To see how these bounds enter, let $A,Y,O$ be the independent
supplemented laws from $a,b,0$. For two such laws put
$S(A,Y)=\E_A[\mathbb P_Y(\text{hit the sampled set})^2]$.
Use \eqref{eq:twoloss} for the six ordered pairs. The
retained two-hit sums cost $O((d+y_0)^2)$ and the omitted
parts $O(y_0)$. In the ordinary interaction the extra upper
cost is at most $(G(a-b)+S(A,Y))/2$. For the depleted mass
the extra upper costs are bounded by
\[
 G(a)+G(b)+\sum_{\text{six orders}}S
             +3S(A,O)+3S(Y,O).
\]
The lower estimate costs at most the ordinary extra upper
cost in addition to the three first errors. This is the
inclusion and exclusion calculation of \cref{sec:rates}.
In particular the three leading losses count the two
deficits of the individual arms and their mutual interaction.
This proves the first part of \eqref{eq:matchedprice}.

\paragraph{Exterior comparison for the fourth response.}
Use the two-cut argument of \eqref{eq:gest} at $R_{395}$
with the exterior detector of \cref{prop:displaced}.
For the two side costs remove the additional earlier sites
between $R_{385}$ and $R_{330}$. To extend disconnection
use the inner collar $R_{405},R_{400}$ and outer radius
$R_{300}$. Each estimate at fixed incident strength is at
most $C\eta$ times the mean earlier mass at $455,445$ plus
$O(T^{-3})$. Apply the joint comparison before integrating
over the incident strength and before dropping the earlier
disconnection. Thus the error after integration is
$O(\eta/B_0)$, including the diagonal. The product has
the form $w\,\E_P Y_S^W(a,b)$ with the actual exterior
holes. Now \eqref{eq:displacedholes} costs $O(w y_0)$.
This proves the second part of \eqref{eq:matchedprice}.

\paragraph{Matching.}
By \cref{lem:innerwindow}, $B(s)\lesssim B_0$ and hence
$|p-p'|\lesssim\eta\lesssim y_0$. Use \eqref{eq:displacedq}
to obtain the first estimate of \eqref{eq:physicalsteps}.
For the second write exactly
\[
 g(s)-g(t)(1-3p)
  = [g(s)-wH_s]+[w-g(t)]H_s+g(t)[H_s-1+3p].
\]
Use $H_s\le1$ and $g(t)\le4/B_0$. The result is $O(E/B_0)$,
as required. In particular there is no division by $w$.
\end{proof}

\section{Susceptibility and second-moment length}
\label{sec:thermal}
\begin{theorem}\label{thm:main}
Use the nearest-neighbour spin measure of \cref{sec:inputs} with
unit coupling. Let $D_*$ be the limit of the coordinate
second moment divided by $\chi^2$ as in \eqref{eq:Dlimit},
$b_*=1/(4\pi^2D_*^2)$ and $Q$ the limit in
\cref{prop:physicalflow}. Put
\[
       A=\frac{b_*^{1/3}}{8Q},\qquad
       \xi_2^2=\frac1{8\chi}\sum_x\|x\|_2^2G(x).
\]
Then $0<A<\infty$ and, with $\epsilon=1/80$,
\begin{align}
 F'(t)&= A^{-1}T^{-1/3}(1+O(T^{-\epsilon})),\notag\\
 \chi(\beta_c-t)&=A t^{-1}T^{1/3}(1+O(T^{-\epsilon})),\label{eq:susfinal}\\
 \xi_2(\beta_c-t)&=\sqrt{D_*A/2}\ t^{-1/2}T^{1/6}
                                 (1+O(T^{-\epsilon})).\notag
\end{align}
\end{theorem}
\begin{proof}
Use the bounded comparisons of \cref{sec:boundedcuts} and
\cref{prop:powerbubble} to obtain
\[
 D=D_*+O(T^{-1/2}),\qquad B/T=b_*+O(T^{-1/80}).
\]
For this route use the physical radii
$R_{400},R_{340},R_{330},R_{280},R_{230}$ and the two detector
windows with offsets $320,310,300,290$ and $270,260,250,240$.
The marked lower comparison uses \eqref{eq:matcheddeficit} at
$s=t$ with opposite poles on the second axis and tests the
first coordinate. No pointwise asymptotic for the critical
two-point function is needed here.
By \cref{prop:matched,prop:physicalflow},
$q B^{1/3}=Q+O(B^{-1/4})$ with $0<Q<\infty$.
Now use \eqref{eq:Fprime}. The derivative estimate is uniform for
all sufficiently small positive $t$. Since $F(0+)=0$, integrating
over $(0,t)$ gives
$F(t)=A^{-1}t T^{-1/3}(1+O(T^{-\epsilon}))$. Indeed
$|(1+x)^{-1/3}-1|\le x/3$ for $x\ge0$ and
$\int_0^1\log(1/a)\dd a=1$. Invert this formula. Finally
$\xi_2^2=D\chi/2$ by coordinate symmetry, so use
the moment estimate above.
\end{proof}

\section{Scope of the argument}
The scale comparison is for susceptibilities and specified current
observables. It does not construct a small polymer activity for the full
distribution of all block spins. The main formal result is the
subcritical route to \cref{thm:main}. The stronger original
intermediate estimates remain distinct from the sufficient formal
versions. Proposed extensions to other interactions, exponential
mass, specific heat, external fields and block distributions are
reserved for separate work. They are not used as assumptions in the
main derivation.

\end{document}